\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{
 pdfauthor={Yu-Ao Chen and Runyao Duan},
 pdftitle={Complete Classification of Unextendible Maximally Entangled Bases in C³ ⊗ C³},
 pdfsubject={Orthogonal unitary matrices and local equivalence},
 pdfkeywords={UMEB, qutrit, symmetric unitary basis, mixed-unitary rank}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Sym}{Sym}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\kket}[1]{\lvert #1\rangle\!\rangle}
\newcommand{\bbra}[1]{\langle\!\langle #1\rvert}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand*\l@section{\addvspace{.15em}\@dottedtocline{1}{0em}{1.7em}}
\makeatother

\title{\vspace*{-2.3em}Complete Classification of Unextendible\\
  Maximally Entangled Bases in \(\mathbb{C}^3\otimes\mathbb{C}^3\)}
\author{Yu-Ao Chen\(^{1,\ast}\)\qquad Runyao Duan\(^{2,\dagger}\)\\[3pt]
  \normalsize\itshape \(^{1}\)School of Software, Beihang University\\
  \normalsize\itshape \(^{2}\)Qiansui Technology}
\date{\vspace{-.7em}\normalsize 31 December 2026}

\begin{document}
\pdfbookmark[1]{Title and abstract}{title}
\begingroup
\maketitle
\renewcommand{\thefootnote}{\ensuremath{\ast}}
\footnotetext[1]{\href{mailto:chenyuao@buaa.edu.cn}{\texttt{chenyuao@buaa.edu.cn}}}
\renewcommand{\thefootnote}{\ensuremath{\dagger}}
\footnotetext[2]{\href{mailto:runyao@gmail.com}{\texttt{runyao@gmail.com}}}
\endgroup
\vspace{-2.2em}
\begin{abstract}
We give a complete classification of unextendible maximally entangled bases
(UMEBs) in \(\mathbb{C}^3\otimes\mathbb{C}^3\) up to local unitaries,
individual phases, and permutations. We prove that every such UMEB has either
five or six elements and provide explicit parametrizations of all equivalence
classes. In particular, there exists a continuous family of pairwise
inequivalent five-element UMEBs. Every orthonormal triple of maximally
entangled states extends to a maximally entangled basis. Every
orthonormal quadruple of such states admits at least two choices of a
fifth maximally entangled state, distinct up to phase. A key step is to
prove that every six-element
UMEB admits a local unitary symmetry that induces a permutation of order
three on its six rays. As a further
consequence, we completely classify the orthogonal unitary bases of the space
of complex symmetric \(3\times3\) matrices. They form exactly two equivalence
classes under unitary congruence, individual phases, and permutations,
represented by the two complex-conjugate versions of the icosahedral
construction of Bravyi and Smolin.
\end{abstract}
\tableofcontents
\section{Introduction and main results}\label{sec:1}

\subsection{When does an orthogonal family stop growing?}

Take the six axes through opposite vertices of a regular icosahedron
and choose a real unit vector $v_i$ on each axis. Distinct axes satisfy
$|v_i^t v_j|^2=1/5$. Bravyi and Smolin~\cite[Example~1]{BS}
observed that if $|z|=1$ and $\Re z=-7/8$, the six matrices
\[
                   I+(z-1)v_i v_i^t
\]
are pairwise orthogonal unitaries. They span the complex symmetric
matrices of order three. Their orthogonal complement consists of
skew-symmetric matrices, all of which are singular. Thus six mutually
orthogonal maximally entangled states of two qutrits can leave a
three-dimensional space with no maximally entangled state in it.

This example raises two questions. At what sizes can an orthogonal
family first become impossible to extend? At each such size, which
families occur up to local changes of basis? Even in the example there
is a choice to account for. The two possible values of $z$ are complex
conjugates, and conjugation of state vectors is not part of local
unitary equivalence.

The correspondence between maximally entangled bases and orthogonal
unitary bases is central to the description of tight teleportation and
dense coding schemes~\cite{Werner}. Bravyi and Smolin introduced the
unextendible version of the problem~\cite{BS}. Subsequent constructions
include dimension-raising procedures~\cite{WLF,Guo}, families related to
partial Hadamard matrices~\cite{WLFZ}, and a generalization of the
icosahedral construction using real equiangular projections of higher
rank~\cite{LR}. Song, Chen and Liu~\cite{SCL} studied the corresponding
question for \emph{real} two-qutrit systems, where the matrices and the
allowed extensions are real orthogonal. In the complex problem the
phases of the entries affect both extension and equivalence. We keep
these phases throughout, removing only the phase of each state.

\subsection{States, matrices and equivalence}

We use the Hilbert--Schmidt inner product
$\langle A,B\rangle=\tr(A^\dagger B)$ on $M_3(\C)$.
A unitary line is a complex line spanned by a unitary. Its unitary
representatives differ by a phase. We write $U\sim V$ for proportional
nonzero matrices.

\begin{proposition}[Matrix description]\label{r:1.1}
Under the normalized vectorization map
\[
 \kket{U}:=\frac{1}{\sqrt3}\sum_{j,k=0}^2 U_{jk}|j\rangle\otimes|k\rangle,
\]
the maximally entangled unit vectors are exactly the vectors $\kket{U}$
with $U$ unitary. A list of $n$ such states is orthonormal precisely
when the Gram matrix of the corresponding unitaries is $3I_n$.
Local unitaries, individual phases and permutations act on the
matrices by
\begin{equation}\label{eq:1-equivalence}
 U_i\longmapsto \alpha_i P U_{\pi(i)} R,\qquad
 P,R\in U(3),\quad |\alpha_i|=1,\quad\pi\in S_n .
\end{equation}
\end{proposition}
\begin{proof}
The reduced density matrices are $UU^\dagger/3$ and
$(U^\dagger U)^t/3$, and the inner product of $\kket{U}$ and
$\kket{V}$ is $\tr(U^\dagger V)/3$. The action of $P\otimes Q$
sends $U$ to $PUQ^t$. As $Q$ runs through $U(3)$, so does $Q^t$.
\end{proof}

An \emph{unextendible maximally entangled basis} (UMEB) is an
orthonormal family of fewer than nine maximally entangled states
whose orthogonal complement contains no maximally entangled state.
We use the same term for the corresponding family of unitary lines.
Equivalence always means Eq.~\eqref{eq:1-equivalence}. For an ordered
family the permutation is fixed to be the identity. We do not
adjoin transposition, complex conjugation or taking adjoints to
the equivalence relation. An extension must retain the given family.
A completion is an extension to a full basis.

\subsection{The classification}

A symmetry of a family of lines is a common left and right unitary
action preserving the set of lines. A \emph{single three-cycle}
permutes three lines cyclically and fixes the others. A \emph{double
three-cycle} consists of two disjoint three-cycles. The distinction
between having a single three-cycle and having none separates our two
six-state models.

\pagebreak[4]
\begin{theorem}[Classification of UMEBs in \(\mathbb{C}^3\otimes\mathbb{C}^3\)]\label{r:1.2}
A UMEB in $\C^3\otimes\C^3$ has either five or six members, and both
sizes occur. The following three parameter sets give all equivalence
classes, with exactly one record per class.
\begin{enumerate}
\item For five states, the records are triples of complex numbers
$(\zeta,x,y)$ satisfying the construction, termination and
ordering tests of Theorem~\ref{r:4.6}.
\item For six states admitting a single three-cycle, the records are
the two types of quadruple data in Model~A, subject to the exclusions
and identifications of Propositions~\ref{r:5.2} and~\ref{r:5.3}.
\item For six states without a single three-cycle, the records are
\[
 (\varepsilon,\rho,\tau)\in
 \{-1,1\}\times(-1,1)\times(0,1],\qquad
 (\rho,\tau)\ne(\sqrt{3/7},1).
\]
They give the block matrices of Model~B in
Proposition~\ref{r:5.8} and Theorem~\ref{r:5.9}.
\end{enumerate}
\end{theorem}

The proof is assembled at the end of Section~\ref{sec:5}, subject to
the symmetry theorem proved in Section~\ref{sec:6}. In particular,
the five-state case contains a continuous family of inequivalent
examples (Proposition~\ref{r:4.8}).

The icosahedral example has a further rigidity property. If the six
members can simultaneously be made symmetric by a common left and
right action, then they belong to exactly one of the two conjugate
icosahedral classes. Section~\ref{sec:7} gives a trace test for this
property. Applying the criterion of Girard et al.~\cite{Girard} then
identifies the orbits of shortest mixed-unitary decompositions of the
symmetric Werner--Holevo channel on $M_3(\C)$.

\subsection{How the extension tests arise}

A convenient way to see the difficulty is to fix three lines as
\emph{anchors}. These can always be completed to nine lines. Once
a fourth line has been prescribed, however, the old completion
need no longer contain the prescribed line. We therefore describe
\emph{all} possible fourth lines. A family containing an endpoint
triple can be completed to a basis (Lemma~\ref{r:2.3}). Otherwise
the family is called regular. A regular ordered quadruple is
described by four positive real numbers and one root of each of two
quadratic equations. With the anchors and these data fixed, the
possible fourth lines form an orbit of a cyclic group of order three.
In both cases there are at least two choices of a fifth line.

For a regular family of five lines, we test for a sixth by comparing
two columns of trace ratios over a suitable triple of anchors. A
successful comparison gives an explicit extension. To prove that
the test detects every extendible family, we show that every regular
six-line family admits a symmetry inducing a permutation of order
three. This includes families that admit a further extension.

Theorem~\ref{r:3.11} states this symmetry result before it is used.
Its proof occupies Section~\ref{sec:6}. One first compares the five
overlapping quadruples in a regular family of five lines. If no
symmetry induces a single three-cycle on the six lines, applying
this comparison to the six possible deletions produces a plane curve.
The ten partitions into two triples force one of the recorded points
to be singular. A parametrization through that point then recovers
the three pairs of matrices in Model~B. The classification of
symmetric bases uses only the earlier quadruple description and can
be read directly after Section~\ref{sec:3}.
\section{Normal forms and completion of triples}\label{sec:2}

Every orthogonal triple of \(3\times3\) unitaries extends to an
orthogonal basis. To study extensions beyond the first three lines, we
will need some control over the choice of coordinates for the triple.
We first fix two lines and examine the possible third lines. At either
endpoint of a trace invariant, this already gives a completion of
\emph{every} orthogonal family containing the triple. In the interior,
we classify the ordered triples and put their three members on disjoint
supports. This second form will let us describe all possible fourth
lines in Section~\ref{sec:3}.

\subsection{Triple invariants and the two clocks}

For an ordered triple \(A,B,C\) of pairwise orthogonal unitaries, put
\begin{equation}\label{eq:2-invariants}
 \begin{gathered}
 Y=A^\dagger BA^\dagger C,\qquad
 m=\tfrac13\tr Y,\qquad
 Q=|m|^2,\qquad
 \theta=\frac{m^3}{\det Y},\\
 \chi=\frac{2}{3\sqrt3}\Im\tr(AB^\dagger CA^\dagger BC^\dagger).
 \end{gathered}
\end{equation}
Here \(0\le Q\le1\) since \(Y\) is unitary.

\begin{lemma}[Triple invariants and orientation]\label{r:2.1}
The quantities \(Q,\theta,\chi\) are invariant under a common left and
right unitary action and independent changes of phase. Under permutations
of the triple, \(Q\) and \(\theta\) are symmetric and \(\chi\) is
alternating. If \(\mathcal C\) is the coefficient of \(xyz\) in
\(\det(xA+yB+zC)\), then
\begin{equation}\label{eq:2-mixed}
 \mathcal C=-3m\det A,\qquad
 \theta=-\frac{(\mathcal C/3)^3}{\det A\det B\det C}.
\end{equation}
In particular, \(m\) is symmetric on representatives of determinant one.
\end{lemma}

\begin{proof}
Under \(U\mapsto LUR\), the matrix \(Y\) changes by conjugation by
\(R^\dagger\). Multiplying \(A,B,C\) by phases \(\alpha,\beta,\gamma\)
multiplies \(Y\), and hence \(m\), by \(\bar\alpha^2\beta\gamma\).
The cube of this factor cancels in \(\theta\). The six factors in
the trace defining \(\chi\) cancel all three phases, and the common
action conjugates their product by \(L\). A cyclic permutation of
\(A,B,C\) cyclically rotates the six factors, while interchanging
\(B,C\) gives a cyclic rotation of the adjoint product.

For the mixed coefficient, factor out \(A\) on the left and set
\(S=A^\dagger B,\ T=A^\dagger C\). The coefficient of \(x\) in
\(\det(xI+N)\) is \(((\tr N)^2-\tr(N^2))/2\). Taking \(N=yS+zT\)
gives
\[
 \frac{\mathcal C}{\det A}
 =\tr S\,\tr T-\tr(ST)=-3m
\]
by orthogonality. Since \(\det Y=\det B\det C/(\det A)^2\), this proves
Eq.~\eqref{eq:2-mixed}. The symmetry of \(\mathcal C\) gives that of
\(\theta\), and \(Q=|\theta|^{2/3}\).
\end{proof}

We call a triple \emph{regular} if \(0<Q<1\), and an \emph{endpoint
triple} if \(Q=0\) or \(1\). A family is regular if every triple in it
is regular. For a regular triple define
\begin{equation}\label{eq:2-gt}
 g=\frac{2(Q-\theta)}{1-Q},\qquad t=\frac{\chi}{1-Q}.
\end{equation}
In this range \(g\ne0\) since \(|\theta|=Q^{3/2}<Q\).

We index the standard basis by \(\mathbb Z/3\mathbb Z\) and use
\[
 \omega=e^{2\pi\mathrm i/3},\qquad
 Ze_j=\omega^j e_j,\qquad Xe_j=e_{j+1}.
\]
Thus \(ZX=\omega XZ\). We write \(U\sim V\) for proportional nonzero
matrices. For unitaries the proportionality factor is a phase.

\begin{lemma}[Two clocks and a circulant]\label{r:2.2}
Any ordered orthogonal pair can be taken to \(Z,Z^2\). Every unitary
orthogonal to both clocks has constant diagonal and constant modulus on
each of the other two cyclic diagonals. For any one such unitary a
diagonal conjugation takes it to
\begin{equation}\label{eq:2-circ}
 H=aI+bX+cX^2.
\end{equation}
For the triple \((H,Z,Z^2)\) one has \(Q=|a|^2\), and regularity is
equivalent to \(abc\ne0\).
\end{lemma}

\begin{proof}
Three complex numbers of modulus one with sum zero are a common phase
times \(1,\omega,\omega^2\) in some order. Indeed, after division by
the first we have \(1+z+w=0\) and \(|1+z|=1\), so
\(\Re z=-1/2\). For a pair \(B,C\), left multiplication by \(B^\dagger\)
leaves the pair \(I,B^\dagger C\), whose second member is traceless.
By the spectral theorem and the preceding observation we can conjugate
and rephase to obtain \(I,Z\). Left multiplication by \(Z\) gives the
two clocks.

If \(V\) is orthogonal to both clocks, the two nonconstant Fourier
coefficients of its diagonal vanish. Write its diagonal value as \(a\),
and put \(u_j=|V_{j+1,j}|^2,\ v_j=|V_{j-1,j}|^2\). Column and row
norms give
\[
 u_j+v_j=1-|a|^2=u_{j-1}+v_{j+1}.
\]
Substitution from column \(j+1\) gives \(u_{j-1}=u_{j+1}\) for every
\(j\), hence both sequences are constant. Exactly two occupied cyclic
diagonals are impossible, since two different rows would have exactly
one common nonzero position.

Suppose the forward diagonal \(V_{j+1,j}\) is occupied. Choose
\(b^3=\prod_j V_{j+1,j}\) and write \(S e_j=d_j e_{j+1}\), where
\(d_j=V_{j+1,j}/b\). Then \(|d_j|=1\) and \(\prod_j d_j=1\).
The principal minor on indices \(j,j+1\) equals \((\det V)\bar a\)
by \(V^{-1}=V^\dagger\). Thus
\[
 V_{j+1,j}V_{j,j+1}=a^2-(\det V)\bar a
\]
is independent of \(j\). Consequently \(V=aI+bS+cS^\dagger\) with
\(c=(a^2-(\det V)\bar a)/b\). Choosing phases
\(\rho_{j+1}=\bar d_j\rho_j\) cyclically is consistent by the product
condition. Conjugation by \(\diag(\rho_j)\) sends \(S\) to \(X\) and
fixes both clocks. If only the reverse diagonal is occupied, apply
the same argument to \(V^\dagger\) and take adjoints. The scalar case
needs no change of basis.

In the order \((Z,Z^2,H)\) the product in Eq.~\eqref{eq:2-invariants}
is \(H\) itself. Lemma~\ref{r:2.1} therefore gives \(Q=|a|^2\) in
every order. The row norm and the exclusion of exactly two occupied
diagonals give the regularity criterion.
\end{proof}

The diagonal conjugation in Lemma~\ref{r:2.2} depends on the chosen
third member. When several unitaries are orthogonal to the clocks,
we will retain their individual weighted shifts \(S\) until a common
basis has been justified.

\subsection{Endpoint families and the parameter of a regular triple}

A monomial unitary has exactly one nonzero entry in each row and each
column. Its support is the graph of a permutation.

\begin{lemma}[Completion in the presence of an endpoint]\label{r:2.3}
Every orthogonal family containing an endpoint triple is simultaneously
equivalent to a family of monomial unitaries and extends to an orthogonal
basis of nine unitaries. In particular, any orthogonal family containing
a regular quadruple is regular.
\end{lemma}

\begin{proof}
Take two members of the endpoint triple to the clocks. If \(Q=1\), its
third member is a scalar multiple of \(I\). Every further member then
has zero diagonal and occupies just one of the two other cyclic
diagonals by Lemma~\ref{r:2.2}.

Suppose \(Q=0\), and denote the third member by \(C\). This is a
weighted three-cycle, supported on \(X^\delta\) for some
\(\delta\in\{1,-1\}\). Each nonmonomial member has the form
\[
 V=aI+bS+cS^\dagger,\qquad abc\ne0,\qquad S=EC,
\]
where \(E\) is diagonal unitary. Indeed, in the proof of
Lemma~\ref{r:2.2} choose the shift in the direction of \(C\), reversing
it and interchanging \(b,c\) if necessary. Orthogonality to \(C\)
now gives \(0=b\tr(C^\dagger EC)=b\tr E\). Hence
\(E\sim Z\) or \(E\sim Z^{-1}\), since the six orders of the three
cube roots of unity differ by a cyclic shift and possibly a reversal.
Two nonmonomial members with opposite choices cannot be orthogonal.
The forward shifts \(ZC,Z^{-1}C\) are orthogonal, as are their
adjoints, leaving just the nonzero diagonal contribution
\(3\bar a a'\) to the inner product.

If a nonmonomial member occurs, fix a common shift \(S=Z^{\pm1}C\),
absorbing phases into the coefficients. All nonmonomial members
belong to \(\Span\{I,S,S^\dagger\}\). Each monomial member is supported
on some \(S^l\), \(l=0,1,-1\), since apart from the clocks each has
constant diagonal and constant modulus on each cyclic diagonal.
Orthogonality to the fixed nonmonomial member forces the monomial
member to be orthogonal to \(S^l\) on that support. Its three entrywise
ratios to \(S^l\), indexed by row, thus sum to zero. As above it is
proportional to \(Z^k S^l\) for \(k=1\) or \(-1\).
In an eigenbasis of \(S\) all the nonmonomial members become diagonal.
The spectrum of \(S\) is simple since it is a traceless unitary, and
\(ZS=\omega^\delta SZ\) makes \(Z\) permute its eigenlines. Thus in
this same basis the remaining members are monomial. If no nonmonomial
member occurs, the original clock coordinates already suffice.

It remains to complete a monomial family. Two permutations of opposite
parity in degree three agree in exactly one position, since their
relative permutation is a transposition. Their unitaries cannot be
orthogonal. The three permutations of a fixed parity have pairwise
disjoint supports. On each such support choose one existing unitary
\(T\), or any monomial unitary there if the support is unused.
Every other existing member on that support is proportional to
\(ZT\) or \(Z^2T\) by the same ratio argument. Insert the missing
lines among \(T,ZT,Z^2T\), keeping all existing phases. The character
sums give Gram matrix \(3I_3\) on each support and the three supports
are mutually orthogonal. Reversing the common transformations and
restoring the given phases completes the original family.

Finally, four monomial members include two on the same support.
Right multiplying by the adjoint of one of these makes the pair
diagonal, and a simultaneous permutation of coordinates and phase
changes followed by left multiplication by \(Z\) give the clocks.
Any third member is then diagonal or has zero diagonal, so together
with this pair it gives \(Q=1\) or \(0\). Thus simultaneous monomial
form precludes a regular quadruple.
\end{proof}

\begin{proposition}[One complex parameter for ordered regular triples]\label{r:2.4}
For a regular triple in its given order set
\begin{equation}\label{eq:2-parameter}
 q=\frac{1-Q-\chi}{1-Q+\chi},\qquad
 \zeta=1+q-\frac{2q}{(1+q)g}.
\end{equation}
Then \(q>0\), \(|\zeta|^2=q\), and \(|g|^2=Q(1-t^2)\).
The map to \(\zeta\) is a bijection from ordered equivalence classes
of regular triples onto \(\C\setminus\{0,1\}\). A representative is
\((H,Z,Z^2)\) with \(H\) as in Eq.~\eqref{eq:2-circ}, obtained by solving
\begin{equation}\label{eq:2-reconstruct}
 \frac{\nu^2}{\bar\nu}=\frac{1-\zeta}{\bar\zeta},\qquad
 \xi=-\zeta\bar\nu,\qquad
 H=a(I+\xi X+\nu X^2).
\end{equation}
Choose \(|a|=(1+|\xi|^2+|\nu|^2)^{-1/2}\) and its phase so that
\(\det H=1\).
\end{proposition}

\begin{proof}
Use Lemma~\ref{r:2.2} on the last two members, and choose \(H\)
of determinant one. All three determinants are now one, so
Lemma~\ref{r:2.1} gives \(m=a,\ \theta=a^3\). The six-letter trace
in this order is
\[
 \tfrac13\tr(HZH^\dagger Z^2)
 =|a|^2+\omega^{-1}|b|^2+\omega|c|^2,
\]
by \(ZXZ^\dagger=\omega X\) and the vanishing traces of \(X,X^2\).
Hence
\[
 \chi=|c|^2-|b|^2,\qquad
 1-Q=|b|^2+|c|^2,\qquad
 q=|b/c|^2,\qquad t=\frac{1-q}{1+q}.
\]
In particular both numerator and denominator of \(q\) are positive.

To derive the inverse construction, temporarily put
\(\xi=b/a,\ \nu=c/a,\ z=-\xi/\bar\nu\). Then \(|z|^2=q\).
Equating the coefficient of \(X\) in \(HH^\dagger\) to zero gives
\[
 \bar\nu+\xi+\nu\bar\xi=0
 \quad\Longleftrightarrow\quad
 (1-z)\bar\nu=\bar z\nu^2.
\]
Thus \(z\ne0,1\). Taking the conjugate equation gives
\(\xi^2/\nu=z^2\bar\nu^2/\nu=z(1-\bar z)=z-q\), while the equation
itself gives \(q\nu^2/\xi=z-1\). Consequently
\begin{equation}\label{eq:2-zeta}
 z=q+\frac{b^2}{ac}=1+\frac{qc^2}{ab}.
\end{equation}
The first column of \(\adj H\) is
\((a^2-bc,c^2-ab,b^2-ac)^t\). Comparing it with the first column
of \(H^\dagger\), since \(\det H=1\), gives
\[
 a^2-bc=\bar a,\qquad b^2-ac=\bar b,\qquad c^2-ab=\bar c.
\]
The first identity implies \(a^3-Q=abc\). By the other two and
Eq.~\eqref{eq:2-zeta}, \(\Delta=1+q-z\) satisfies
\begin{equation}\label{eq:2-delta}
 \Delta=-\frac{\bar b}{ac}=-\frac{q\bar c}{ab},\qquad
 \frac{(1+q)g}{2}
 =-\frac{(1+q)abc}{|b|^2+|c|^2}
 =-\frac{ab}{\bar c}=\frac{q}{\Delta}.
\end{equation}
This identifies \(z=\zeta\) in Eq.~\eqref{eq:2-parameter}. In particular
\((1+q)g/(2m)=-b/\bar c\), and taking squared moduli gives
\(|g|^2=4Qq/(1+q)^2=Q(1-t^2)\).

Conversely let \(\zeta\in\C\setminus\{0,1\}\). The first relation in
Eq.~\eqref{eq:2-reconstruct} prescribes the modulus of \(\nu\) and three
times its argument modulo \(2\pi\). Its three solutions are nonzero.
For each, \(\xi=-\zeta\bar\nu\) gives the vanishing coefficient of
\(X\) in \(HH^\dagger\) just derived. The coefficient of \(X^2\) is
its conjugate, and the prescribed modulus of \(a\) makes the constant
term one. Thus \(H\) is unitary, and its constant diagonal makes it
orthogonal to both clocks. All coefficients are nonzero, so the triple
is regular. The preceding computation recovers \(\zeta\).
Conjugating by \(Z\) multiplies \((\xi,\nu)\) by
\((\omega,\omega^{-1})\) componentwise and fixes the clocks, cycling
through all three choices. The remaining phase of \(a\) is immaterial
on a unitary line. This proves uniqueness for ordered triples.
\end{proof}

\subsection{Three disjoint supports and completion}

Fix an ordered regular triple as \emph{anchors}. In the following
coordinates a position \((r,l)\) has band index \(i=-r-l\) and
within-band index \(n=l-r\). Equivalently, write
\[
 [V]_{in}=V_{i+n,i-n}.
\]
Each band is a permutation support. Two useful actions on all matrices
are the band character \(D\) and band shift \(P\), given by
\begin{equation}\label{eq:2-DP}
 \begin{aligned}
 D(V)&=Z^2VZ^2, & [D(V)]_{in}&=\omega^i[V]_{in},\\
 P(V)&=XVX^\dagger, & [P(V)]_{in}&=[V]_{i-1,n}.
 \end{aligned}
\end{equation}
Indeed, the first product multiplies entry \((r,l)\) by
\(\omega^{-r-l}\), and the second translates both indices by one.
Thus \(D^3=P^3=\id\) and \(DP=\omega PD\).

\begin{lemma}[Band coordinates and anchor stabilizer]\label{r:2.5}
For the determinant-one \(H\) of Proposition~\ref{r:2.4} choose
\begin{equation}\label{eq:2-profile}
 p_n^3=\lambda_n=a+b\omega^n+c\omega^{-n},\qquad
 \prod_{n=0}^2 p_n=1.
\end{equation}
The ordered triple is equivalent to \((-G_0,-G_1,-G_2)\), where
\[
 [G_i]_{ln}=\delta_{li}p_n.
\]
Each \(-G_i\) has determinant one. In these coordinates \(P\) sends
\(G_i\) to \(G_{i+1}\). Modulo common phase, the left and right
unitary actions fixing each of the three lines are exactly
\(\id,D,D^2\).
\end{lemma}

\begin{proof}
The \(\lambda_n\) are the eigenvalues of \(H\), since \(X\) has
eigenvalues \(\omega^n\). Hence they have modulus one and product one.
Choose two cube roots arbitrarily and the third by the product
condition. The permutation of band \(i\) is the reflection
\(l\mapsto 2i-l\), of sign \(-1\), so \(\det G_i=-\prod_n p_n=-1\).

We give the coordinate change in the direction from bands to clocks,
since we will apply it to further members of the family. For any
cyclic order \(i,j,k\) of \(0,1,2\), define
\begin{equation}\label{eq:2-L}
 \begin{aligned}
 (\mathcal L_i V)_{rl}&=p_{-r}p_{-l}V_{i-r,i+l},\\
 [\mathcal L_i V]_{-n,-d}
 &=p_{n+d}p_{n-d}[V]_{i+d,n}.
 \end{aligned}
\end{equation}
The second line follows by taking \(r=-n-d,\ l=-n+d\).
The row permutation is a reflection and the column permutation a
translation. Each set of phases has product one. Thus
\(\mathcal L_i\) is a left and right unitary action reversing the
sign of the determinant, and \(-\mathcal L_i\) preserves it.
For \(V=G_{i+d}\) the three occupied entries in the second line
have values \(p_{n+d}p_{n-d}p_n\), equal to \(\lambda_n\) if \(d=0\)
and to \(1\) otherwise. Their row minus column index is
\(-2d=d\) modulo three. Accordingly \(-\mathcal L_i\) takes
\((-G_i,-G_j,-G_k)\) to
\[
 \bigl(\diag\nolimits_r(\lambda_{-r}),X,X^2\bigr).
\]
Let \(F=(\omega^{rl}/\sqrt3)_{r,l=0}^2\). Then \(FXF^\dagger=Z\)
and \(FZ^{-1}F^\dagger=X\), so conjugation by \(F\) takes this last
triple to \((H,Z,Z^2)\). Inverting the two operations with \(i=0\)
gives the claimed coordinates.

It remains to bound the stabilizer. We may count its elements in the
clock coordinates, since the two actions on the matrix space are
related by a change of coordinates. Suppose \(V\mapsto LVR\) satisfies
\[
 LZR=\alpha Z,\qquad LZ^2R=\beta Z^2,\qquad LHR=\gamma H
\]
for phases \(\alpha,\beta,\gamma\). Multiplying the second equation
by the adjoint of the first gives \(LZL^\dagger=(\beta/\alpha)Z\).
The eigenvalues of \(Z\) are distinct and \(\beta/\alpha\) is a cube
root of unity. Thus \(L=E X^s\) for a diagonal unitary \(E\) and
\(s\) modulo three, and the first equation gives \(R\sim L^\dagger\).
Since \(X\) commutes with \(H\), we need \(EHE^\dagger\sim H\).
The nonzero diagonal value \(a\) forces equality, and the nonzero
entries \(b\) on the forward diagonal force successive entries of
\(E\) to agree. This leaves at most three actions modulo common
phase. In band coordinates, Eq.~\eqref{eq:2-DP} explicitly realizes three
distinct ones, with \(D^mG_i=\omega^{mi}G_i\), and also realizes
the asserted cyclic shift by \(P\).
\end{proof}

In particular, the ratio of the eigenvalues on the second and first
anchor lines specifies \(D\) uniquely modulo common phase when that
ratio is \(\omega\). Any action shifting the three anchors cyclically
by \(s\) positions is \(P^sD^m\) up to phase, as is seen by first
undoing the shift.

\begin{theorem}[Completion of triples]\label{r:2.6}
Any three pairwise orthogonal \(3\times3\) unitaries occur unchanged
in an orthogonal unitary basis of \(M_3(\C)\). The same holds for
one or two such unitaries.
\end{theorem}

\begin{proof}
Lemma~\ref{r:2.3} treats the endpoint case. For a regular triple
use Lemma~\ref{r:2.5} and form nine matrices \(T_{i,k}\) by
\[
 [T_{i,k}]_{ln}=-\delta_{li}p_n\omega^{kn},
 \qquad i,k\in\mathbb Z/3\mathbb Z .
\]
Each row and each column contains one entry of modulus one and two
zeros, so \(T_{i,k}^\dagger T_{i,k}=T_{i,k}T_{i,k}^\dagger=I\).
The full Gram matrix is \(3I_9\), since
\[
 \tr(T_{i,k}^\dagger T_{j,h})
 =\delta_{ij}\sum_{n=0}^2\omega^{(h-k)n}
 =3\delta_{ij}\delta_{kh}.
\]
The members \(T_{i,0}=-G_i\) are the given anchors in these coordinates.
Undo the common action on all nine matrices and restore the original
three phases. A single unitary can be taken to \(I\) and a pair to
\(Z,Z^2\), so the monomial completion in Lemma~\ref{r:2.3} applies
to both smaller sizes as well.
\end{proof}

The triple case also follows from Nathanson's proof of local
distinguishability~\cite[Sec.~3.2, Eqs.~(43)--(49)]{Nathanson}.
For the given unitaries \(B_1,B_2,B_3\), he constructs a unitary \(U\)
such that for each \(x\) the three vectors \(B_iU|x\rangle\) are
pairwise orthogonal. Hence the nine matrices \(B_iUZ^kU^\dagger\),
\(1\le i\le3\), \(0\le k\le2\), complete the triple, which occurs at
\(k=0\). For distinct \(i\), orthogonality follows column by column
before right multiplication by \(U^\dagger\). For fixed \(i\), it
follows from \(\tr Z=\tr Z^2=0\).

Both constructions select the six extra lines together. To decide what
happens when a fourth line is prescribed, we next analyze the entire
orthogonal complement of the three anchors.
\section{Classification and extension of quadruples}\label{sec:3}

We first classify quadruples containing an endpoint triple. For a regular
quadruple, we fix three lines as anchors and determine the possible fourth
lines. Orthogonality leaves two Fourier coefficients on each band.
Unitarity couples the bands and gives a cubic whose three roots describe
the three faces containing the fourth line. Adjoining the parameter of
the anchor triple as a fourth root will put all four faces on equal footing.

\subsection{Endpoint quadruples and the fourth line for regular anchors}

\begin{proposition}[Quadruples containing an endpoint triple]\label{r:3.1}
Every orthogonal quadruple containing an endpoint triple admits, after
a permutation, a representative
\[
                (Z,Z^2,X^\delta,V),\qquad \delta\in\{1,-1\}.
\]
Here \(V\) ranges over the monomial unitaries orthogonal to the first
three entries.
For each admissible ordering of a fixed quadruple, \(\delta\) is fixed
and the possible
lines of \(V\) form one orbit under conjugation by
\(Z^a X^b\), \(a,b\in\mathbb Z/3\mathbb Z\). Comparing these orbits over the
admissible orderings gives a finite test for equivalence.
\end{proposition}

\begin{proof}
By Lemma~\ref{r:2.3} we can make all four matrices monomial with at most
three distinct supports, any two distinct supports being disjoint. Some
two matrices share a support, and at most three matrices can share it
since its coordinate subspace has dimension three. Choose two on that
support and a third on another. A common left multiplication by the
adjoint of the first makes the first two diagonal and the third zero
on the diagonal. In particular this triple has \(Q=0\), even when the
endpoint originally given had \(Q=1\).

For this choice we can carry out the reduction to \(Z,Z^2\) by a
permutation of coordinates, diagonal factors and phases, preserving
monomiality. The third support is a derangement, hence a three-cycle.
After multiplying the third matrix by a phase we can make the product
of its three entries on this cycle one. A diagonal conjugation then
makes all three entries one, by fixing one diagonal phase and solving
successively around the cycle. This proves existence. Conversely, the
first three displayed matrices have \(Q=0\) for either sign of \(\delta\).

To find every admissible ordering, enumerate the ordered first triples
with \(Q=0\). On reducing the first two to \(Z,Z^2\), the third has constant
diagonal, necessarily zero by Lemma~\ref{r:2.2}. It is therefore a
phased three-cycle, which we reduce as above. Retain the ordering if
the fourth matrix is monomial. To see that this test is independent of
the choices, write \(\sim\) for equality up to phase. If \(S,T\) are unitary
and \(SZT\sim Z\), \(SZ^2T\sim Z^2\), multiplying the second relation by the
adjoint of the first gives \(SZS^\dagger\sim Z\). The simple spectrum of
\(Z\) forces \(S\) to be a diagonal unitary times a cyclic shift, and
\(T\sim S^\dagger\). This conjugation preserves the direction of the
three-cycle. To preserve its line, the ratios of consecutive diagonal
phases along the cycle must be constant. Their product is one, so the
diagonal factor is a power of \(Z\) up to phase. Each of the nine
conjugations obtained this way does preserve the three lines.

For a single record, make the first nonzero entry of \(V\) in row order
positive real and take the lexicographic minimum of \(\delta\) and the
real and imaginary parts of the entries of \(V\) over the retained
orderings and the nine conjugations. For labelled lines include the
list of original labels in the record before taking the minimum.
Equivalent quadruples give the same candidate set, and agreeing
minima identify representatives by allowed transformations. The
comparison is finite for each input although the entries of \(V\) can
vary continuously.
\end{proof}

For the rest of the classification let \((U_0,U_1,U_2,U_3)\) be a
regular orthogonal quadruple.
Its \emph{face} \(i\) is the ordered triple left after deleting \(U_i\).
We use determinant-one representatives, so \(m_i\) on this face is
symmetric in the three remaining matrices by Lemma~\ref{r:2.1}.
We write \(Q_i,\chi_i,g_i\) for the corresponding triple invariants
and set
\begin{equation}\label{eq:3-orientation}
 h_i=\frac{1-Q_i+(-1)^i\chi_i}{1-Q_i-(-1)^i\chi_i},\qquad
 Z'_i=\frac{g_i}{m_i},\qquad Y_i=\frac{1+h_i}{2}Z'_i .
\end{equation}
Indeed, \(|Z'_i|^2=1-(\chi_i/(1-Q_i))^2>0\) by
Proposition~\ref{r:2.4}. Thus \(h_i>0\) and \(|Y_i|^2=h_i\).
Reversing the sign of the oriented quantity \((-1)^i\chi_i\)
replaces \(h_i\) by \(1/h_i\) and \(Y_i\) by \(1/\bar Y_i\).

Take the anchors \(U_0,U_1,U_2\) in the form \(-G_0,-G_1,-G_2\) of
Lemma~\ref{r:2.5}. Recall that \([G_i]_{ln}=\delta_{li}p_n\) with
\[
 p_n^3=\lambda_n=a+b\omega^n+c\omega^{-n},\qquad
 \prod_n p_n=1,\qquad H=aI+bX+cX^2 .
\]
Here \((H,Z,Z^2)\) represents the anchor triple and \(\det H=1\).
Consequently \(m_3=a\), \(h_3=q=|b/c|^2\) and \(Y_3=-b/\bar c\)
by Proposition~\ref{r:2.4}. Below, \(i,j,k\) in cyclic order on
the bands means \((0,1,2)\) or a cyclic permutation thereof.

\begin{lemma}[Two frequencies on each band]\label{r:3.2}
A matrix \(B\) is orthogonal to all three anchors if and only if
\begin{equation}\label{eq:3-frequencies}
 [B]_{in}=p_n f_i(n),\qquad f_i(n)=x_i\omega^n+y_i\omega^{-n}.
\end{equation}
If \(B\) spans the fourth line of a regular quadruple, all six coefficients
are nonzero. One can scale \(B\) so that, for \(i,j,k\) in cyclic order,
\begin{equation}\label{eq:3-scale}
 x_i=s_i,\qquad y_i=-\bar s_j\bar s_k,\qquad
 p=\prod_{i=0}^2s_i,\qquad h_i=|s_i|^2,\qquad
 z_i=\frac{x_i}{y_i}=-\frac{h_i}{\bar p}.
\end{equation}
The scalar \(p\) is distinct in meaning from the three anchor phases \(p_n\).
Writing \(U_3=\lambda B\) in this scale gives, for \(i<3\),
\begin{equation}\label{eq:3-faces}
 m_i=-\lambda(by_i+cx_i),\qquad
 Y_i=\frac{\lambda}{\bar\lambda}\bar s_i .
\end{equation}
\end{lemma}

\begin{proof}
On band \(i\) orthogonality removes exactly the constant Fourier
coefficient of \([B]_{in}/p_n\). This proves Eq.~\eqref{eq:3-frequencies}.
To compare the remaining coefficients, write \(U_3=\lambda B\) with
the scale of \(B\) still arbitrary. Fix a cyclic \((i,j,k)\) and put
\(A=\mathcal L_i B\) as in Lemma~\ref{r:2.5}. The transformation
\(-\mathcal L_i\) carries \((U_j,U_k,U_3)\) to \((X,X^2,-\lambda A)\).
Since \(p_{n+d}p_{n-d}p_n=1\) for \(d\ne0\), we have
\[
 [A]_{-n,-d}=
 \begin{cases}
  \lambda_n f_i(n),&d=0,\\
  f_{i+d}(n),&d=\pm1.
 \end{cases}
\]
In these coordinates \(A\mapsto XAX^\dagger\) replaces \(n\) by \(n+1\),
and taking the adjoint conjugates entries and interchanges \(d=1,-1\).
The constant part of \(-\lambda A\) is
\(-\lambda(by_i+cx_i)I\), giving the first equality of
Eq.~\eqref{eq:3-faces} after the Fourier change of basis taking \(X\) to \(Z\).

In that basis conjugation by \(Z\) has eigenvalues \(\omega,\omega^{-1}\)
on the two cyclic off-diagonals. A further diagonal conjugation, which
commutes with this action, makes the third matrix
\(a'I+b'X+c'X^2\) by Lemma~\ref{r:2.2}. Both \(b'\) and \(c'\) are nonzero
by regularity. The negative frequency is therefore \(c'/\bar b'\) times
the adjoint of the positive frequency, a relation preserved on undoing
both conjugations. The order \((U_j,U_k,U_3)\) gives the sign
\((-1)^i\chi_i\). Thus \(h_i=|c'/b'|^2\) and \(Y_i=-c'/\bar b'\), by
reversing the orientation used for \(Y_3\). Reading the three values
\(d=1,-1,0\) now gives
\begin{equation}\label{eq:3-pair}
 \lambda(y_j,y_k,ay_i+bx_i)
   =-Y_i\bar\lambda
       (\bar x_k,\bar x_j,\overline{ax_i+cy_i}).
\end{equation}

For every distinct pair \(j,k\), we have \(y_j=0\) exactly when \(x_k=0\).
Along \(x_0,y_1,x_2,y_0,x_1,y_2,x_0\) a single zero would force all
six coefficients to vanish. The first two components also give
\(y_j\bar x_j=y_k\bar x_k\), so \(y_i/(\bar x_j\bar x_k)\) is a common
nonzero number. Multiplying \(B\) by \(\alpha\) multiplies this ratio by
\(\alpha/\bar\alpha^2\), whose modulus and argument can be chosen
independently to make the ratio \(-1\). The remaining scalar ambiguity
is a cube root of unity, so it leaves \(p\) unchanged.
With \(s_i=x_i\) in the new
scale, the first component of Eq.~\eqref{eq:3-pair} gives the formula for
\(Y_i\) in Eq.~\eqref{eq:3-faces}. Taking absolute squares and dividing
\(x_i\) by \(y_i\) proves the remaining assertions.
\end{proof}

For a fixed scalar \(p\ne0\) define three polynomials in \(u\) and a
constant \(R\) by
\begin{equation}\label{eq:3-cubic}
\begin{aligned}
 U(u)&=a\bar p-bu,& W(u)&=au-c\bar p,\\
 D_p(u)&=u|W(u)|^2-|U(u)|^2,& R&=\frac{\bar b-\bar c\bar p}{a}.
\end{aligned}
\end{equation}
Conjugation of polynomials acts on coefficients alone, so that
\(|W|^2=W\overline W\) is a polynomial even when evaluated at a complex
argument. We abbreviate evaluation at \(h_i\) by \(U[i],W[i]\).

\begin{lemma}[The cubic for the fourth line, with multiplicities]\label{r:3.3}
Fix regular anchors and \(p\ne0\). They extend to a regular quadruple
with fourth-line parameter \(p\) exactly when \(D_p\) has three real
roots counted with multiplicity. All three roots are then positive,
\(R\ne0\), and
one may assign the roots to \(h_0,h_1,h_2\) in any order. Choose
\begin{equation}\label{eq:3-cubes}
 s_i^3=h_i^2\frac{\overline{W[i]}}{U[i]},\qquad
 \prod_{i=0}^2s_i=p,\qquad \frac{\lambda^2}{\bar\lambda}=\frac1R .
\end{equation}
Eqs.~\eqref{eq:3-frequencies} and \eqref{eq:3-scale} then give a
determinant-one unitary \(\lambda B\) on the fourth line. For a fixed
assignment of the roots these choices give all such representatives,
up to a common cube root of unity on the matrix and the band character
\(D^m\), \(m\in\mathbb Z/3\mathbb Z\).
\end{lemma}

\begin{proof}
The identity \(aU+bW=\bar a\bar p\) follows from \(a^2-bc=\bar a\).
Hence \(U,W\) never vanish simultaneously. This rules out negative
real roots, and \(D_p(0)=-|ap|^2\ne0\). At any positive root both
\(U\) and \(W\) are nonzero.

\emph{The equation on one band.}
Given a fourth line, use the scale of Lemma~\ref{r:3.2}. In the last
component of Eq.~\eqref{eq:3-pair} we have
\[
 ay_i+bx_i=-U[i]/\bar s_i,\qquad ax_i+cy_i=W[i]/\bar s_i.
\]
By Eq.~\eqref{eq:3-faces} this gives
\(s_i U[i]=\bar s_i^2\overline{W[i]}\). Both sides are nonzero.
Multiplication by \(s_i^2\) proves the cube equation, and taking
absolute values gives \(D_p(h_i)=0\).

\emph{The sum of the roots.}
If some \(h_i\) coincide, the three evaluations alone do not determine
their multiplicities. We recover the sum from a cofactor, in a form
that will also prove unitarity of the construction. Put
\[
 S=h_0+h_1+h_2,\qquad
 S_0=\frac{|b|^2+2\Re(a\bar c p)}{|a|^2}.
\]
The coefficient of \(u^2\) in \(D_p\) is \(-|a|^2S_0\).
For \(r=i+n\), \(l=i-n\) set
\[
 h=h_i,\qquad t=\omega^n,\qquad
 \rho=\frac{\overline{W[i]}}{U[i]}=\frac{s_i^3}{h^2}.
\]
The two identities
\begin{equation}\label{eq:3-rho}
 \rho U[i]=\overline{W[i]},\qquad
 \rho W[i]=\overline{U[i]}/h
\end{equation}
follow from the definition and \(D_p(h)=0\). The following cofactor
calculation applies to any coefficients of the form
Eq.~\eqref{eq:3-scale} satisfying the cube equations. It requires no
unitarity assumption on the fourth matrix.

The cyclic cofactor at \((r,l)\) uses the product at \((r+1,l+1)\)
and \((r-1,l-1)\) minus the product at \((r+1,l-1)\) and \((r-1,l+1)\).
Multiplying by \(p_n\) gives
\[
 p_n(\adj B)_{lr}
   =\lambda_n f_j(n)f_k(n)-f_i(n+1)f_i(n-1).
\]
In the first product the cross terms are
\(-(h_j+h_k)\bar s_i\). In the second the cross terms sum to
\(-x_i y_i\) since \(\omega+\omega^{-1}=-1\). Thus
\[
\begin{aligned}
 f_j(n)f_k(n)/\bar s_i
   &=h-S+\bar p t+\frac{p}{ht},\\
 f_i(n+1)f_i(n-1)/\bar s_i
   &=\rho\left(\bar p+\frac{\bar p^2}{h}t+\frac h t\right).
\end{aligned}
\]
Write \(p_n(\adj B)_{lr}/\bar s_i=A_0+A_1t+A_{-1}t^{-1}\).
Using \(t^3=1\) to multiply by \(\lambda_n=a+bt+ct^{-1}\) gives
\[
\begin{aligned}
 A_0&=a(h-S)+bp/h+c\bar p-\rho\bar p,\\
 A_1&=b(h-S)+a\bar p+cp/h-\rho\bar p^2/h,\\
 A_{-1}&=c(h-S)+ap/h+b\bar p-\rho h.
\end{aligned}
\]
For the constant coefficient, multiply \(aU[i]+bW[i]=\bar a\bar p\)
by \(\rho\) and apply Eq.~\eqref{eq:3-rho}. This yields
\[
\begin{aligned}
 \bar a\rho\bar p
   &=a(\bar a h-\bar c p)+b(\bar a p-\bar b h)/h,\\
 \bar a A_0
   &=-|a|^2S+|b|^2+\bar a c\bar p+a\bar c p
     =|a|^2(S_0-S).
\end{aligned}
\]
For the two other coefficients use \(b^2-ac=\bar b\) and
\(c^2-ab=\bar c\), followed again by Eq.~\eqref{eq:3-rho}. Explicitly,
\[
\begin{aligned}
 a A_1-b A_0
   &=\bar a\bar p-\bar b p/h-\rho\bar p U[i]/h\\
   &=\bar a\bar p-\bar b p/h-\bar p(\bar a h-\bar c p)/h
     =-aRp/h,\\
 a A_{-1}-c A_0
   &=\bar a p/h-\bar c\bar p-\rho W[i]\\
   &=\bar a p/h-\bar c\bar p-(\bar a p-\bar b h)/h
     =aR.
\end{aligned}
\]
Combining the coefficients proves
\begin{equation}\label{eq:3-cofactor}
 \frac{p_n(\adj B)_{lr}}{\bar s_i}
   =\lambda_n(S_0-S)+R\left(t^{-1}-\frac p h t\right).
\end{equation}
The expression in parentheses equals \(p_n\overline{B_{rl}}/\bar s_i\).
For a given fourth line, \(\adj B\) is proportional to \(B^\dagger\).
The constant Fourier coefficient on the right must therefore vanish,
so \(a(S_0-S)=0\). As \(a\ne0\) we have \(S=S_0\). The polynomials
\(D_p(u)\) and \(|a|^2\prod_{i<3}(u-h_i)\) now agree in degree three,
degree two and degree zero, the last by \(\prod_{i<3}h_i=|p|^2\).
Their difference is a multiple of \(u\) with the nonzero root \(h_0\).
Hence
\begin{equation}\label{eq:3-multiplicity}
             D_p(u)=|a|^2\prod_{i<3}(u-h_i)
\end{equation}
with all multiplicities, including a possible triple root.

\emph{Choosing the cube roots.}
Conversely suppose Eq.~\eqref{eq:3-multiplicity} holds with real roots.
Its constant term gives \(\prod_{i<3}h_i=|p|^2\). To compare the product
of the three prescribed cubes with \(p^3\), put
\(J_0=|a|^2\bar p-b\bar c p\). At \(u_0=a\bar p/b\) we have \(U(u_0)=0\),
\(W(u_0)=\bar a\bar p/b\) and \(\overline W(u_0)=J_0/b\).
At \(u_1=\bar c p/\bar a\) we have \(\overline W(u_1)=0\),
\(U(u_1)=J_0/\bar a\) and \(\overline U(u_1)=ap/\bar a\).
Evaluating Eq.~\eqref{eq:3-multiplicity} gives
\[
 \prod_{i<3}U[i]=\frac{b^3D_p(u_0)}{|a|^2}=\bar p^2J_0,\qquad
 \prod_{i<3}\overline{W[i]}
    =-\frac{\bar a^3 D_p(u_1)}{|a|^2}=pJ_0 .
\]
Here \(J_0\ne0\) since each \(U[i]\ne0\). The product of the three
right sides for \(s_i^3\) is \(|p|^4p/\bar p^2=p^3\).
Choose any two cube roots, then use the product constraint for the
third. Since \(|U[i]|^2=h_i|W[i]|^2\), these choices satisfy
\(|s_i|^2=h_i\). Any change of choices multiplies \(s_i\) by
\(\omega^{d_i}\) with \(\sum_i d_i=0\) modulo three. Exactly these
triples of exponents have the form \(d_i=d_0+mi\). Each \(y_i\) acquires
the same factor as \(x_i\), giving the asserted phase and band character.

\emph{Normalization.}
By Eq.~\eqref{eq:3-cofactor} and \(S=S_0\), the matrix just constructed
satisfies \(\adj B=RB^\dagger\). To exclude \(R=0\) we derive the
quartic identity that will also give the parameters of the quadruple.
Put \(v(u)=b\bar p-cu\). The cofactor identities for \(H\) and the
equalities \(\zeta=q+b^2/(ac)=1+qc^2/(ab)\) give
\[
\begin{aligned}
 bU-ucW&=ab\bar p+(c^2\bar p-b^2)u-acu^2
          =a\big((1+u)v-uR\big),\\
 bU-qcW&=(ab+qc^2)\bar p-(b^2+qac)u=a\zeta v.
\end{aligned}
\]
Subtract \(u/q\) times the squared modulus of the second expression
from that of the first. The mixed terms cancel. On the left we obtain
\[
 |b|^2(1-u/q)|U|^2+|c|^2(u^2-uq)|W|^2=|c|^2(u-q)D_p(u).
\]
On the right \(|\zeta|^2=q\). Dividing by \(|a|^2\) yields
\begin{equation}\label{eq:3-quartic}
 \mathcal P(u)=|(1+u)v(u)-uR|^2-u|v(u)|^2
        =|c/a|^2(u-q)D_p(u).
\end{equation}
If \(R=0\), the left side has the factor \(1+u+u^2\), whereas the
right side has only real roots. Hence \(R\ne0\).

We can now solve \(\lambda^2/\bar\lambda=1/R\) by fixing the modulus
and choosing one of three arguments. For \(T=\lambda B\) we get
\(\adj T=T^\dagger\). A nonzero singular matrix of order three has
rank one or two, in which cases its adjugate has rank zero or one,
respectively. Thus \(T\) is invertible. Taking determinants gives
\((\det T)^2=\overline{\det T}\), so \(|\det T|=1\).
Since \(TT^\dagger=(\det T)I\) is positive definite, \(\det T=1\) and
\(T\) is unitary. The same adjugate identity forces the scale condition
in Eq.~\eqref{eq:3-cubes} for any determinant-one representative.

Orthogonality to all three anchors follows from
Eq.~\eqref{eq:3-frequencies}. On each face containing \(T\) both frequencies
are nonzero, as seen on \(d=\pm1\) in the proof of Lemma~\ref{r:3.2}.
In the circulant form of that face both off-diagonal coefficients
are therefore nonzero. Its diagonal coefficient cannot vanish by
row orthogonality, and has modulus strictly below one by row
normalization. This proves regularity on every face and completes
the construction.
\end{proof}

\subsection{From the cubic to parameters for ordered quadruples}

The cubic used a distinguished face, the anchor triple. The factor
\(u-q\) in Eq.~\eqref{eq:3-quartic} restores this face. In particular the
four roots of \(\mathcal P\) are the numbers in
Eq.~\eqref{eq:3-orientation}, with \(h_3=q\). Let \(e_j\) denote the
elementary symmetric polynomial of degree \(j\) and write
\(h^{-1}=(1/h_0,1/h_1,1/h_2,1/h_3)\).

\begin{lemma}[Adjoining the fourth root and reversing the construction]\label{r:3.4}
For a regular quadruple in the coordinates of Lemma~\ref{r:3.3} put
\[
 C=v(1)-R,\qquad L=-C/c,\qquad M=C/(b\bar p),\qquad K=L+M-LM .
\]
Then \(L,M\) are nonzero roots of the respective quadratics
\begin{equation}\label{eq:3-record}
 \begin{aligned}
 L^2+(e_1(h)-1)L+e_2(h)&=0,\\
 M^2+(e_1(h^{-1})-1)M+e_2(h^{-1})&=0,
 \end{aligned}
\end{equation}
both of which have nonpositive discriminant.
Conversely, take any four labelled positive numbers \(h_i\) for which
both discriminants are nonpositive and independently choose a root
of each quadratic. Then \(K\ne0\) and \(L+qM\ne0\), where \(q=h_3\).
The formulas
\begin{equation}\label{eq:3-recover}
 \zeta=1+q-\frac{qK}{L+qM},\qquad \bar p=-\frac{cL}{bM}
\end{equation}
first determine regular anchors by Proposition~\ref{r:2.4} and
then a fourth line by Lemma~\ref{r:3.3}, with exactly the prescribed
\(h_i,L,M\).
\end{lemma}

\begin{proof}
For a given quadruple, evaluating the two formulas for
\(bU-ucW\) and \(bU-qcW\) at \(u=q\) gives
\[
 qR=\Delta v(q),\qquad \Delta=1+q-\zeta.
\]
We will also use the explicit dependence on \(p\),
\begin{equation}\label{eq:3-lm}
 L=\zeta-q-\frac{c\bar p}{a},\qquad
 M=\frac{\zeta-1}{q}-\frac{b}{a\bar p}.
\end{equation}
Indeed, substituting \(R\) into \(C\) gives
\(aC=(ab+\bar c)\bar p-(ac+\bar b)=c^2\bar p-b^2\).
Dividing by \(-ac\) or \(ab\bar p\) gives Eq.~\eqref{eq:3-lm}.

Write \(v(u)=v_0+v_1u\) with \(v_0=b\bar p\) and \(v_1=-c\).
Then \((1+u)v(u)-uR=v_0+Cu+v_1u^2\).
In \(\mathcal P(u)\) the terms \(2\Re(v_0\bar v_1)u^2\) cancel.
The full expansion is
\begin{equation}\label{eq:3-expand}
\begin{aligned}
 \mathcal P(u)
   &=|v_0|^2+(2\Re M-1)|v_0|^2u+|C|^2u^2\\
   &\quad +(2\Re L-1)|v_1|^2u^3+|v_1|^2u^4\\
   &=|v_1|^2\prod_{i=0}^3(u-h_i),
\end{aligned}
\end{equation}
where the last equality follows from Eqs.~\eqref{eq:3-multiplicity}
and \eqref{eq:3-quartic}. Comparing the coefficients of \(u^3,u^2\)
gives \(2\Re L=1-e_1(h)\) and \(|L|^2=e_2(h)\). Comparing in reverse
order after division by \(|v_0|^2\) gives \(2\Re M=1-e_1(h^{-1})\) and
\(|M|^2=e_2(h^{-1})\). Thus the roots of the first quadratic are
\(L,\bar L\) and those of the second are \(M,\bar M\). Positivity of
the \(h_i\) implies \(L,M,C\ne0\). As \(C=v_1 L=v_0 M\) we have
\begin{equation}\label{eq:3-proportional}
 (b\bar p,-c,R)=\frac{-c}{M}(L,M,K).
\end{equation}
Since \(R\ne0\) by Lemma~\ref{r:3.3}, also \(K\ne0\). Now
\(qK=\Delta(L+qM)\), which proves the remaining nonvanishing claim
and Eq.~\eqref{eq:3-recover} for the original quadruple.

For the converse, start with the prescribed \(h,L,M\). The discriminant
assumptions give the same formulas for the real parts and moduli of
\(L,M\), including when a quadratic has a double root. In particular
\(L,M\ne0\) and
\[
 |L/M|^2=\frac{e_2(h)}{e_2(h^{-1})}=\prod_{i=0}^3 h_i .
\]
Apply the expansion in Eq.~\eqref{eq:3-expand} to \((v_0,v_1,R)=(L,M,K)\).
The middle coefficient inside the square is now \(L+M-K=LM\).
The constant coefficient is \(|L|^2=|M|^2\prod_i h_i\), and the other
four coefficients agree by the formulas for the real parts and moduli.
Hence, with \(w(u)=L+uM\),
\begin{equation}\label{eq:3-inversequartic}
   |(1+u)w(u)-uK|^2-u|w(u)|^2
       =|M|^2\prod_{i=0}^3(u-h_i).
\end{equation}
If \(K=0\), the nonreal roots of \(1+u+u^2\) give a contradiction.
At \(u=q\) the right side vanishes, so \(w(q)=0\) would imply \(qK=0\).
Dividing the equality at \(q\) by \(|w(q)|^2\) now gives \(|\zeta|^2=q\)
for Eq.~\eqref{eq:3-recover}. In particular \(\zeta\ne0\). If \(\zeta=1\),
then \(q=1\) and \(K=L+M\), contradicting \(LM\ne0\).

Construct \(H\) with this \(\zeta\) as in Proposition~\ref{r:2.4} and
use Lemma~\ref{r:2.5} for the common band coordinates. Define \(p\)
by Eq.~\eqref{eq:3-recover}, and compute \(v\) and \(R\) from \(H,p\).
Then \(v(u)=(-c/M)w(u)\), and \(qR=\Delta v(q)\) gives
\(R=(-c/M)K\) since \(qK=\Delta w(q)\). This proves
Eq.~\eqref{eq:3-proportional} for the reconstructed data. In particular
\(C=(-c/M)LM\), recovering both chosen roots. Multiplying
Eq.~\eqref{eq:3-inversequartic} by \(|c/M|^2\) and using
Eq.~\eqref{eq:3-quartic} yields
\[
 |c/a|^2(u-q)D_p(u)=|c|^2\prod_{i=0}^3(u-h_i).
\]
Cancel exactly one factor \(u-q\) on each side, even if other entries
of \(h\) also equal \(q\). The remaining cubic has the prescribed three
roots with their multiplicities. Applying Lemma~\ref{r:3.3} in the
specified band order and reading back Eq.~\eqref{eq:3-scale} completes
the proof.
\end{proof}
We now recover the chosen roots of the two quadratics directly from
the matrices. Interchanging the two adjoints in a trace of length
four separates the contributions of \(L\) and \(M\) even when every
\(g_i\) is real.

\begin{lemma}[Four-factor traces and changes of order]\label{r:3.5}
Let \(U_0,U_1,U_2,U_3\) be a regular orthogonal quadruple with
determinant-one representatives. For \(i\ne j\), choose \(k,l\) so
that \((i,k,l,j)\) is even. Define \(E_{ij},E'_{ij}\) by
\begin{equation}\label{eq:3-traces}
\begin{aligned}
 -\tfrac13\tr(U_k^\dagger U_iU_l^\dagger U_j)
     &=\omega E_{ij}+\omega^2 E'_{ij},\\
 -\tfrac13\tr(U_l^\dagger U_iU_k^\dagger U_j)
     &=\omega^2 E_{ij}+\omega E'_{ij}.
\end{aligned}
\end{equation}
The following formulas give the same two numbers for every pair
\(i,j\).
\begin{equation}\label{eq:3-amplitudes}
 A_-:=L/K=Y_iY_j E_{ij},\qquad
 A_+:=M/K=\frac{E'_{ij}}{\bar Y_i\bar Y_j}.
\end{equation}
In particular,
\begin{equation}\label{eq:3-face-data}
 \ell_i:=\frac{E'_{i3}}{E_{i3}}=q h_i\frac{M}{L}\quad(i<3),
 \qquad
 g_i=\frac{2(L+h_iM)}{(1+h_i)K}\quad(0\le i\le3).
\end{equation}
An even permutation permutes the four \(h_i\) and preserves \(L,M\).
An odd permutation also inverts each \(h_i\) and interchanges \(L,M\).
The labelled \(h_i\) and any one nonreal \(g_i\) determine the record.

For fixed ordered anchors and a compatible record, the fourth lines
form a single orbit of size three under the band character \(D\).
The projective left-right stabilizer fixing each of the four lines
is trivial.
\end{lemma}

\begin{proof}
The coefficient matrix in Eq.~\eqref{eq:3-traces} has determinant
\(\omega^2-\omega\ne0\). To check the effect of the choice of
representatives, multiply \(U_r\) by \(\mu_r\) with \(\mu_r^3=1\).
Both traces acquire the factor \(\mu_i\mu_j/(\mu_k\mu_l)\).
By the mixed determinant formula in Lemma~\ref{r:2.1}, \(m_i\)
acquires \(\prod_{r\ne i}\mu_r\), so \(Y_i\) acquires its inverse.
Thus both expressions involving \(E_{ij},E'_{ij}\) in
Eq.~\eqref{eq:3-amplitudes} are unchanged. Common left and right
multiplication preserving determinant one leaves the traces and
mixed determinant coefficients unchanged as well. We may therefore
compute in the band coordinates of Lemma~\ref{r:2.5}.

\smallskip
\noindent\emph{The pairs ending in \(3\).}
Take \(j=3\), so \(i,k,l\) are cyclically ordered modulo three.
Apply \(-\mathcal L_i\) from Eq.~\eqref{eq:2-L}. The four matrices in
the order \(i,k,l,3\) become
\[
 \diag_r(\lambda_{-r}),\quad X,\quad X^2,\quad -\lambda\mathcal L_i B.
\]
The diagonal entry of \(\mathcal L_i B\) in position \(-n\) is
\(\lambda_n f_i(n)\). Conjugating the first diagonal matrix by the
shifts in the two traces gives, respectively,
\[
 \frac{\lambda}{3}\sum_n\lambda_{n-1}\lambda_n f_i(n),
 \qquad
 \frac{\lambda}{3}\sum_n\lambda_{n+1}\lambda_n f_i(n).
\]
Since \(\prod_n\lambda_n=1\) and each \(\lambda_n\) has modulus one,
\(\lambda_{n-1}\lambda_n=\bar\lambda_{n+1}\).
The constant Fourier coefficient of
\(\bar\lambda_{n+1} f_i(n)\) is
\(\omega\bar c y_i+\omega^2\bar b x_i\), and replacing \(n+1\)
by \(n-1\) in the eigenvalue interchanges the two weights. Thus
\begin{equation}\label{eq:3-read-e}
 E_{i3}=\lambda\bar c y_i,\qquad E'_{i3}=\lambda\bar b x_i,
 \qquad \ell_i=(\bar b/\bar c)z_i.
\end{equation}
Now \(\bar s_i y_i=-\bar p\), \(x_i=s_i\) and
\(\lambda^2/\bar\lambda=1/R\). Using \(Y_3=-b/\bar c\) and
Eq.~\eqref{eq:3-faces} gives
\[
 Y_iY_3 E_{i3}=\frac{b\bar p}{R},\qquad
 \frac{E'_{i3}}{\bar Y_i\bar Y_3}=-\frac{c}{R}.
\]
These are \(L/K,M/K\) by Eq.~\eqref{eq:3-proportional}. Taking the ratio
of the two trace coefficients gives
\(\ell_i=|Y_iY_3|^2 M/L\), with \(|Y_iY_3|^2=h_iq\).
For the face values, Eq.~\eqref{eq:3-faces} yields
\[
 \frac{1+h_i}{2}g_i
 =Y_i m_i=-\frac{\bar s_i}{R}(by_i+cx_i)
 =\frac{b\bar p-ch_i}{R}=A_-+h_i A_+.
\]
For face \(3\), the corresponding equality follows from
\[
 Y_3m_3=-ab/\bar c=q/\Delta=(L+qM)/K
\]
by Eqs.~\eqref{eq:2-delta} and \eqref{eq:3-recover}.

\smallskip
\noindent\emph{Changing the distinguished position.}
Under a permutation, the orientation of each face, including the
factor \((-1)^i\) for its omitted position, changes by the sign of
the whole permutation. Indeed, moving the omitted position to the
front has sign \((-1)^i\). Thus an odd permutation replaces the
corresponding \(h\) by \(1/h\). Since \(Z'=g/m\) on the face is
symmetric, this sends \(Y\) to \(Y/h=1/\bar Y\).

Interchange positions \(i\) and \(3\) and compute the traces again
for the same positions \(i,3\). Cyclicity of the trace interchanges
the two left sides of Eq.~\eqref{eq:3-traces}, hence interchanges
\(E_{i3}\) and \(E'_{i3}\). Together with the change in the \(Y\)'s
this interchanges \(A_-\) and \(A_+\). Since
\begin{equation}\label{eq:3-recover-roots}
 L=\frac{A_-+A_+-1}{A_+},\qquad
 M=\frac{A_-+A_+-1}{A_-},
\end{equation}
the same transposition swaps \(L,M\). These transpositions generate
all permutations, proving the rule. To obtain Eq.~\eqref{eq:3-amplitudes}
for any ordered pair, apply the case of positions \(0,3\) to the even
order \((i,k,l,j)\).

If \(w=(1+h_i)g_i/2\) is nonreal, the equation
\(w(L+M-LM)=L+h_iM\) determines either root given the other. For
example, the coefficient of \(M\) in
\[
 [w(1-L)-h_i]M=(1-w)L
\]
cannot vanish since the right side is nonzero. The analogous right
side for \(L\) is \((h_i-w)M\ne0\). Thus two distinct choices giving
the same \(w\) would have to differ in both roots. Changing both
roots of the two real quadratics conjugates \(w\), a contradiction.

\smallskip
\noindent\emph{The remaining freedom.}
With the anchors in fixed band coordinates, Eq.~\eqref{eq:3-recover}
determines \(p\). By Lemma~\ref{r:3.3}, the possible fourth lines
are precisely those of \(B,DB,D^2B\). Every band of \(B\) is
nonzero, so neither nonidentity character fixes its line.
Lemma~\ref{r:2.5} exhausts the projective stabilizer of the ordered
anchors, which proves the last assertion.
\end{proof}

\begin{theorem}[Classification of regular quadruples]\label{r:3.6}
Ordered regular orthogonal quadruples of unitary lines, up to common
left and right unitaries, are in bijection with the records
\[
 (h_0,h_1,h_2,h_3,L,M).
\]
The four labelled numbers \(h_i\) are positive. Both quadratics in
Eq.~\eqref{eq:3-record} must have nonpositive discriminant, and \(L,M\)
are independent choices of one root of each, counting a double root
only once. For unordered quadruples take the orbits of these records
under the permutation rule of Lemma~\ref{r:3.5}.
\end{theorem}

\begin{proof}
Given a record, set \(q=h_3\) and use Lemma~\ref{r:3.4} to recover
\(\zeta\) and then \(p\), with the anchors obtained from
Proposition~\ref{r:2.4} and Lemma~\ref{r:2.5}. The remaining cubic
has the three labelled roots \(h_0,h_1,h_2\), with multiplicities.
Lemma~\ref{r:3.3} constructs a fourth line by assigning \(h_i\) to
band \(i\). The proportionality in Eq.~\eqref{eq:3-proportional}
and the face computation in Lemma~\ref{r:3.5} give back the
prescribed record.

Conversely, from a given quadruple take determinant-one
representatives, compute the four oriented face values \(h_i\), and
use any pair in Eqs.~\eqref{eq:3-traces}, \eqref{eq:3-amplitudes} and
\eqref{eq:3-recover-roots} to read off \(L,M\).
Lemma~\ref{r:3.4} gives the required constraints, and
Lemma~\ref{r:3.5} proves independence of the choices.

Finally, equal records give the same \(\zeta\). Align the ordered
anchors by Proposition~\ref{r:2.4}. In these common coordinates the
two fourth lines differ by a power of \(D\), which preserves each
anchor line. This proves injectivity. Allowing a relabelling now
gives exactly the stated orbit relation.
\end{proof}

The four faces also satisfy identities that retain the phases of their
mixed determinants. We will need the product of the four \(Z'_i\) in
Section~\ref{sec:6}.

\begin{lemma}[An affine relation and a product over the faces]\label{r:3.7}
For a regular orthogonal quadruple with determinant-one representatives,
put
\[
 t_i=\frac{h_i-1}{h_i+1}=(-1)^i\frac{\chi_i}{1-Q_i},\qquad
 c_*=\frac{L+M}{K},\qquad d_*=\frac{M-L}{K}.
\]
The four face values lie on a common affine line, possibly collapsing
to a point,
\begin{equation}\label{eq:3-linear}
 g_i=c_*+d_*t_i\qquad(0\le i\le 3).
\end{equation}
For \(g\in\C\) and \(t\in\R\) define
\[
 \mathcal F(g,t)=(1-t^2)^2-4(1-t^2)\Re g+(3+t^2)|g|^2.
\]
The following polynomial identity holds, including repeated values
of \(t_i\).
\begin{equation}\label{eq:3-factor}
 \mathcal F(c_*+d_*t,t)=(1+|d_*|^2)\prod_{i=0}^3(t-t_i).
\end{equation}
Moreover, the numbers \(Z'_i=g_i/m_i\) satisfy
\begin{equation}\label{eq:3-phases}
 (4-|Z'_i|^2)g_i=2|Z'_i|^2+(Z'_i)^3,\qquad
 \prod_{i=0}^3 Z'_i=\frac{4(c_*^2-d_*^2)}{1+|d_*|^2}.
\end{equation}
\end{lemma}

\begin{proof}
The affine relation is Eq.~\eqref{eq:3-face-data} with
\(2/(1+h_i)=1-t_i\). Divide the quartic in Eq.~\eqref{eq:3-quartic}
by \(|R|^2\), using \(v(u)/R=A_-+uA_+\), to obtain
\begin{equation}\label{eq:3-divided}
 |A_+|^2\prod_i(u-h_i)
 =\big|(1+u)(A_-+uA_+)-u\big|^2-u|A_-+uA_+|^2.
\end{equation}
At \(u=-1\) this gives
\[
 |A_+|^2\prod_i(1+h_i)=1+|d_*|^2.
\]
For \(t\ne1\), set \(u=(1+t)/(1-t)\) and \(g=c_*+d_*t\).
Then
\[
 (1-t)(A_-+uA_+)=g,\qquad (1-t)(u-h_i)=(1+h_i)(t-t_i).
\]
Multiplying Eq.~\eqref{eq:3-divided} by \((1-t)^4\) turns its right
side into \(|2g-(1-t^2)|^2-(1-t^2)|g|^2=\mathcal F(g,t)\).
This proves Eq.~\eqref{eq:3-factor} as a polynomial identity.

On a single face suppress \(i\). Since \(\theta=m^3\) and
\(Q=|m|^2\), we have
\[
 Z'=\frac{2(\bar m-m^2)}{1-Q},\qquad Z'+m\overline{Z'}=2\bar m.
\]
Substituting the second equality into its conjugate gives
\((4-|Z'|^2)m=2\overline{Z'}+(Z')^2\).
Multiplication by \(Z'\) yields the first identity in
Eq.~\eqref{eq:3-phases}.

For the product, compare \((i,k,l,j)\) with the even order
\((k,i,j,l)\). Taking adjoints inside the traces and using cyclicity
conjugates each left side of Eq.~\eqref{eq:3-traces}. Conjugation
interchanges the weights \(\omega,\omega^2\), so
\(E_{kl}=\overline{E'_{ij}}\). By Eq.~\eqref{eq:3-amplitudes},
\[
 \frac{A_-}{Y_kY_l}=\bar A_+Y_iY_j,\qquad
 \prod_iY_i=\frac{A_-}{\bar A_+}.
\]
Finally \(Z'_i=2Y_i/(1+h_i)\), whence
\[
 \prod_i Z'_i=\frac{16 A_-}{\bar A_+\prod_i(1+h_i)}
 =\frac{16 A_-A_+}{1+|d_*|^2}
 =\frac{4(c_*^2-d_*^2)}{1+|d_*|^2}.
\]
\end{proof}

\subsection{Two extensions and the possible cardinalities}

We keep the anchors fixed and exchange the two Fourier modes on each
band, weighting them by the circulant coefficients of the anchors.
The effect on the three roots is a scaled reciprocal map.

\begin{lemma}[Root exchange and a cycle of the anchors]\label{r:3.8}
In the band coordinates of a regular orthogonal quadruple define
\(\mathcal J\) on the orthogonal complement of the three anchors by
\[
 \mathcal J\colon (x_i,y_i)\longmapsto(cy_i,bx_i)
 \qquad(0\le i<3).
\]
For the fourth line represented by \(B\), the matrices
\(D^m\mathcal J B\), \(m=0,1,2\), represent exactly the fourth
lines for the new record
\begin{equation}\label{eq:3-change}
 \begin{aligned}
 h'_i&=q/h_i\quad(i<3), & h'_3&=q,\\
 L'&=1+q(M-1), & M'&=1+(L-1)/q.
 \end{aligned}
\end{equation}
Each can be scaled to a unitary, and \(D\mathcal J B,D^2\mathcal J B\)
are both orthogonal to \(B\).

A common left-right action cycling the anchors and fixing the fourth
line exists if and only if \(h_0=h_1=h_2\). Every such action fixes
each of the fourth lines for both the original and the exchanged
record.
\end{lemma}

\begin{proof}
Set \(\bar p'=bq/(c\bar p)\). Use subscripts \(p,p'\) on \(U,W\)
to indicate the parameter in the cubic of Lemma~\ref{r:3.3}.
For real \(u\ne0\), direct substitution gives
\[
 U_{p'}(q/u)=\frac{bq}{c\bar p u}W_p(u),\qquad
 W_{p'}(q/u)=\frac{q}{\bar p u}U_p(u).
\]
Since \(|b/c|^2=q\), we get
\[
 u^3D_{p'}(q/u)
 =\frac{q^3}{|p|^2}\bigl(|U_p(u)|^2-u|W_p(u)|^2\bigr)
 =-\frac{q^3}{|p|^2}D_p(u).
\]
All roots are nonzero, so \(h_i\mapsto q/h_i\) accounts for every
root with its multiplicity. The anchors retain \(h_3=q\).
In Eq.~\eqref{eq:3-lm} the same substitution gives
\[
 \begin{aligned}
 L'&=\zeta-q-\frac{bq}{a\bar p}=1+q(M-1),\\
 M'&=\frac{\zeta-1}{q}-\frac{c\bar p}{aq}=1+(L-1)/q .
 \end{aligned}
\]

We next check that the actual band coefficients realize this record.
Take \(\rho^3=p'\bar p\), so \(|\rho|^2=q\), and set
\(s'_i=\rho/\bar s_i\). These have product \(p'\) and squared
moduli \(h'_i\). By the two substitution formulas and
Eq.~\eqref{eq:3-cubes},
\[
 (h'_i)^2\frac{\overline{W_{p'}(h'_i)}}{U_{p'}(h'_i)}
 =\frac{q^2c\bar p}{bp}\,
    \frac{\overline{U_p(h_i)}}{h_i^2 W_p(h_i)}
 =\frac{p'\bar p}{\bar s_i^3}=(s'_i)^3,
\]
where \(q^2c/b=q\bar b/\bar c\).
For cyclic \(i,j,k\), the two new coefficients are
\[
 (s'_i,-\bar s'_j\bar s'_k)
 =\left(\frac{\rho}{\bar s_i},-\frac{\bar\rho^2s_i}{p}\right)
 =-\frac{\rho}{c\bar p}\,(cy_i,bx_i).
\]
Here \(y_i=-\bar p/\bar s_i\) and
\(\bar\rho^3=bqp/(c\bar p)\). The factor is common to all bands.
Lemmas~\ref{r:3.3} and~\ref{r:3.4} therefore give a unitary
representative, and Lemma~\ref{r:3.5} gives the full character orbit.

The two Fourier modes are orthogonal and each has squared norm
three. The contribution of band \(i\) to
\(\tr(B^\dagger\mathcal J B)/3\) is
\[
 c\bar x_i y_i+b\bar y_i x_i=-c\bar p-bp.
\]
This value is independent of \(i\). Multiplying the bands by
\(\omega^{mi}\) annihilates their sum for \(m=1,2\).
All three images remain in the orthogonal complement of the anchors.

Finally, a cycle of the anchors is even. By Lemma~\ref{r:3.5}
it preserves the record precisely when \(h_0=h_1=h_2\), and by
Theorem~\ref{r:3.6} preservation of the record is equivalent to
realizability by a common left-right action fixing the fourth line.
For the forward cycle, composing the action with \(P^{-1}\) fixes
the ordered anchors. Thus the action is \(PD^r\) up to a scalar
by Lemma~\ref{r:2.5}. The inverse cycle is treated with \(P^{-1}D^r\).
Both \(P\) and \(D\) commute with \(\mathcal J\) on the band
coefficients, and \(DP=\omega PD\). Hence fixing the line of \(B\)
forces the action to fix every line of \(D^mB\) and
\(D^m\mathcal J B\).
\end{proof}

\begin{theorem}[Extension of quadruples]\label{r:3.9}
Every four pairwise orthogonal \(3\times3\) unitaries admit at least
two distinct unitary lines orthogonal to all four.
\end{theorem}

\begin{proof}
If the quadruple contains an endpoint triple, Lemma~\ref{r:2.3}
extends it to nine unitaries. Otherwise apply Lemma~\ref{r:3.8}.
For \(m=1,2\), choose a unitary representative \(V_m\) of
\(D^m\mathcal J B\). Its squared norm is three, and its four mixed
inner products with the given quadruple vanish. Thus each of the
two augmented families has Gram matrix \(3I_5\). The lines are
distinct, since their bandwise ratios \(\omega^i\) cannot be
constant on all three nonzero bands. Undoing the common coordinate
change preserves these conclusions and restores the original
quadruple.
\end{proof}

The theorem makes no claim that the two fifth lines are mutually
orthogonal or that they exhaust all choices.

\begin{proposition}[Cardinality restriction]\label{r:3.10}
A UMEB in \(\C^3\otimes\C^3\) has either five or six members.
\end{proposition}

\begin{proof}
Theorems~\ref{r:2.6} and~\ref{r:3.9} exclude sizes at most four.
Suppose the family has \(9-d\) members, with \(d=1\) or \(2\).
Let \(B_1,\ldots,B_d\) be a Hilbert--Schmidt orthonormal basis of
its orthogonal complement. Adjoining these matrices to the given
unitaries divided by \(\sqrt3\) yields an orthonormal matrix basis.
For any such basis \((T_j)\), both
\(\sum_j T_jT_j^\dagger\) and \(\sum_j T_j^\dagger T_j\) equal
\(3I\), as one sees on the matrix units and by invariance under
unitary changes of basis. Subtracting the contribution of the
given unitaries gives
\[
 \sum_{j=1}^d B_jB_j^\dagger
 =\sum_{j=1}^d B_j^\dagger B_j
 =3I-\frac{9-d}{3}I=\frac d3 I.
\]
For \(d=1\), \(\sqrt3 B_1\) is unitary.

For \(d=2\) use a singular value decomposition to make \(B_1\)
diagonal and nonnegative by common left and right multiplication.
Then
\[
 B_2B_2^\dagger=B_2^\dagger B_2=\tfrac23 I-B_1^2 .
\]
Thus \(B_2\) is normal and commutes with \(B_1^2\), hence with
its nonnegative square root \(B_1\). A common conjugation makes
both matrices diagonal. Their diagonal vectors are two orthonormal
columns of length three. Complete them by a third column \(w\)
to a unitary matrix. The displayed equality gives squared row norm
\(2/3\) for the first two columns together, so \(|w_r|^2=1/3\)
for every \(r\). The vectors
\[
 (\omega^r w_r)_{r=0}^2,\qquad (\omega^{-r} w_r)_{r=0}^2
\]
are orthonormal and orthogonal to \(w\) by character summation.
They therefore lie in the span of the first two columns.
Multiplying each by \(\sqrt3\) gives the diagonal of a unitary in
the complement. Reversing the coordinate changes completes the
original family to nine in this case as well.
\end{proof}

\subsection{A symmetry theorem for six lines}

An extension of five lines to six can be detected by examining
how a symmetry of the six lines would act on the given five.
We state the structural result here and give its proof in
Section~\ref{sec:6}. Recall that a single three-cycle fixes the other
three lines, while a double three-cycle moves all six.

\begin{theorem}[Order-three symmetry]\label{r:3.11}
Every regular family of six pairwise orthogonal \(3\times3\)
unitaries admits a common left-right unitary action inducing a
single or a double three-cycle on its lines. If no action induces
a single three-cycle, the family is equivalent to a member of the
block model in Lemma~\ref{r:5.4}, with the full range of angles
allowed there.
\end{theorem}

The hypothesis includes families that admit a seventh line. This
scope is important in Theorem~\ref{r:4.2}, where an arbitrary sixth
line may be adjoined and only the existence of the permutation is
needed. The classification in Theorem~\ref{r:5.9} also uses the
block representation in the absence of a single three-cycle.
\section{Classification of five-element UMEBs}\label{sec:4}

\subsection{Testing a given family for extendibility}

Fix three ordered anchors in a regular family of five orthogonal unitary
lines. Write the family in the band coordinates of Lemma~\ref{r:2.5} as
\((G_0,G_1,G_2,W,V)\). We use \(G_i\) for the anchor lines, taking
\(-G_i\) as representatives when determinant one is required.
For each of the last two lines, form the column
of three trace ratios from Lemma~\ref{r:3.5}. For example, the column
for \(W\) has entries
\begin{equation}\label{eq:4-ratios}
 \ell_i(W)=\frac{E'_{i3}}{E_{i3}}
 =\frac{\bar b}{\bar c}z_i
 =-\frac{\bar b}{\bar c\,\bar p}h_i,\qquad i=0,1,2,
\end{equation}
where the quadruple is \((G_0,G_1,G_2,W)\).
We use primes on \(p,h_i,z_i,s_i\) for the data of the second
quadruple, with \(V\) in place of \(W\). The two columns can be
computed by traces in the original coordinates. Indeed, independent
rephasing multiplies the two defining traces of \(E_{i3},E'_{i3}\)
by a common phase, which cancels in their ratio. Band coordinates
will give explicit extensions.

\begin{lemma}[Two ways to construct a sixth line]\label{r:4.1}
Either of the following conditions suffices for an extension.
\begin{enumerate}
\item Each column is constant. The two constants may differ.
\item For some \(s\) modulo three, \(\ell_i(V)=\ell_{i-s}(W)\) for
all \(i\). This includes \(s=0\).
\end{enumerate}
In the first case at least one of \(DW\) and \(D^{-1}W\) can be adjoined.
In the second case \(V\sim P^sD^mW\) for some \(m\), and one can
adjoin \((P^sD^m)^2W\).
\end{lemma}

\begin{proof}
Put
\[
 u_i=\sum_{n=0}^2\overline{[W]_{in}}[V]_{in}.
\]
In the first case, \(z_i\) is constant and the \(h_i\) are equal
by Eq.~\eqref{eq:4-ratios}. The pair of Fourier coefficients on band
\(i\) is proportional to \((1,1/z_i)\) with first coefficient
\(\lambda s_i\) of modulus \(|\lambda|\sqrt{h_i}\), by
Lemmas~\ref{r:3.2} and~\ref{r:3.3}. Thus the three bands of \(W\)
have equal norm. Their squared norms sum to \(3\), so
\(\langle W,D^{\pm1}W\rangle=1+\omega+\omega^2=0\).
The same description for \(V\) shows that the \(u_i\) have equal
modulus, since on each side only the phase of the coefficient pair
can vary with \(i\). If they all vanish, either choice works.
Otherwise \(\sum_i u_i=0\) gives \(u_i=u_0\omega^{mi}\) with
\(m=1\) or \(-1\). Indeed, dividing by \(u_0\) leaves two unit
numbers with sum \(-1\). We obtain
\[
 \langle D^{-m}W,V\rangle
 =\sum_i\omega^{mi}u_i=u_0\sum_i\omega^{2mi}=0 .
\]

In the second case the band ratios satisfy \(z'_i=z_{i-s}\).
For either quadruple, \(z_i=-h_i/\bar p\) and
\(\prod_i h_i=|p|^2\) imply
\(\prod_i |z_i|=1/|p|\). Hence the ratios determine
\(h_i=|p|\,|z_i|\) and then \(\bar p=-h_i/z_i\).
It follows that \(p'=p\) and \(h'_i=h_{i-s}\).
The cubic construction in Lemma~\ref{r:3.3} now gives
\(V\sim P^sD^mW\), since the shifted cube roots give one solution
and the remaining freedom is a common phase and a band character.
The operator \(T=P^sD^m\) satisfies \(T^3=\id\) by \(DP=\omega PD\).
Applying \(T\) and \(T^2\) to \(W\perp TW\) proves that \(T^2W\)
is orthogonal to both \(TW\) and \(W\).

All these operators act by left and right unitaries and preserve
the set of anchor lines. Each extension selected in this way is therefore
unitary and orthogonal to the anchors, giving Gram matrix \(3I_6\).
\end{proof}

\begin{theorem}[Extendibility criterion]\label{r:4.2}
A regular family of five orthogonal unitary lines is a UMEB if
and only if neither condition of Lemma~\ref{r:4.1} holds for any
of its ten triples of anchors. One ordering per triple suffices,
and triples with \(q=1\) must be included.
\end{theorem}

\begin{proof}
A cyclic permutation of the anchors shifts the entries of both
columns by the same amount. An odd permutation reverses their cyclic
order and takes entrywise reciprocals, up to a common shift.
Indeed, reversing the orientation interchanges \(E_{i3}\) and
\(E'_{i3}\) by their defining traces. These operations preserve
both tests, as does exchanging the columns.

Lemma~\ref{r:4.1} proves that either condition rules out a UMEB.
Conversely, suppose a sixth line can be adjoined. The resulting
family contains a regular quadruple, so it is regular by
Lemma~\ref{r:2.3}. Theorem~\ref{r:3.11}, proved in
Section~\ref{sec:6}, supplies a left and right unitary action
inducing a single or a double three-cycle. Whenever this action
permutes our chosen anchors by a shift \(s\), it has the form
\(P^sD^m\) up to a scalar in their band coordinates. In fact,
removing \(P^s\) leaves an action fixing each anchor line, to
which Lemma~\ref{r:2.5} applies.

If the new line is fixed, the action induces a single three-cycle.
Take the three moving lines as anchors. Then \(s\ne0\), and the
two remaining old lines are each fixed. Since a character leaves
the ratios unchanged, each of their columns is invariant under a
nonzero shift and hence constant.

If the new line moves, call its two orbit companions \(W,V\) in
the order in which the action sends \(W\) to \(V\). The three
other old lines are preserved as a set. On these anchors the
action induces a shift, possibly zero. Consequently the column of
\(V\) is the shift by \(s\) of the column of \(W\).
\end{proof}

\subsection{Constructing five lines from three complex numbers}

After the anchors have been fixed, each quadruple record specifies
a fourth line up to a power of \(D\). For two such records one
must choose their relative power so that the resulting lines are
orthogonal. The exceptional case in which all three powers work
will also be needed in Section~\ref{sec:5}.

\begin{lemma}[Reciprocal roots and the relative character]\label{r:4.3}
Let \(W,V_0\) each form a regular orthogonal quadruple with the
same ordered anchors, and put
\[
 F_m=\langle W,D^mV_0\rangle,\qquad m\in\mathbb Z/3\mathbb Z .
\]
All three \(F_m\) vanish if and only if
\[
 p'=-1/\bar p,\qquad h'_i=1/h_i\quad(i=0,1,2).
\]
For given \(W\) the second quadruple with these data exists if
and only if
\begin{equation}\label{eq:4-reciprocal}
 q=1,\qquad \Re(c\bar b p)=0 .
\end{equation}
If \(q\ne1\) and some \(F_m\) vanishes, exactly one index \(m\)
satisfies \(F_m=0\) and \(F_{m-1}\ne0\). For \(V=D^mV_0\) this
is equivalent to
\begin{equation}\label{eq:4-position}
 W\perp V,\qquad DW\not\perp V .
\end{equation}
\end{lemma}

\begin{proof}
Retain \(u_i\) from the preceding construction, now with \(V_0\)
in place of \(V\). The \(F_m=\sum_i\omega^{mi}u_i\) vanish
simultaneously precisely when all \(u_i=0\), by Fourier inversion.
Set
\[
 r_i=\bar s_i s'_i,\qquad N_i=h_i h'_i=|r_i|^2,\qquad
 \Pi=\bar p p'=\prod_i r_i.
\]
With \(\lambda,\lambda'\) the normalizing scalars for the two
quadruples, orthogonality of the two band frequencies gives, for
cyclic \(i,j,k\),
\begin{equation}\label{eq:4-inner}
 \frac{u_i}{3\bar\lambda\lambda'}
 = r_i+\bar r_j\bar r_k
 = r_i\left(1+\frac{\bar\Pi}{N_i}\right).
\end{equation}
Thus all \(N_i=-\bar\Pi\) if all \(u_i=0\). Their product equals
\(|\Pi|^2\), so the common positive value is \(1\) and
\(\Pi=-1\). The converse follows from the same formula.

To check existence at \(p'=-1/\bar p\), let \(S(p)\) and \(B(p)\)
denote the sum and the sum of pairwise products of the roots of
\(D_p\) in Lemma~\ref{r:3.3}. Expanding the cubic yields
\[
 \begin{aligned}
 |a|^2 S(p)&=|b|^2+2\Re(a\bar c p),\\
 |a|^2 B(p)&=|c|^2|p|^2+2\Re(b\bar a p).
 \end{aligned}
\]
The product of the new roots is already \(1/|p|^2\).
Reciprocity of the two multisets, with multiplicities, therefore
amounts to
\[
 |p|^2 S(p')=B(p),\qquad |p|^2 B(p')=S(p).
\]
Substitution of \(p'=-p/|p|^2\) and use of
\(a\bar c+b\bar a=-c\bar b\) turn these equations into
\[
 (|c|^2-|b|^2)|p|^2=2\Re(c\bar b p)=|b|^2-|c|^2 .
\]
Since \(q=|b/c|^2\), this is exactly
Eq.~\eqref{eq:4-reciprocal}. When it holds, the new roots are real
and positive, and Lemma~\ref{r:3.3} realizes them in the required
order.

For \(q\ne1\) at least one \(F_m\) is nonzero. If one or two of
the three cyclic positions are zeros, precisely one zero
is preceded by a nonzero entry. Finally,
\(\langle DW,D^mV_0\rangle=F_{m-1}\), which proves
Eq.~\eqref{eq:4-position}.
\end{proof}

\begin{proposition}[Construction and compatibility]\label{r:4.4}
Take nonzero complex numbers \(\zeta,x,y\) with
\(q=|\zeta|^2\ne1\). The following procedure, when successful,
produces a regular ordered family \((G_0,G_1,G_2,W,V)\) of five
orthogonal unitary lines. Its ordered equivalence class is independent
of the choices of cube roots.

Choose \(a,b,c\) and the band representatives of the anchors from
\(\zeta\) by Proposition~\ref{r:2.4} and Lemma~\ref{r:2.5}.
For the first column put
\begin{equation}\label{eq:4-seed}
 z_0=\frac{\bar c}{\bar b}x,\qquad
 h_0=\frac{|a+bz_0|^2}{|az_0+c|^2},\qquad
 p=-\frac{h_0}{\bar z_0}.
\end{equation}
Require a nonzero denominator and \(h_0>0\). Divide \(D_p(u)\)
by one copy of \(u-h_0\). Require both remaining roots to be real
and order them as \(h_1\le h_2\). Use Lemma~\ref{r:3.3} to construct
\(W\). Repeat with \(y\) in place of \(x\) to obtain \(V_0\),
ordering the two remaining roots as \(h'_1\ge h'_2\).

Require \(F_m=0\) for at least one \(m\), and choose
\(V=D^mV_0\) by Eq.~\eqref{eq:4-position}. Equivalently, to test
compatibility before choosing the cube roots \(s_i,s'_i\), set
\(A_i=1+\bar\Pi/N_i\) as in Eq.~\eqref{eq:4-inner} and require
\begin{equation}\label{eq:4-compatible}
 \sum_i r_i^3 A_i^3=3\Pi\prod_i A_i .
\end{equation}
\end{proposition}

\begin{proof}
Substituting \(\bar p=-h_0/z_0\) into the cubic gives
\[
 D_p(h_0)=\frac{h_0^2}{|z_0|^2}
 \bigl(h_0|az_0+c|^2-|a+bz_0|^2\bigr)=0 .
\]
Conversely, at an actual fourth line the two factors
\(az_0+c\) and \(a+bz_0\) cannot vanish together, since
\(a^2-bc=\bar a\ne0\). Thus the cubic and positivity force
exactly Eq.~\eqref{eq:4-seed} when \(x=\ell_0(W)\). The same argument
applies to the second column. The two quadratic tests leave three
positive roots in each column by Lemma~\ref{r:3.3}, including any
further copies of the specified root.

By Eq.~\eqref{eq:4-inner}, up to a common nonzero factor \(F_m\) is
\(\sum_i \omega^{mi}r_i A_i\). For any three numbers \(v_i\),
\[
 \prod_{m=0}^2(v_0+\omega^m v_1+\omega^{2m}v_2)
 =v_0^3+v_1^3+v_2^3-3v_0v_1v_2 .
\]
Taking \(v_i=r_i A_i\) proves Eq.~\eqref{eq:4-compatible}, since
\(\prod_i r_i=\Pi\) and \(r_i^3=\overline{s_i^3}(s'_i)^3\)
is specified by the two cubic constructions. Lemma~\ref{r:4.3}
now makes the relative choice unique. The two quadruples give all
entries of the Gram matrix except the cross terms between \(W\)
and \(V\), which vanish by construction. Hence the Gram matrix is
\(3I_5\), and Lemma~\ref{r:2.3} gives regularity from that of
the first quadruple.

For fixed anchor representatives the residual changes
\(W\mapsto D^jW\), \(V_0\mapsto D^kV_0\) replace the selected
index \(m\) by \(m+j-k\). Thus the final pair changes by the
common action \(D^j\), up to phases. To compare different choices
of anchor representatives, align the ordered anchor lines by
Proposition~\ref{r:2.4}. The trace ratios \(x,y\) at index zero
are invariant under this alignment. In the common coordinates,
Eq.~\eqref{eq:4-seed} therefore fixes \(p\) and \(p'\). The two cubics
and the prescribed weak orders then determine all the labelled
roots \(h_i,h'_i\), including any repetitions.
Moreover \(D\) is intrinsically the unique
projective action fixing the three anchors whose eigenvalue on
\(G_1\) divided by that on \(G_0\) is \(\omega\), by
Lemma~\ref{r:2.5}. Thus the alignment preserves
Eq.~\eqref{eq:4-position}, and the preceding fixed-anchor argument
applies.
\end{proof}

\subsection{Admissible orderings and uniqueness}

Call an ordering \((G_0,G_1,G_2,W,V)\) of a regular orthogonal
family \emph{admissible} if
\begin{equation}\label{eq:4-admissible}
 \begin{gathered}
 q\ne1,\qquad DW\not\perp V,\\
 |\ell_1(W)|\le|\ell_2(W)|,\qquad
 |\ell_1(V)|\ge|\ell_2(V)|.
 \end{gathered}
\end{equation}
By Eq.~\eqref{eq:4-ratios}, the two inequalities impose exactly the
root orders in Proposition~\ref{r:4.4}. The restriction on \(q\)
enters only in selecting representatives.

\begin{lemma}[Existence of an admissible ordering]\label{r:4.5}
Every five-element UMEB has an admissible ordering.
\end{lemma}

\begin{proof}
The family is regular by Lemma~\ref{r:2.3}. Fix a labelling of
its five lines. For distinct labels \(u,v\), put \(u\) first
and order the other four labels so the full permutation is even.
Let \(H_{uv}\) be the positive number attached to \(v\) in the
quadruple remaining after deletion of \(u\). The order chosen
for the remaining four labels makes no difference, by the
even-permutation rule of Lemma~\ref{r:3.5}. To compute \(H_{uv}\)
one can put \(v\) second. Reversing \(u,v\) requires reversing the
orientation of the last three labels to restore even parity.
Since this negates \(\chi\) on the remaining triple, we have
\[
 H_{vu}=H_{uv}^{-1}.
\]
In particular, for the complementary three anchors the value of
\(q\) is \(H_{uv}\) or its reciprocal, according to orientation.

Join two labels \(u,v\) by an edge when \(H_{uv}\ne1\).
If there were no edge, all positive numbers of all quadruples
would be \(1\). Eq.~\eqref{eq:4-ratios} would then give two
constant columns, contradicting Theorem~\ref{r:4.2}.

We claim that one can choose an edge \(uv\) and two of the
remaining labels \(j,k\) such that
\begin{equation}\label{eq:4-weak}
 (H_{uj}-H_{uk})(H_{vj}-H_{vk})\ge0 .
\end{equation}
Start with any edge. If it fails for every pair of the remaining
three labels, those labels are strictly oppositely ordered in
the two rows. In particular, at most one of the three entries in
each row equals \(1\). There must be a label \(w\) adjacent to
both endpoints. For the two labels \(j,k\) outside the triangle
\(uvw\), at least two of the three real differences
\(H_{aj}-H_{ak}\), \(a\in\{u,v,w\}\), have nonnegative product.
Those two rows give the required edge.

Take its endpoints as the last two lines and put \(j,k\) in
anchor positions \(1,2\). To read the two quadruples with the
same ordered anchors, one uses the orders
\[
 (W,G_0,G_1,G_2,V),\qquad (V,G_0,G_1,G_2,W)
\]
before deleting the first line. These orders have opposite parity.
Thus exactly one of the two rows used in Eq.~\eqref{eq:4-weak} is
inverted entrywise, by Lemma~\ref{r:3.5}. The two differences now
have nonpositive product. Interchanging \(W,V\) if needed gives
the two weak inequalities in Eq.~\eqref{eq:4-admissible}, including
the cases of ties. The edge ensures \(q\ne1\).

Finally, if \(DW\perp V\), then \(D^{-1}W\not\perp V\), since
\(W\perp V\) and Lemma~\ref{r:4.3} precludes three zero inner
products. Interchanging anchors \(1,2\) replaces the distinguished
character \(D\) by \(D^{-1}\) and \(q\) by \(1/q\). In each column
it replaces \((\ell_1,\ell_2)\) by
\((1/\ell_2,1/\ell_1)\), preserving both weak inequalities.
This gives the desired ordering.
\end{proof}

\begin{theorem}[Classification of five-element UMEBs]\label{r:4.6}
For each admissible ordering read the record
\begin{equation}\label{eq:4-record}
 (\zeta,x,y)=
 \left(1+q-\frac{2q}{(1+q)g},\ \ell_0(W),\ \ell_0(V)\right),
 \qquad q=\frac{1-Q-\chi}{1-Q+\chi},
\end{equation}
where \(Q,\chi,g\) refer to the ordered anchors.
Order records lexicographically, comparing each complex number
by real part first and then by imaginary part.

The equivalence classes of five-element UMEBs are in bijection
with the triples \((\zeta,x,y)\) for which the following three
requirements hold.
\begin{enumerate}
\item The construction in Proposition~\ref{r:4.4} succeeds.
\item The resulting family is unextendible by Theorem~\ref{r:4.2}.
\item The input triple equals the least of the records defined by
Eq.~\eqref{eq:4-record} over all admissible orderings of that family.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{r:4.5} the finite set of records of any five-element
UMEB is nonempty. Ordered equivalence preserves the anchor invariants
and the trace ratios, and carries the distinguished projective
action defining admissibility to its counterpart. Taking all
orderings therefore makes the set invariant under equivalence.

For any admissible ordering, the first entry recovers the ordered
anchors by Proposition~\ref{r:2.4}. With these anchors aligned,
the next two entries recover one specified root and the cubic in
each column by Eq.~\eqref{eq:4-seed}. The weak inequalities determine
the two other roots in order, even at a multiple root. Finally
Eq.~\eqref{eq:4-position} recovers the relative character by
Lemma~\ref{r:4.3}. Thus the construction returns the given
ordered class. In particular its least record passes all three
requirements. Conversely, a retained record produces a UMEB
having that record as its minimum. Two equivalent outputs must
therefore have identical retained records, and the same record
gives only one class by Proposition~\ref{r:4.4}.
\end{proof}

\subsection{A one-parameter family of inequivalent examples}

For some families the ten tests reduce to a single multiplicity
condition. We say that a regular family of five orthogonal lines
admits \emph{root exchange} if, for every choice of ordered anchors,
the two remaining lines have records related as in
Lemma~\ref{r:3.8}. In particular, with the same anchors in both
records, \(h'_i=q/h_i\) for \(i<3\), and
\[
 L'=1+q(M-1),\qquad M'=1+(L-1)/q .
\]
The condition concerns all choices of anchors, even if the fifth
line was constructed using just one of them.

\begin{lemma}[A multiplicity test under root exchange]\label{r:4.7}
Suppose a regular family of five orthogonal lines admits root
exchange. For any ordering take the positive parameters of its first
four lines and form the list
\[
 (h_0,h_1,h_2,q,1).
\]
Reordering the five lines changes the list only by permutation,
common positive scaling and possibly simultaneous reciprocation.
A sixth line exists if and only if some entry occurs at least
three times.
\end{lemma}

\begin{proof}
Use the deletion convention of Lemma~\ref{r:4.5}, with labels
\(0,\ldots,4\). Since placing \(4\) first is even, the list
is \(r_i=H_{4i}\) for \(i<4\), with \(r_4=1\).
Lemma~\ref{r:6.1} gives \(H_{ij}=r_j/r_i\) for every distinct
\(i,j\). In fact, this part of that lemma follows by using \(i,j\)
as the last two lines. In an even order \((i,A,B,C,j)\), the
quadruple ending in \(j\) has \(q=H_{ij}\) and entries
\(H_{ik}\) at the anchors \(k\). The quadruple ending in \(i\)
with those same anchors has entries \(1/H_{jk}\) there, by the odd
order \((j,A,B,C,i)\). Root exchange gives
\(1/H_{jk}=H_{ij}/H_{ik}\), which yields the asserted ratios by
setting \(i=4\) and using reciprocity. Hence if label \(u\) is
put last in a new order, the new list consists of \(r_j/r_u\),
including \(1\) at \(u\), or their reciprocals for odd parity.
This proves the transformation rule.

Fix an ordering for the ten-triple test.
By Eq.~\eqref{eq:4-ratios} and \(h'_i=q/h_i\), both columns are
constant exactly when \(h_0=h_1=h_2\). If the second column is a
cyclic shift by \(s\) of the first, taking moduli gives
\[
 \frac{q}{|p'|h_i}=\frac{h_{i-s}}{|p|},\qquad
 h_i h_{i-s}=\frac{q|p|}{|p'|}.
\]
For \(s=0\) equal squares of positive numbers imply equality.
For \(s=\pm1\) the three pairwise products are equal, giving
the same conclusion. Thus any extension forces three equal
entries in some order by Theorem~\ref{r:4.2}, and the
transformation rule preserves this multiplicity. Conversely,
three equal entries can be moved to the first three positions,
where the constant columns give a sixth line by
Lemma~\ref{r:4.1}.
\end{proof}

\begin{proposition}[A continuum of five-element UMEBs]\label{r:4.8}
For every \(r>1\), choose a regular quadruple with
\[
 h=(r,r,1/r,1/r),\qquad M=\bar L .
\]
Adjoining either of the two lines specified by Lemma~\ref{r:3.8}
gives a five-element UMEB. Families obtained at distinct values
of \(r\) are inequivalent.
\end{proposition}

\begin{proof}
The multisets of entries of \(h\) and \(h^{-1}\) coincide.
Writing \(s=r+1/r\), we have \(e_1(h)=2s\) and \(e_2(h)=s^2+2\).
Thus both quadratics have discriminant
\[
 (2s-1)^2-4(s^2+2)=-7-4s<0 .
\]
Take either root for \(L\) and its conjugate for \(M\).
Theorem~\ref{r:3.6} realizes this quadruple. Lemma~\ref{r:3.8}
gives either fifth line with full Gram matrix \(3I_5\), and the
family remains regular by Lemma~\ref{r:2.3}.

We must verify root exchange for every choice of anchors.
Proposition~\ref{r:6.5} implies that if root exchange fails, the
five quadruples obtained by deleting one line are coaxial. In
particular their slopes from Lemma~\ref{r:3.7} all lie in a common
real one-dimensional subspace of \(\C\). We compare just the two
quadruples obtained by deleting one of the last two lines.
Read each with the original ordered anchors. This may change the
sign of a slope relative to the deletion convention, which leaves
its real direction unchanged.

For these two records, \(K=1-(L-1)(M-1)\ne0\) is unchanged by
the displayed exchange formulas. Multiplying both slopes by \(K\)
therefore gives
\[
 M-L,\qquad M'-L'=(L-1)/q-q(M-1),\qquad q=1/r .
\]
The numbers \(L-1\) and \(M-1\) are conjugate with nonzero imaginary
parts and common real part \(-(1+2s)/2\ne0\), so they are linearly
independent over \(\R\). In this basis the two displayed vectors
have coefficient rows \((-1,1)\) and \((1/q,-q)\), of determinant
\(q-1/q\ne0\). Thus the two slopes are not parallel. By the
contrapositive of Proposition~\ref{r:6.5} the family admits root
exchange.

The list in Lemma~\ref{r:4.7} is
\((r,r,1/r,1/r,1)\), with no entry of multiplicity three.
The family is therefore unextendible. The ratio of the largest
to the smallest entry is preserved by each operation in that
lemma, including simultaneous reciprocation. This ratio is \(r^2\),
which distinguishes all \(r>1\).

To obtain continuous representatives, fix the displayed ordering
of \(h\), choose \(\Im L>0\), and use \(D\mathcal J B\) for the
fifth line throughout. The strict discriminant inequality makes
\(L\) and \(M=\bar L\) continuous in \(r\). In the reconstruction
of Theorem~\ref{r:3.6} all denominators are nonzero, and the
nonzero functions whose cube roots are needed admit continuous
arguments on the interval \(r>1\). In each triple of cube roots
with prescribed product, choose the first two continuously and
obtain the third by division. Thus the anchors and \(B\) vary
continuously, as does \(D\mathcal J B\) after normalization.
\end{proof}
\section{Classification of six-element UMEBs}\label{sec:5}

A symmetry of a family is a common left and right unitary action preserving
its set of lines. We distinguish the two models by the existence of a
\emph{single} three-cycle, which moves three lines and fixes the other three.
A double three-cycle can occur in either model.
\[
\begin{array}{c|l|l}
 & \text{Symmetry} & \text{Data for a representative}\\ \hline
 \mathrm A & \text{A single three-cycle} &
   \text{A quadruple record}\\
 \mathrm B & \text{A double but no single three-cycle} &
   \text{A sign and two real parameters}
\end{array}
\]
We construct the two models and resolve equivalence and extendibility
within each. Only the last step, proving that they exhaust the possibilities,
will require Theorem~\ref{r:3.11}.

\subsection{Model A and the orbit of a fourth line}

We first compare two fourth lines over the same ordered anchors in the
band coordinates of Lemma~\ref{r:2.5}. In this comparison \(D\) acts on
one of the two lines while the other stays in place.

\begin{lemma}[Relative characters]\label{r:5.1}
Suppose that \(W\) and \(W'\) each form a regular quadruple with
\(G_0,G_1,G_2\), and that their lines coincide or are orthogonal.
Write \(h_i,h'_i\) for the first three entries of their respective
records and set \(n_i=h_i h'_i\) for \(i=0,1,2\).
Then \(W\perp D^m W'\) for some \(m\in\{1,2\}\) if and only if
\[
 n_0=n_1=n_2
 \qquad\text{or}\qquad
 \text{at least two of the \(n_i\) equal \(1\)}.
\]
\end{lemma}

\begin{proof}
Let \(I_i\) be the contribution of band \(i\) to
\(\tr(W^\dagger W')\). The three inner products with \(D^m W'\)
are the sums \(\sum_i\omega^{mi}I_i\). For coincident lines the
\(I_i\) are nonnegative up to a common phase, so a nonconstant
character gives zero exactly when all three moduli are equal.
For orthogonal lines \(\sum_i I_i=0\). Vanishing at a second
frequency leaves at most one Fourier coefficient, which again forces
equal moduli. Conversely, three complex numbers of equal modulus
summing to zero either all vanish or are proportional, in their given
order, to \((1,\omega,\omega^2)\) or \((1,\omega^2,\omega)\).
Thus equal moduli suffice in both cases.

With the scales of Lemmas~\ref{r:3.2} and~\ref{r:3.3}, put
\(T_i=\bar s_i s'_i\), so that \(|T_i|^2=n_i\). Orthogonality of
the two band frequencies gives, up to a common nonzero factor,
\[
 I_i=T_i+\bar T_j\bar T_k,\qquad
 |I_i|^2=n_i+n_jn_k+2\Re(T_0T_1T_2),
\]
where \((i,j,k)\) is cyclic. The difference of the squared moduli
on bands \(i,j\) is therefore proportional to
\((n_i-n_j)(1-n_k)\). If \(n_i\ne n_j\), the third value must be
\(1\), and comparison with either value different from \(1\) forces
a second \(1\). Both listed alternatives make all differences vanish.
\end{proof}

\begin{proposition}[Single three-cycles and the extension test]\label{r:5.2}
Every regular orthogonal family of six lines with a single three-cycle
has a representative
\begin{equation}\label{eq:5-orbit}
  G_0,\ G_1,\ G_2,\ W,\ DW,\ D^2W .
\end{equation}
Construct the first four lines from a record
\((h_0,h_1,h_2,q,L,M)\) of Theorem~\ref{r:3.6}. In both rows below,
\(q>0\), both quadratic discriminants must be nonpositive, and a
repeated root is taken only once. The last column specifies exactly
the entries to delete to obtain UMEBs.
\[
\begin{array}{c|c|l}
 (h_0,h_1,h_2)&\text{Range}&\text{Delete when all conditions hold}\\ \hline
 (r,r,r)&r>0&\text{No deletions}\\
 (1,1,v)&v>1&q=1,\quad v+v^{-1}=5,\quad\Im L\,\Im M<0
\end{array}
\]
Every record in the table gives a regular orthogonal family by
Eq.~\eqref{eq:5-orbit}. Every deleted family extends to nine lines.
\end{proposition}

\begin{proof}
Use the fixed lines as anchors. Their pointwise stabilizer on lines
is generated by \(D\) by Lemma~\ref{r:2.5}, giving
Eq.~\eqref{eq:5-orbit}. Conversely, the character preserves unitarity
and fixes the anchor lines. It suffices to have one of
\(W\perp DW\) and \(W\perp D^2W\), since applying \(D\) then
gives all three orthogonalities. By Lemma~\ref{r:5.1} with \(W'=W\),
the three positive numbers \(h_i\) must be equal or two of them must
be \(1\). In the latter case move the exceptional entry to the last
position by an even permutation. If it is less than \(1\), interchange
the first two anchors to invert all four positive entries and exchange
\(L,M\) by Lemma~\ref{r:3.5}. This gives exactly the two rows and
proves the Gram identity \(3I_6\) for their unitary representatives.
Regularity follows from the regular first four lines by
Lemma~\ref{r:2.3}.

Suppose that a unitary \(V\) extends the family. Again by
Lemma~\ref{r:2.3}, it forms a regular quadruple with the anchors.
Orthogonality to the entire orbit of \(W\) is equivalent by Fourier
inversion to orthogonality on every band. In the two frequency
coordinates this sends the ratio \(z_i=x_i/y_i\) to
\(-1/\bar z_i\). Lemma~\ref{r:4.3} gives precisely the requirements
\[
 h'_i=1/h_i,\qquad p'=-1/\bar p,\qquad
 q=1,\qquad \Re(c\bar b p)=0,
\]
where \(a,b,c\) are the coefficients of the anchor normal form and
\(p\) is the product of the three \(s_i\) for \(W\). In particular,
the last two conditions suffice for the first two choices to produce
a unitary \(V\) by Lemma~\ref{r:3.3}. Since
\(M/L=-c/(b\bar p)\), the scalar test becomes
\begin{equation}\label{eq:5-A-test}
 q=1,\qquad \Re(M/L)=0 .
\end{equation}
The reciprocal entries still satisfy the criterion of
Lemma~\ref{r:5.1} for coincident lines. Hence \(V,DV,D^2V\) are
mutually orthogonal, and bandwise orthogonality makes them orthogonal
to all of Eq.~\eqref{eq:5-orbit}.

It remains to express Eq.~\eqref{eq:5-A-test} in the table. At \(q=1\)
the quadratics of Lemma~\ref{r:3.4} give negative real parts for
both roots. Thus \(\Re(M\bar L)=0\) holds precisely when the imaginary
parts have opposite signs and
\[
 \frac{(\Re L)^2}{|L|^2}+\frac{(\Re M)^2}{|M|^2}=1 .
\]
Indeed, squaring \(\Re M\Re L=-\Im M\Im L\) gives this equality,
and the sign condition reverses the squaring. Each summand is
\((e_1-1)^2/(4e_2)\) evaluated on the four entries or their reciprocals,
respectively. For the first row their sum is
\[
 \frac{3r}{4(1+r)}+\frac{3}{4(1+r)}=\frac34 .
\]
For the second it is
\[
 \frac{(v+2)^2}{12(v+1)}
 +\frac{(v^{-1}+2)^2}{12(v^{-1}+1)}
 =\frac{v+v^{-1}+7}{12}.
\]
This proves the stated deletions.
\end{proof}

\begin{proposition}[Unique representatives in Model A]\label{r:5.3}
After the deletions in Proposition~\ref{r:5.2}, the second row is
already free of repetitions. In the first row read the record of
\((W,DW,D^2W,G_0)\) as well as that of \((G_0,G_1,G_2,W)\).
For each of these two records include also
\[
 (h_0^{-1},h_1^{-1},h_2^{-1},q^{-1},M,L).
\]
Keep only the lexicographically least of the resulting at most four
records, comparing real parts before imaginary parts. The two rows
then represent distinct classes without repetition.
\end{proposition}

\begin{proof}
Modulo common scalar actions the symmetry group embeds in \(S_6\)
by Lemma~\ref{r:3.5}, since fixing even four lines individually
forces the action to be trivial. Choose a Sylow \(3\)-subgroup
containing the single three-cycle in Eq.~\eqref{eq:5-orbit}.
Its orbit containing \(W\) has size a power of \(3\) between \(3\)
and \(6\), hence consists of exactly the three moving lines.
The subgroup preserves the other three as a set. Its action on each
set has order at most \(3\). Since it already contains a cycle on
the moving lines alone, its order is \(9\) exactly when it also
contains a cycle on the anchors alone.

Such a second cycle requires \(h_0=h_1=h_2\) by
Lemma~\ref{r:3.8}. Conversely, in that case the same lemma provides
an action cycling the anchors and fixing \(W\). This action commutes
projectively with \(D\), so fixes the other two moving lines as well.
The two independent cycles generate a subgroup of order \(9\).
Thus the orders of the Sylow subgroups distinguish the rows.

Under an equivalence we may align the chosen Sylow subgroups by
composing with a symmetry of the target, by Sylow conjugacy.
In the second row this identifies the moving orbit and the fixed
set. In the first row it identifies the two orbits up to interchange.
With the anchor set specified, any of the three remaining lines gives
the same fourth-line record over the ordered anchors. Conversely, an
equivalence of these ordered quadruples carries the pointwise anchor
stabilizer to its counterpart and therefore identifies the whole orbit.

It remains to order the anchors. Even permutations only move the three
entries, while odd ones also take reciprocals and exchange the roots.
In the second row, fixing the position of \(v\) and requiring \(v>1\)
eliminates this ambiguity. In the first row the three entries agree
for either choice of anchor orbit, since the other orbit admits a
single three-cycle. Thus the two order parities for the two choices
of orbit give exactly the comparison in the statement.
\end{proof}

\subsection{The unrestricted block construction}

For the rest of this section the letters \(a,b\) refer to the block
parameters below. We first allow every block angle and include
families that admit extensions. The formulas for triples in this
larger family will also be used in Section~\ref{sec:6}.

\begin{lemma}[Three pairs of blocks]\label{r:5.4}
Take \(-1<v<1\), \(\varepsilon\in\{1,-1\}\), and
\(\varphi\in\R\). Put
\begin{equation}\label{eq:5-block-data}
 u=\frac{\sqrt{1-v^2}}2,\qquad
 a=\varepsilon\sqrt{1-u^2/4},\qquad
 b=1-u^2,\qquad t_B=\cos(3\varphi).
\end{equation}
For each cyclic order \((i,j,k)\) of the three coordinate axes and
each \(\sigma=\pm1\), define \(N_{\sigma i}\) in the basis
\((e_i,e_j,e_k)\) by
\begin{equation}\label{eq:5-block}
 \begin{gathered}
 J=\mathrm i\sqrt3,\qquad A=a-\mathrm i u/2,\qquad C=\mathrm i u,
 \qquad B_\sigma=\tfrac12(v+\sigma J)e^{-\mathrm i\varphi},\\
 N_{\sigma i}
 = A\oplus\begin{pmatrix} C&B_\sigma\\ \bar B_\sigma&C\end{pmatrix}.
 \end{gathered}
\end{equation}
These six matrices are unitary, have determinant \(-A\), and have
Gram matrix \(3I_6\). Cyclic permutation of the axes induces a double
three-cycle. The equivalence class depends on the angle only through
\(t_B\), and simultaneously changing the signs of \(v,t_B\) preserves it.
\end{lemma}

\begin{proof}
Since \(C+\bar C=0\) and
\(|A|^2=1=|C|^2+|B_\sigma|^2\), the two rows and the two columns
of each two-dimensional block are orthonormal. Its determinant is
\(C^2-|B_\sigma|^2=-1\). On the same axis the two matrices have
inner product
\[
 1+2u^2+2\Re(\bar B_+B_-)=1+2u^2+(v^2-3)/2=0.
\]
On distinct axes the off-diagonal supports are disjoint, and the
inner product is \(u^2+2\Re(\bar A C)=0\).
Conjugation by \(X\) advances all axis labels by one.
Conjugation by \(Z\) multiplies each \((j,k)\) entry by
\(\omega^{-1}\), adding \(2\pi/3\) to the angle. Reversing the
cyclic order of the axes conjugates each \(B_\sigma\), which
negates the angle and exchanges the two signs. These angle operations
account for all choices with the same \(t_B\). Finally, replacing
\((v,\varphi)\) by \((-v,\varphi+\pi)\) exchanges \(B_+\) and
\(B_-\), proving the last assertion.
\end{proof}

Call \(\{N_{+i},N_{-i}\}\) a \emph{full pair}. Write
\(H(U_0,U_1,U_2)\) for the mixed determinant coefficient
\(\mathcal C\) of Lemma~\ref{r:2.1}. For triples of blocks we have
\(\theta=(H/(3A))^3\) and \(Q=|H/3|^2\), since their determinants
are all \(-A\).

\begin{lemma}[Triple data for the blocks]\label{r:5.5}
A matrix \(Y\), with \(z_i=Y_{ii}\), is orthogonal to the full pair
on axis \(i\) if and only if for some \(x_i\in\C\)
\begin{equation}\label{eq:5-linear}
 Y_{jk}=e^{-\mathrm i\varphi}x_i,\qquad
 Y_{kj}=e^{\mathrm i\varphi}x_i,\qquad
 vx_i=C(z_j+z_k)-\bar A z_i .
\end{equation}
In this case \(H(N_{+i},N_{-i},Y)=3z_i\).
The family of Lemma~\ref{r:5.4} is regular. The twelve triples
containing a full pair have common data
\begin{equation}\label{eq:5-majority}
 Q=u^2,\qquad \theta_*=(C\bar A)^3,\qquad
 g_*=-2(C\bar A)^2,\qquad
 \mathcal F(g_*,z)=(z^2-v^2)^2 .
\end{equation}
In the indicated order their alternating parameter is
\begin{equation}\label{eq:5-pair-t}
 t(N_{+0},N_{-0},N_{\sigma l})=(-1)^l v,\qquad l=1,2,
\end{equation}
and likewise after cyclically relabeling the axes.

For the ordered triple \((N_{\sigma_0 0},N_{\sigma_1 1},N_{\sigma_2 2})\)
use the local parameter \(q=\sigma_0v\) and write
\[
 V=\prod_{i=0}^2 B_{\sigma_i}=(q+J)w,\qquad
 R_q=aq+w+\bar w .
\]
Then \(H=3z-3C/2\) with \(z\) real, and
\begin{equation}\label{eq:5-transversal}
 \begin{aligned}
 3z&=qR_q+J(w-\bar w), & 1-Q&=a^2-z^2,\\
 t&=-\frac{V-\bar V}{J(z+a)}
    =q-\frac{4bR_q}{3(z+a)} .
 \end{aligned}
\end{equation}
If \(H'\) is the coefficient after exchanging the member on axis zero
for its partner, then
\begin{equation}\label{eq:5-product}
 HH'=-9u^2+4bR_q^2-6qR_q\bar A .
\end{equation}
\end{lemma}

\begin{proof}
The two inner products with \(Y\) are
\(\bar A z_i-C(z_j+z_k)+\bar B_\sigma Y_{jk}+B_\sigma Y_{kj}\).
Their difference identifies
\(e^{\mathrm i\varphi}Y_{jk}=e^{-\mathrm i\varphi}Y_{kj}=x_i\),
and their average gives the last relation in Eq.~\eqref{eq:5-linear}.
Expanding the mixed coefficient along axis \(i\) gives
\[
 \begin{aligned}
 H(N_{+i},N_{-i},Y)
 &=2\bigl(C^2-\Re(B_+\bar B_-)\bigr)z_i
   +2AC(z_j+z_k)-2Avx_i\\
 &= z_i+2A\bar A z_i=3z_i ,
 \end{aligned}
\]
using \(\Re(B_+\bar B_-)=(v^2-3)/4\). In particular \(z_i=C\)
for every block on a different axis. This gives \(Q,\theta_*\)
in Eq.~\eqref{eq:5-majority}. Any two full pairs thus form a regular
quadruple, so Lemma~\ref{r:2.3} implies regularity of the whole family.

Write \(\alpha=C\bar A=-u^2/2+\mathrm i au\), which satisfies
\(\alpha^2+u^2\alpha+u^2=0\). Hence
\(2(u^2-\alpha^3)/b=-2\alpha^2=g_*\).
As \(\Re g_*=2u^2-u^4\) and \(|g_*|^2=4u^4\), the polynomial of
Lemma~\ref{r:3.7} becomes
\[
 (1-z^2)^2-4(1-z^2)(2u^2-u^4)+4u^4(3+z^2)
 =(1-4u^2-z^2)^2 .
\]
Conversely \(g=g_*\) and \(t^2=v^2\) give \(Q=u^2\) by
\(|g|^2=Q(1-t^2)\) and then \(\theta=\theta_*\).

For clarity, let \(T\) denote the six-letter trace of an ordered
triple \((U_0,U_1,U_2)\). The normalization in Lemma~\ref{r:2.1}
gives
\begin{equation}\label{eq:5-six}
 T=\tr\bigl((U_0U_1^\dagger U_2)(U_2U_1^\dagger U_0)^\dagger\bigr),
 \qquad T-\bar T=3J(1-Q)t .
\end{equation}
For a full pair on axis zero, diagonal conjugation removes the angle
on that pair. Then \(U_0U_1^\dagger\) and \(U_1^\dagger U_0\)
act as \(1\) on axis zero and have respective blocks
\[
 \begin{pmatrix}d&e\\-e&\bar d\end{pmatrix},\qquad
 \begin{pmatrix}\bar d&-e\\e&d\end{pmatrix},
 \qquad d=(-1+Jv)/2,\qquad e=-CJ\in\R .
\]
For \(U_2\) on axis \(1\) their diagonal entries contribute
\(u^2+d^2+u^2\bar d^2+2b\bar d\) to \(T\). The off-diagonal
terms give \(-2e^2\Re(A\bar C)\), since \(U_2\) has no entries
between axes \(1,2\). Moving \(U_2\) to axis \(2\) exchanges
\(d,\bar d\) in the diagonal contribution. Thus on axis \(1\)
we get \(T-\bar T=b(d^2-\bar d^2)+2b(\bar d-d)=-3Jbv\),
and on axis \(2\) its negative. This proves Eq.~\eqref{eq:5-pair-t}.

Now use one block on each axis. The six permutations in the determinant
give
\[
 H=A^3+3AC^2+2C^3+V+\bar V
   =av^2-3C/2+V+\bar V .
\]
The first three terms arise from diagonal entries. The transpositions
cannot contribute since the two off-diagonal entries on any one pair
of coordinates belong to the same matrix. The two cyclic permutations
give \(V,\bar V\). Consequently \(3z=av^2+V+\bar V=qR_q+J(w-\bar w)\).
Also \(Q=z^2+u^2/4\), so \(1-Q=a^2-z^2>0\).

To compute the trace in Eq.~\eqref{eq:5-six}, abbreviate the three
off-diagonal entries \(B_{\sigma_i}\) by \(\beta_i\).
The first product \(S=U_0U_1^\dagger U_2\) is
\[
 \begin{pmatrix}
 -AC^2&-AC\beta_2&A^2\bar\beta_1\\
 C(\beta_0\beta_1+\bar A\bar\beta_2)&V+C^2\bar A&-AC\beta_0\\
 C^2\beta_1+\bar A\bar\beta_0\bar\beta_2&
 C(\beta_1\beta_2+\bar A\bar\beta_0)&-AC^2
 \end{pmatrix}.
\]
The other product \(U_2U_1^\dagger U_0\) is the transpose of this
array with each \(\beta_i\) conjugated and \(A,C\) unchanged.
In their entrywise inner product, the central entry contributes
\(V^2+2aC^2V+C^4\). The two pairs of positions adjacent to the
diagonal contribute \(4aC^2V\) up to real terms, and the two
opposite corners contribute \((A^3+\bar A^3)\bar V\) up to real
terms. Thus
\[
 \begin{aligned}
 T-\bar T
 &=(V+\bar V+6aC^2-A^3-\bar A^3)(V-\bar V)\\
 &=3(z-a)(V-\bar V),
 \end{aligned}
\]
where \(A^3+\bar A^3=2ab\). Division in Eq.~\eqref{eq:5-six} gives
the first expression for \(t\) in Eq.~\eqref{eq:5-transversal}.
For the second, use \(q^2+3=4b\) to obtain
\[
 3q(z+a)-4bR_q=Jq(w-\bar w)-3(w+\bar w)
             =-3(V-\bar V)/J .
\]

Changing \(\sigma_0\) negates \(q,w,R_q\), as
\(B_{\sigma_0}=\sigma_0(q+J)e^{-\mathrm i\varphi}/2\).
The product of the two coefficients is therefore
\[
 \begin{aligned}
 HH'&=(qR_q-3C/2)^2+3(w-\bar w)^2\\
    &=(qR_q-3C/2)^2+3(R_q-aq)^2-3b^2 .
 \end{aligned}
\]
Here \(4|w|^2=b^2\) follows from \(|V|^2=b^3\).
Using \(b^2-a^2v^2=9u^2/4\) yields Eq.~\eqref{eq:5-product}.
\end{proof}

All the triple formulas continue to hold if the angle in
Eq.~\eqref{eq:5-block} is chosen independently on each axis, with the
same angle for both partners there. Indeed, diagonal conjugation
changes the phases of the three cyclic entries by arbitrary factors
of product one. Taking a cube root of the product of the three angle
factors makes them equal and leaves \(V\) unchanged.

\subsection{Recovering the pairs and testing extensions in Model B}

For a block family with common angle put
\begin{equation}\label{eq:5-R}
 R=bt_B+av .
\end{equation}
The following result locates the overlap with Model A before any
extension test is imposed.

\begin{proposition}[Recovery from complementary triples]\label{r:5.6}
The family of Lemma~\ref{r:5.4} admits a single three-cycle if and
only if \(R=0\). If \(R\ne0\), choose the signs of \(v,t_B\)
simultaneously to make \(R>0\). The six unordered lines determine
\(\varepsilon,v,t_B\) in this convention, and determine the three
full pairs.
\end{proposition}

\begin{proof}
For each of the ten unordered partitions of the six lines into two
triples take the product of the two mixed coefficients \(H\).
Under the change \(U_i\mapsto \lambda_i P U_i S\) the ten products
all acquire the same factor
\[
 (\det P\det S)^2\prod_{i=0}^5\lambda_i .
\]
Six partitions have a full pair on each side. Indeed, one may choose
the split pair in three ways, then distribute its two members in two
ways over the other pairs. For these partitions both coefficients
are \(3C\), so the product \(-9u^2\) is a strict majority value.

The four other partitions take one line from each pair on each side.
One separates the two sign orbits. In the other three, each side
has mixed signs. One side has two plus signs and the other has one.
Since \(H\) depends on the signs only through the product \(V\), we
may order the signs independently on the two sides when evaluating
the coefficients. We use \(++-\) and \(-+-\), which differ only
on axis zero. The first has
\[
 q=v,\qquad
 w=\frac{(v+J)(v-J)}8 e^{-3\mathrm i\varphi}
   =\frac b2 e^{-3\mathrm i\varphi},\qquad R_q=R .
\]
Hence these three partitions have common product
\begin{equation}\label{eq:5-special}
 P_{\rm mix}=-9u^2+4bR^2-6vR\bar A
\end{equation}
by Eq.~\eqref{eq:5-product}.

Suppose first that \(R\ne0\). Since \(1,\bar A\) are linearly
independent over \(\R\) and \(b>0\), the product
\(P_{\rm mix}\) differs from the majority value. It is the unique
other value of multiplicity at least three. To read the parameters
from arbitrary representatives, first find the majority value
\(\theta_*\) among the twenty normalized mixed cubes. At least twelve
coincide by Lemma~\ref{r:5.5}. We recover
\[
 u=|\theta_*|^{1/3},\qquad b=1-u^2,\qquad
 a=-\frac{\Im\theta_*}{u^3 b},\qquad \varepsilon=\operatorname{sgn}a ,
\]
using \(\Im\bigl((C\bar A)^3\bigr)=-u^3ab\). Rescale all ten products by the
common factor making their majority value \(-9u^2\). In the real
basis \(1,\bar A\), the coefficients of \(P_{\rm mix}+9u^2\)
now give \(4bR^2\) and \(-6vR\). Lemma~\ref{r:5.4} permits
\(R>0\), so these coefficients determine \(R,v\) and finally
\(t_B=(R-av)/b\).

The full pairs are exactly the pairs of lines separated by
\emph{every} partition with product \(P_{\rm mix}\). Indeed, any
such partition takes one member from each axis on each side, even
if the fourth partition also has this value. Conversely, any two
lines on distinct axes can be put on the same side by adding a member
of the third pair to make the signs mixed. Thus every symmetry
preserves the pairing. Whenever it fixes one line, it fixes its
partner, so it cannot fix exactly three lines.

Finally let \(R=0\) and order the positive orbit by its axes as
anchors. Append \(N_{-0}\) as the fourth line. For deletion of
\(i=0,1,2\) let \(t_i\) be \((-1)^i\) times the alternating parameter
of the surviving ordered triple. Deleting the first line gives
the signs \(++-\) in cyclic axis order, so
\(t_0=v\) by Eq.~\eqref{eq:5-transversal}. The other two values are
\[
 t_1=t(N_{+0},N_{-0},N_{+2})=v,\qquad
 t_2=-t(N_{+0},N_{-0},N_{+1})=v
\]
by Eq.~\eqref{eq:5-pair-t}. Thus \(h_0=h_1=h_2\). A cyclic
permutation of the anchors leaves the record unchanged by
Lemma~\ref{r:3.5}. Cycling the axes shows that all three negative
lines have this same record over the original anchors. They are
distinct and hence fill the orbit under the pointwise anchor
stabilizer by Lemmas~\ref{r:2.5} and~\ref{r:3.5}. Its generator
is a single three-cycle, as required.
\end{proof}

\begin{proposition}[The extendible block parameters]\label{r:5.7}
For \(R>0\) the family of Lemma~\ref{r:5.4} admits a seventh line
if and only if
\begin{equation}\label{eq:5-hole}
 t_B=1,\qquad v^2=3/7,\qquad av>0 .
\end{equation}
At these parameters the family extends to nine lines.
\end{proposition}

\begin{proof}
Let \(Y\) be an extending unitary. Use Eq.~\eqref{eq:5-linear} for all
three full pairs, and write \(x=(x_i)_i,\ z=(z_i)_i\). Let \(F\)
have diagonal entries \(A\) and off-diagonal entries \(C\). Then
\(F^\dagger z=-vx\). Its columns are orthogonal because
\(2\Re(\bar A C)+u^2=0\), and each has squared norm
\(\Lambda=1+2u^2\). Thus
\begin{equation}\label{eq:5-z}
 \Lambda z_i=-v\bigl(Ax_i+C(x_j+x_k)\bigr).
\end{equation}
At least two entries of \(x\) are nonzero. Otherwise choose \(i\)
with \(x_j=x_k=0\). Row \(i\) then requires \(|z_i|=1\),
whereas Eq.~\eqref{eq:5-z} gives
\(|z_i|\le |v|/\Lambda<1\), since \(|x_i|\le1\).

For cyclic \((i,j,k)\), set \(w_i=x_k\bar x_j\).
The inner product of row \(j\) with row \(k\), conjugating the latter,
is
\[
 e^{-\mathrm i\varphi}(z_j\bar x_i+x_i\bar z_k)
      +e^{2\mathrm i\varphi}w_i .
\]
Transposition reverses the angle in Eq.~\eqref{eq:5-linear}. Hence the
row equations for \(Y\) and \(Y^t\) together give
\begin{equation}\label{eq:5-rows}
 z_j\bar x_i+x_i\bar z_k+e^{\pm3\mathrm i\varphi}w_i=0 .
\end{equation}
Some \(w_i\ne0\), so subtraction gives \(\sin(3\varphi)=0\) and
\(e^{\pm3\mathrm i\varphi}=t_B=\pm1\). If \(v=0\), then \(z=0\)
by Eq.~\eqref{eq:5-z}, contradicting the equation for this nonzero
\(w_i\). Hence \(v\ne0\).

Substitute Eq.~\eqref{eq:5-z} into Eq.~\eqref{eq:5-rows}. The terms in
\(|x_i|^2\) cancel, leaving
\[
 \Lambda t_B w_i
 =v\bigl(\bar A w_j+C\bar w_j+A w_k-C\bar w_k\bigr).
\]
For each sign define the real vector
\(W_i^\pm=\Re w_i\pm\Im w_i/\sqrt3\). For \(w_j=s+\mathrm i r\)
we have
\[
 \bar A w_j+C\bar w_j
   =(as+ur/2)+\mathrm i(ar+3us/2).
\]
The analogous expression for the \(k\) term replaces \(u\) by
\(-u\). The complex equations are therefore equivalent to
\begin{equation}\label{eq:5-cyclic}
 \Lambda t_B W_i^\pm
 =v\bigl((a\pm\sqrt3u/2)W_j^\pm
        +(a\mp\sqrt3u/2)W_k^\pm\bigr).
\end{equation}
At least one of the two vectors is nonzero. For either sign, applying
the right-hand operator to the three Fourier characters gives the
eigenvalues \(2av\) and \(-av\pm3\mathrm i uv/2\). The latter two
are nonreal since \(uv\ne0\). Thus \(\Lambda t_B=2av\).
From Eq.~\eqref{eq:5-block-data} we get
\[
 0=4(\Lambda^2-4a^2v^2)=9-21v^2,\qquad
 R=(b+\Lambda/2)t_B .
\]
Positivity of \(R\) now gives all of Eq.~\eqref{eq:5-hole}.

Conversely, Eq.~\eqref{eq:5-hole} implies \(\Lambda=2av\).
For \(m=0,1,2\) define \(Y^{(m)}\) using Eqs.~\eqref{eq:5-linear}
and \eqref{eq:5-z} with
\[
 x_i=\frac{\omega^{mi}}{\sqrt{2+v^2/\Lambda}} .
\]
Since \(F^\dagger F=\Lambda I\), the resulting matrices are indeed
orthogonal to all six blocks. Each diagonal vector is \(z=\gamma_m x\)
with
\[
 \gamma_0=-v(A+2C)/\Lambda,\qquad
 \gamma_1=\gamma_2=-v(A-C)/\Lambda .
\]
All three scalars have modulus \(|v|/\sqrt{\Lambda}\), since
\(A+2C\) and \(A-C\) are the eigenvalues of \(F\) in the Fourier
basis. Thus every row and every column has squared norm one.
For each \(m\), \(w_i\) is independent of \(i\), so both relations
in Eq.~\eqref{eq:5-cyclic} hold by \(\Lambda t_B=2av\). Reversing
the calculation proves row and column orthogonality. Finally, for
different \(m\) the character vectors are orthogonal. Their inner
product is multiplied by \(\bar\gamma_m\gamma_{m'}\) on the
diagonal and by \(2\) on the off-diagonal positions. This gives
mutual orthogonality of the three unitaries and the full Gram
matrix \(3I_9\).
\end{proof}

\begin{proposition}[Unique representatives in Model B]\label{r:5.8}
Use the domain
\begin{equation}\label{eq:5-B-domain}
 \varepsilon\in\{1,-1\},\qquad
 (\rho,\tau)\in
 \bigl((-1,1)\times(0,1]\bigr)\setminus\{(\sqrt{3/7},1)\}.
\end{equation}
Take \(v=\varepsilon\rho\), form \(u,a,b\) by
Eq.~\eqref{eq:5-block-data}, and put
\[
 c=\frac{av}{b},\qquad t_B=(1+c)\tau-c,\qquad
 \varphi=\tfrac13\arccos t_B .
\]
Then Eq.~\eqref{eq:5-block} gives one representative of each unextendible
block family without a single three-cycle, without repetition.
\end{proposition}

\begin{proof}
By Proposition~\ref{r:5.6} we can and must take \(R>0\) after
choosing the simultaneous sign. Since \(b^2-a^2v^2=9u^2/4>0\),
we have \(|c|<1\). Thus \(R>0\) is precisely \(t_B>-c\), and
\((t_B+c)/(1+c)\) runs bijectively over \((0,1]\) as \(t_B\)
runs over \((-c,1]\). Proposition~\ref{r:5.7} removes exactly
\(\tau=1,\ \rho=\sqrt{3/7}\) for each sign of \(a\), leaving the
rest of the edge \(\tau=1\) intact. Recovery of
\(\varepsilon,v,t_B\) gives \(\rho=\varepsilon v\) and
\(\tau=(t_B+c)/(1+c)\), and Lemma~\ref{r:5.4} identifies every
choice of angle giving this same cosine.
\end{proof}

\subsection{Exhaustion of the two models}

\begin{theorem}[Classification of six-element UMEBs]\label{r:5.9}
Every six-element UMEB in \(\C^3\otimes\C^3\) has exactly one
parameter record in Model A of Propositions~\ref{r:5.2}
and~\ref{r:5.3} or Model B of Proposition~\ref{r:5.8}.
Model A consists precisely of the classes admitting a single
three-cycle.
\end{theorem}

\begin{proof}
By Lemma~\ref{r:2.3} an endpoint triple would give a completion to
nine lines, so the family is regular. If a single three-cycle exists,
Propositions~\ref{r:5.2} and~\ref{r:5.3} give existence and uniqueness
of the Model A record. This case is detectable directly. For each
choice of three anchors use Lemma~\ref{r:2.5} to put them in common
band coordinates and check whether \(D\) cycles the other three
lines. A single three-cycle must arise in this way for its fixed
anchors, possibly on replacing the cycle by its inverse.

If no single three-cycle exists, the stronger conclusion of
Theorem~\ref{r:3.11}, proved in Section~\ref{sec:6}, supplies the
block representation of Lemma~\ref{r:5.4} with unrestricted angle.
Proposition~\ref{r:5.6} excludes \(R=0\) and recovers the parameters
with \(R>0\) from the given lines. Proposition~\ref{r:5.8} gives
the unique Model B record. The existence of a single three-cycle
is invariant under equivalence, so there is no identification across
the two models.

For an explicit instance take the first row of Model A with
\[
 r=q=1,\qquad L=M=(-3+\mathrm i\sqrt{15})/2 .
\]
Both quadratics reduce to \(x^2+3x+6=0\). The record therefore
generates six orthogonal unitaries by Eq.~\eqref{eq:5-orbit}, and the
first row has no deletions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:1.2}]
By Proposition~\ref{r:1.1} the unitary-line problem preserves
orthogonality, extendibility, and the stated equivalence of maximally
entangled families. Proposition~\ref{r:3.10} leaves only cardinalities
five and six. Theorem~\ref{r:4.6} classifies the five-element families
by the three complex parameters of Section~\ref{sec:4}, and
Proposition~\ref{r:4.8} gives existence. Theorem~\ref{r:5.9}
gives both existence and the classification for six. The construction
and recovery procedures in these two classifications are inverse on
equivalence classes, completing the proof.
\end{proof}

\section{Proof of the order-three symmetry theorem}\label{sec:6}

We prove Theorem~\ref{r:3.11} in three steps. The first step concerns
five lines. Each quadruple gives an affine function by
Lemma~\ref{r:3.7}. We show that either the five quadruples are linked
by root exchange or their affine functions take real arguments into
a common real line in $\C$. In the latter case they also satisfy a
product identity. The proof of this step uses complexification. We
return to the given unitary matrices before studying six lines.

In the second step we assume that a regular six-line family admits no
single three-cycle. The five-line result then forces all fifteen
quadruples to use the same real line. On the resulting plane curve,
the partitions into complementary triples force a singular point
among the twenty recorded points. Finally, we use this point to
construct a family in the block model and align the three remaining
matrices over a common triple of anchors.

The only ingredients from Section~\ref{sec:5} needed here are the
relative-character test and the direct calculations for the block
matrices in Lemmas~\ref{r:5.1}, \ref{r:5.4} and~\ref{r:5.5}.
In particular we impose no unextendibility condition on the six
lines.
\subsection{Root exchange and coaxiality for five lines}\label{sec:6a}

We use deletion indices throughout this section. Fix an ordering of a
regular orthogonal family of five or six unitary lines and take
representatives of determinant one. Write the deleted indices first, in
the indicated order, and order the remaining indices so that the full
permutation is even. A subscript $S$ records the list of deletions.
For a remaining triple we use $m_S,g_S,Q_S,t_S$ and
$h_S=(1+t_S)/(1-t_S)$. For a remaining quadruple we use $L_S,M_S$
and the intercept $c_S$ and slope $d_S$ of Lemma~\ref{r:3.7}.
An odd reordering of $S$ preserves $m,g,Q,c$, negates $t,d$, inverts
$h$ and interchanges $L,M$. In particular, if four indices remain
after deleting $S$, then
\begin{equation}\label{eq:6a-row}
\begin{aligned}
 g_{Sj}&=c_S+d_S t_{Sj},\\
 \mathcal F(c_S+d_S t,t)&=(1+|d_S|^2)\prod_{j\notin S}(t-t_{Sj}),\\
 \mathcal F(g,t)&=(1-t^2)^2-4(1-t^2)\Re g+(3+t^2)|g|^2 .
\end{aligned}
\end{equation}
We call the point specified by $g_{Sj},t_{Sj}$ a mark, keeping track
of the sign of $t_{Sj}$ until we pass to $r=1-t^2$.

For five lines, indexed by $0,\ldots,4$, the four entries
$(t_{ij})_{j\ne i}$ form row $i$. For six lines we will call the
five lines left by one deletion a row and the quadruple left by two
deletions an edge. In a family of six, a triangle of deletion indices
therefore specifies a mark of the \emph{complementary} triple.

Say that five lines admit \emph{root exchange} if, for every choice of
three anchors, the two remaining lines have records related by
Lemma~\ref{r:3.8} when appended to the same ordered anchors.
The following test compares all five quadruples with a single one.

\begin{lemma}[A global test for root exchange]\label{r:6.1}
Set $r_4=1$ and $r_i=h_{4i}$ for $i<4$. Root exchange is equivalent to
\begin{equation}\label{eq:6a-exchange}
 h_{ij}=\frac{r_j}{r_i}\quad(i\ne j),\qquad
 r_i(L_i-1)=L_4-1\quad(0\le i\le 4).
\end{equation}
\end{lemma}

\begin{proof}
Choose an even order $(i,A,B,C,j)$ of the five labels. The quadruple
$(A,B,C,j)$ has fourth parameter $q=h_{ij}$ and its other three
parameters are $h_{ik}$ for $k\in\{A,B,C\}$. The order $(j,A,B,C,i)$
is odd. Thus the quadruple $(A,B,C,i)$ read with the same anchors has
parameters $1/h_{jk}$ at the anchors and $1/h_{ji}=q$ at its last
position. Its two roots in this order are $L'=M_j$ and $M'=L_j$,
by Lemma~\ref{r:3.5}. The exchange equations give
\[
 \frac1{h_{jk}}=\frac{h_{ij}}{h_{ik}},\qquad
 L_j=1+\frac{L_i-1}{h_{ij}},\qquad
 M_j=1+h_{ij}(M_i-1).
\]
Taking $i=4$ gives Eq.~\eqref{eq:6a-exchange}, using $h_{j4}=1/h_{4j}$.
Conversely, Eq.~\eqref{eq:6a-exchange} gives the first two equations for
every pair. With the anchors fixed, Lemma~\ref{r:3.4} gives
\[
 M'=(\zeta-1)/q-b/(a\bar p'),\qquad
 L'=\zeta-q-c\bar p'/a
\]
in terms of the new band parameter $p'$ and the circulant anchor
coefficients $a,b,c$. Thus $M'=L_j$ determines $\bar p'$ and hence
$L'=M_j$. Since Lemma~\ref{r:3.8} realizes the exchanged record with
this $M'$, the last equation follows as well.
An odd reordering of the anchors inverts the four parameters and
interchanges the two root equations, preserving the exchange relation.
\end{proof}

The five maps $t\mapsto c_i+d_i t$ are \emph{coaxial} if their images
for real $t$ lie on a common real affine line in $\C$. Equivalently,
the vectors $d_i,c_i-c_j$ have real span of dimension at most one.
We shall prove that failure of root exchange forces coaxiality and
a polynomial identity along the common axis. We first explain why the
dimension of a family of five matrices restricts the possible
coincidences among the row entries.

Fix the given unitary point $p_0$. In the complexification we keep
two coordinates for each complex quantity. A constant $z$ is represented
by $(z,\bar z)$ and a matrix by $(U,U^{-t})$, with computations in the
two coordinates made separately. A bar interchanges the coordinates,
and the adjoint also transposes. Thus $|g|^2=g_+g_-$ and
$2\Re g=g_++g_-$. We write just one coordinate for quantities fixed
by interchange, such as $Q$ and $t$. Only at $p_0$ need the two
coordinates be complex conjugates. Coaxiality in this plane means the
vanishing of all two-by-two minors of the columns $d_i,c_i-c_j$.

\begin{lemma}[Dimensions of the rows and shared multiple roots]\label{r:6.2}
Consider an irreducible component through $p_0$ of
\begin{equation}\label{eq:6a-variety}
 \det U_i=1,\qquad \tr(U_i^{-1}U_j)=0\quad(i\ne j),
 \qquad 0\le i,j\le 4 .
\end{equation}
At its generic point, measure dimension by transcendence degree over
$\C$. Each row has dimension at least two and any two rows together
have dimension at least four. For $i\ne j$, at least one of the following three
conditions fails.
\begin{itemize}
\item $t_{ij}$ is a multiple root in row $i$,
\item $-t_{ij}$ is a multiple root in row $j$,
\item $\mathcal F_t(g_{ij},t_{ij})=0$, with $g$ held fixed.
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Lifting the identities.}
Work in an algebraic closure of the function field of the reduced
component. We justify the use of the forward calculations of
Sections~\ref{sec:2} and~\ref{sec:3} in this field. For each of the
finitely many orders needed, first make the choices in the
normalization at $p_0$. Start with the local ring of the reduced
component at $p_0$. At each step, for a unit $b$ of the current
ring $R$, choose a root $z$ of $z^k=b$ inside the algebraic closure
and form the subring $R[z]$. This is a domain finite over $R$.
By integrality there is a maximal ideal over the maximal ideal
of $R$, and its residue field is $\C$. Localize there and multiply
$z$ by a constant root of unity to obtain its prescribed value.
Two units with equal $k$th powers and equal residues agree, since
their ratio is a constant root of unity with residue one. Thus the
successive choices in both coordinates preserve the product
constraints and introduce no transcendental parameters.

In detail, a relative matrix $V=U_i^{-1}U_j$ and its inverse both have
trace zero. Its characteristic polynomial is $T^3-1$. Apply
$\frac13\sum_{l=0}^2\omega^{-kl}V^l$ to a fixed eigenvector at $p_0$
of eigenvalue $\omega^k$ for each $k$. The three resulting columns
form a basis since they do so at $p_0$. Use the inverse transpose
basis in the other coordinate. This gives the two clocks as in
Lemma~\ref{r:2.2}, with determinants adjusted by cube roots if needed.
The third matrix and its inverse have constant diagonals by
orthogonality to the clocks. The diagonal cofactors then give a
common product for each pair of opposite off-diagonal entries.
On one cyclic off-diagonal take a cube root of the product of its
three entries. Diagonal conjugation makes all three equal to this
root, since the three required ratios have product one. The opposite
entries are then equal as well. All entries used as divisors are
nonzero at $p_0$ by regularity.

For the band coordinates we take the two copies of each $p_n$ to be
reciprocal, with product one over $n$ in each copy. An equation
$z^2/\bar z=w$ for a unit is solved by
$z_+^3=w_+^2w_-$, $z_-=z_+^2/w_+$. These choices suffice for the
normalizations in the forward calculations. The six band
coefficients of Lemma~\ref{r:3.2}, the divisors in the cubic equations
of Lemma~\ref{r:3.3}, and the denominators in the record and face
formulas of Section~\ref{sec:3} are units because both coordinates
are nonzero at $p_0$. The remaining steps are algebraic identities
using the inverse in place of the adjoint. In particular the
fourth-degree identity in Eq.~\eqref{eq:6a-row} holds with multiplicities and
$1+|d_i|^2\ne0$. The roots $L_i,M_i$ themselves are read from the
four-factor traces by Lemma~\ref{r:3.5}. No choice between coalescing
roots of a quadratic is needed.

\emph{Counting parameters.}
Replacing the inverses by adjugates in Eq.~\eqref{eq:6a-variety} gives
five determinant equations and twenty trace equations in $45$
entries. By Krull's height theorem every irreducible component
has dimension at least $45-25=20$. To see how many
parameters two rows retain, put the three matrices common to their
quadruples first, in the same order. A change of orientation merely
negates all four entries of the affected row.
Each row gives its four $h$'s and hence finitely many choices of
$L,M$ in each coordinate by Lemma~\ref{r:3.4}. Writing $q$ for the
fourth $h$, we recover
\[
 \zeta=1+q-\frac{qK}{L+qM},\qquad K=L+M-LM .
\]
Proposition~\ref{r:2.4} recovers the anchor ratios $\nu,\xi$ up to
finitely many choices by the cube-root rule above. The determinant
fixes the remaining scale up to a cube root of unity. We normalize
the common triple just once, so both fourth lines use the same
change of coordinates and the same $p_n$. In this frame the band
parameter of each fourth line satisfies $\bar p=-cL/(bM)$, where
$b,c$ are the coefficients of $X,X^2$ in the circulant anchor.
Lemma~\ref{r:3.3} now fixes the three band coefficients up to cube
roots and the determinant again leaves only finitely many scales.
Thus the normalized five matrices are algebraic over the field
generated by the entries of the two rows. Undoing the normalization
requires only left and right multiplication by two determinant-one
matrices over the same algebraic closure. Each has nine entries
subject to a determinant equation, so together they add at most $8+8$ to the
transcendence degree. The two rows together must therefore
contribute at least $20-16=4$.

One row already determines $g_{ij}$ up to finitely many choices.
Adding the two coordinates of $d_j$ determines
$c_j=g_{ij}+t_{ij}d_j$, and Eq.~\eqref{eq:6a-row} then determines row
$j$ up to a permutation. The first row therefore has dimension at
least $4-2=2$.

\emph{Multiple roots.}
Put $g=g_{ij}$ and $s=t_{ij}$. If $\mathcal F_t(g,s)=0$, the pair
$(g,s)$ has dimension at most one. Indeed, for $s=0$ the equation
$\mathcal F(g,0)=0$ alone suffices. For $s\ne0$, the equations
$\mathcal F=0$ and $\mathcal F_t/(2s)=0$ are linear in
$g_++g_-$ and $g_+g_-$, with coefficient matrix
\[
 \begin{pmatrix}-2(1-s^2)&3+s^2\\ 2&1\end{pmatrix}
\]
of determinant $-8$. Moreover $|Z'|^2=1-s^2$ for $Z'=g/m_{ij}$, so
Lemma~\ref{r:3.7} gives
\[
 \partial_{g_-}\mathcal F(g,s)
 =(3+s^2)g_+-2(1-s^2)=(Z'_+)^3\ne0 .
\]
If both roots were multiple, differentiating Eq.~\eqref{eq:6a-row} at
$s$ for row $i$ and at $-s$ for row $j$ would put both slopes in
the kernel of the same nonzero linear form $\nabla_g\mathcal F(g,s)$,
by evenness in $t$. Each slope adds at most one parameter.
The intercepts are $g-sd_i$ and $g+sd_j$, so the two rows together
would have dimension at most three, a contradiction.
\end{proof}

\begin{lemma}[The noncoaxial case]\label{r:6.3}
At the generic point of Lemma~\ref{r:6.2}, if the columns
$d_i,c_i-c_j$ span the plane, then Eq.~\eqref{eq:6a-exchange} holds.
\end{lemma}

\begin{proof}
Write $\gamma_i(t)=c_i+d_i t$. The common mark of rows $i,j$ gives
\begin{equation}\label{eq:6a-incidence}
 \gamma_i(t_{ij})=\gamma_j(-t_{ij})=g_{ij},\qquad
 c_j-c_i=t_{ij}(d_i+d_j).
\end{equation}

\emph{Directions and intersections.}
We first show that any two slopes are linearly independent. Otherwise
some affine line contains the images of at least two maps, one
nonconstant. Indeed, parallel nonconstant images meet by
Eq.~\eqref{eq:6a-incidence}, and any constant image belongs to every
nonconstant image. If all maps were constant they would coincide.
Let $I$ consist of all indices whose images lie on the chosen line,
and let $J$ be the complement, nonempty by hypothesis.

If all maps in $I$ are identical, take two of them, say $i,j$.
Their common slope is nonzero, so Eq.~\eqref{eq:6a-incidence} gives
$2t_{ij}d_i=0$ and hence $t_{ij}=0$. By Eq.~\eqref{eq:6a-row} the
two rows have the same multiset of four roots. One root is zero,
so together they have dimension at most three.
Otherwise, for each $j\in J$, the line traced by $\gamma_j$
meets the chosen line just once. Thus $t_{ij}$ has one value $s_j$
for all $i\in I$, and all $\gamma_i(s_j)$ for $i\in I$ agree. Two
distinct affine maps can agree at only one argument, so all $s_j$
are equal. The smaller of $I,J$ has one or two members. A single
row on that side would have only one value, and two rows on that
side would be specified by the common value and their mutual entry.
Both conclusions contradict Lemma~\ref{r:6.2}.

Three lines through one point would have their pairwise intersections
there. The parameter on each line is unique and changes sign on
passing to either other line. Going around the triangle forces all
three parameters to vanish. Two rows would then have a shared
multiple zero root, where $\mathcal F_t(g,0)=0$. This too contradicts
Lemma~\ref{r:6.2}. In particular the four entries of each row are
distinct.

\emph{Elimination using row $4$.}
Put $c=c_4$, $d=d_4$, $u_i=t_{4i}$ for $i<4$ and $u_4=0$. Complete
$d$ to a basis $d,e$ of the plane. For $i<4$ write
\[
 p_i=d_i+d=\frac{2(a_i d+e)}{b_i},\qquad c_i=c+u_i p_i ,
\]
where $b_i\ne0$ exists by independence of $d_i,d$. For distinct
$i,j<4$ put $u=u_i$, $v=u_j$. The determinant of
$v p_j-u p_i$ and $p_i+p_j-2d$ vanishes by
Eq.~\eqref{eq:6a-incidence}. Multiplying it by $b_i b_j/(4\det(d,e))$
gives $(u+v)(a_j-a_i)+v b_i-u b_j=0$. Thus the array
\[
 u_i a_i+u_j(a_i-b_i),\qquad i,j<4,
\]
is symmetric, including its diagonal. Each row is affine in $u_j$,
and symmetry makes each column affine in $u_i$. Interpolating from
two distinct columns shows that the array has the form
$A+B(u_i+u_j)+C u_i u_j$. Hence
\[
 u_i a_i=A+B u_i,\qquad a_i-b_i=B+C u_i .
\]
If $A=0$, at least three indices have $u_i\ne0$, and for them
$a_i=B$, $b_i=-C u_i$. Their intercepts all equal
$c-2(Bd+e)/C$, contradicting nonconcurrence. Thus $A\ne0$ and all
four $u_i$ with $i<4$ are nonzero. Replace $e$ by $(Bd+e)/A$ and
choose $a$ with $a^2=C/A$. We obtain
\begin{equation}\label{eq:6a-slopes}
 d_i+d=\frac{2(d+u_i e)}{1-a^2u_i^2},\qquad
 c_i=c+u_i(d_i+d).
\end{equation}
Here $1-a^2u_i^2=u_i b_i/A\ne0$ for $i<4$, and both formulas
also hold for $i=4$. Substitution gives
\[
 (1-a^2uv)(c_j-c_i)=(v-u)(d_i+d_j).
\]
Since the $u_i$ are distinct and $d_i+d_j\ne0$, we conclude that
\begin{equation}\label{eq:6a-difference}
 t_{ij}=\frac{u_j-u_i}{1-a^2u_i u_j}\qquad(i\ne j).
\end{equation}

\emph{A symmetric matrix from the two endpoints.}
The next step forces $a^2=1$. Write $N_i=1+|d_i|^2$ and $s=t_{ij}$.
Evaluate Eq.~\eqref{eq:6a-row} at $1,-1$ and take weights
$(1+s)/2,(1-s)/2$, respectively. The left side becomes
\[
 4\bigl(|c_i+s d_i|^2+(1-s^2)|d_i|^2\bigr)
 =4(1-s^2)(Q_{ij}+|d_i|^2).
\]
On the right the factor for index $j$ combines with each weight to
give $(1-s^2)/2$. Adding the two products of the remaining three
factors retains only the constant and quadratic terms. Cancelling
$1-s^2$ gives
\begin{equation}\label{eq:6a-endpoints}
 N_i\bigl(3-e_2(t_{il}\mid l\ne i,j)\bigr)=4(1-Q_{ij}),
\end{equation}
where $e_m$ denotes the elementary symmetric polynomial of degree $m$.
The right side is symmetric in $i,j$.

Introduce five distinct nodes and symmetric denominators
\[
 x_i=\frac{u_i}{1-au_i},\qquad
 H_{ij}=1+a(x_i+x_j)=\frac{1-a^2u_i u_j}{(1-au_i)(1-au_j)} .
\]
Then $x_4=0$ and $t_{ij}=(x_j-x_i)/H_{ij}$. Divide
Eq.~\eqref{eq:6a-endpoints} by $H_{ij}$ and put
\[
 w_i=\frac{N_i}{\prod_{l\ne i}H_{il}}\ne0,\qquad
 e_m=e_m(x_0,\ldots,x_4),\qquad E_0(y)=1,\quad
 E_m(y)=e_m-yE_{m-1}(y).
\]
Thus $E_m(x_j)$ omits node $x_j$. For $x=x_i$, $y=x_j$, $i\ne j$,
the left side after division is $w_i B(x,y)$, where
\[
 B(x,y)=\bigl(3-e_2(t_{il}\mid l\ne i,j)\bigr)
              \prod_{l\ne i,j}H_{il}.
\]
To write this as a polynomial on all pairs, let $p,q,b$ be the
elementary symmetric functions of the other three nodes and set
$h=1+ax$. Clearing the three denominators gives
\[
 \begin{aligned}
 B(x,y)={}&3(h^3+ah^2p+a^2hq+a^3 b)\\
           &-h(q-2xp+3x^2)-a(3b-2xq+x^2p).
 \end{aligned}
\]
Substitute $p=E_1-x$, $q=E_2-xp$, $b=E_3-xq$, with the $E_m$
evaluated at $y$. The resulting polynomial is
\begin{equation}\label{eq:6a-matrix}
\begin{aligned}
 B(x,y)={}&3\bigl(\tfrac12+ax+(a^2-1)x^2\bigr)P(y)\\
           &+(x+a/2)R(y)+(a^2-1)S(y),\\
 P(y)={}&2+aE_1(y),\qquad R(y)=3E_1(y)+4aE_2(y),\\
 S(y)={}&E_2(y)+3aE_3(y).
\end{aligned}
\end{equation}
Use this formula on the diagonal as well. Thus
$(w_i B(x_i,x_j))_{0\le i,j\le4}$ is symmetric.

\emph{Interpolation at the five nodes.}
Suppose $a^2\ne1$. The three factors in $x$ multiplying $P,R,S$ in
Eq.~\eqref{eq:6a-matrix} have degrees $2,1,0$. The three polynomials
$P,R,S$ have degrees $m,m+1,m+2$, where $m=0$ if $a=0$ and $m=1$
otherwise. Both triples give independent columns when evaluated at the
five nodes. Since all $w_i$ are nonzero, the matrix has rank three.
Equality of its column and row spaces gives, as spaces of values at
these nodes,
\[
 \Span\{w,xw,x^2w\}=\Span\{P,R,S\},\qquad w(x_i)=w_i .
\]
Represent $w,xw,x^2w$ by polynomials $W_0,W_1,W_2$ in the right-hand
span. The differences $xW_0-W_1$ and $xW_1-W_2$ have degree at most
$m+3\le4$ and vanish at five points, hence are zero. Consequently
$\deg W_0\le m$, forcing $W_0$ to be a nonzero multiple of $P$.
It follows that $P$ divides both $R$ and $S$, since equality of the
two spaces of values now gives equality of polynomial spaces of
degree at most $m+2$.

For $a=0$ the weights are constant and
$B(x,y)=3-6x^2+3xE_1(y)-E_2(y)$. Symmetry on the five-by-five
grid implies polynomial symmetry by interpolation in each variable.
The coefficients of $x^2$ and $y^2$ are $-6$ and $-1$, a contradiction.
For $a\ne0$ put $y_0=e_1+2/a$, the root of $P$. At $y_0$ the
equations $R=S=0$ give
\[
 E_1=-2/a,\qquad e_2-y_0 E_1=E_2=\frac{3}{2a^2},\qquad
 e_3-y_0 E_2=E_3=-\frac{E_2}{3a}.
\]
These fix $e_2,e_3$ in terms of $a,e_1$, while $e_5=0$ since
$x_4=0$. Thus $a,e_1,e_4$ determine the five nodes up to finitely
many choices, hence also all the rows. This contradicts their
two-row dimension bound.

\emph{Recovery of the attached roots.}
We may now take $a=1$. Eq.~\eqref{eq:6a-difference} gives
$h_{ij}=r_j/r_i$ with $r_i=(1+u_i)/(1-u_i)$, including $r_4=1$.
By Eq.~\eqref{eq:6a-slopes},
\[
 c_i+d_i=c-e+(e+d)r_i,\qquad
 c_i-d_i=c-e+(e-d)/r_i .
\]
Since $c_i+d_i=2M_i/K_i\ne0$, in each coordinate we have
\[
 z_i=r_i(L_i-1)
 =r_i\frac{c_i-d_i-2}{c_i+d_i}
 =\frac{(c-e-2)r_i+e-d}{c-e+(e+d)r_i}.
\]
The four parameters for row $i$ are $r_j/r_i$ for $j\ne i$.
Substituting $L_i=1+z_i/r_i$ in the first quadratic of
Lemma~\ref{r:3.4} and multiplying by $r_i^2$ yields
\[
 z_i^2+e_1(r_0,\ldots,r_4)z_i+e_2(r_0,\ldots,r_4)=0 .
\]
Indeed the constant term is the sum of the pair products omitting
$i$ plus $r_i\sum_{j\ne i}r_j$. Thus the displayed fractional linear
function takes at most two values at five distinct arguments where
it is defined. A nonconstant fractional linear function is injective
there. Hence $z_i=z_4$ in both coordinates, which proves the second
part of Eq.~\eqref{eq:6a-exchange}.
\end{proof}

\begin{lemma}[Product along a common axis]\label{r:6.4}
At the generic point of Lemma~\ref{r:6.2}, suppose that the five
maps are coaxial. For $g$ on their common axis set
\[
 P(t)=\prod_{i=0}^4(g-c_i+d_i t).
\]
Then, as identities in the axis parameter and $t$,
\begin{equation}\label{eq:6a-product}
 \sum_{i=0}^4d_i=0,\qquad
 P(t)-P(-t)=2t\,\mathcal F(g,t)\prod_{i=0}^4 d_i .
\end{equation}
Products of paired quantities are taken coordinate by coordinate.
\end{lemma}

\begin{proof}
If all slopes vanish the identities hold directly. For the first
coordinate they also hold directly if every $d_{i+}=0$. Otherwise
choose $k$ with $d_{k+}\ne0$. Use $x=g_+$ as coordinate on the axis
and put
\[
 \alpha=\frac{d_{k-}}{d_{k+}},\qquad
 g(x)=(x,c_{k-}+\alpha(x-c_{k+})),\qquad
 \Phi(x,t)=\mathcal F(g(x),t).
\]
In particular $g(c_{i+}+d_{i+}t)=c_i+d_i t$ for every $i$, even
when $d_i=0$. Denote the first coordinate of $P(t)$ by $P_+(t)$.

\emph{Intersection multiplicities.}
On $\Phi=0$ the factor $x-c_{i+}-d_{i+}t$ of $P_+(-t)$ cuts out
the four points
\[
 (g_{ij,+},t_{ij}),\qquad j\ne i,
\]
counting repetitions. Indeed, eliminating $x$ from the two equations
leaves exactly the quartic in Eq.~\eqref{eq:6a-row}, with nonzero leading
coefficient. The multiplicity here is the dimension of the local
quotient by the two equations over the algebraically closed field.
For $P_+(t)$ the list has $-t_{ij}$ in place of $t_{ij}$. Interchanging
$i,j$ matches the two full lists with repetitions.

All the listed points are smooth on $\Phi=0$. At a singular point
$(g_{ij,+},t_{ij})$ both partial derivatives would vanish. Restricting
$\Phi$ to $x=c_{i+}+d_{i+}t$ and $x=c_{j+}-d_{j+}t$ would then give
a multiple root for each restriction. By evenness in $t$ these are
the two multiple roots of Lemma~\ref{r:6.2}, and the partial derivative
$\Phi_t$ is precisely $\mathcal F_t$ there. This is impossible.

At each of these smooth points the local ring of the curve is a
discrete valuation ring. The orders of the linear factors therefore
add, so the two products have the same order even when several
factors meet at the same point. It follows that $P_+(t)$ is divisible
by $P_+(-t)$ modulo $\Phi$. In fact, the quotient of the polynomial
ring by $(\Phi,P_+(-t))$ is finite dimensional since its support is
the finite list above. It is the direct sum of its local factors, in
each of which $P_+(t)$ vanishes by the order comparison.

\emph{Degree of the quotient.}
Write $P_+(t)\equiv R(x,t)P_+(-t)\pmod{\Phi}$ and reduce $R$ to
degree less than four in $t$, possible since $\Phi$ is monic of
degree four in $t$. Its leading homogeneous part and that of the
denominator are
\[
 \Phi_4=t^2(t^2+\alpha x^2),\qquad
 \bigl(P_+(-t)\bigr)_5=\prod_i(x-d_{i+}t).
\]
They are coprime since $1+\alpha d_{i+}^2=1+|d_i|^2\ne0$ for each
$i$. If $R$ had positive total degree, the highest part of
$P_+(t)-R P_+(-t)$ would be the negative of the product of the highest
parts of $R$ and $P_+(-t)$. Divisibility by $\Phi$ would force
$\Phi_4$ to divide the highest part of $R$, contrary to $\deg_t R<4$.
Thus $R$ is constant. The difference is now a multiple of $\Phi$ by
a polynomial of total degree at most one. Since $\deg_x\Phi\le2$,
comparison of $x^5$ gives $R=1$.

The difference $P_+(t)-P_+(-t)$ is odd and $\Phi$ is even in $t$,
so the multiplier is a constant times $t$. Comparing $t^5$ gives the
constant $2\prod_i d_{i+}$, and comparing $x^4t$ gives
$2\sum_i d_{i+}=0$. These comparisons require no division by a slope
product. Interchanging the two coordinates proves the other half of
Eq.~\eqref{eq:6a-product}.
\end{proof}

\begin{proposition}[Compatibility of five lines]\label{r:6.5}
If a regular orthogonal family of five unitary lines fails to admit
root exchange, the five maps $t\mapsto c_i+d_i t$ are coaxial and
satisfy Eq.~\eqref{eq:6a-product} for $g$ on their common real axis.
In particular every noncoaxial family admits root exchange.
\end{proposition}

\begin{proof}
Return to the given point $p_0$ and the component used in
Lemma~\ref{r:6.2}. All the triple quantities are regular functions
near $p_0$ on that component, since their denominators are nonzero
there. The same holds for the quadruple records. Indeed the traces
in Lemma~\ref{r:3.5} give $A_-=L/K$ and $A_+=M/K$, with inverse
formulas
\[
 L=\frac{A_-+A_+-1}{A_+},\qquad
 M=\frac{A_-+A_+-1}{A_-}.
\]
Both denominators are nonzero at $p_0$. Thus any identities of the form
Eq.~\eqref{eq:6a-exchange} holding generically would hold at $p_0$ as
well and would imply root exchange by Lemma~\ref{r:6.1}.
Under our hypothesis, Lemma~\ref{r:6.3} therefore forces the
coaxiality minors to vanish generically. They vanish at $p_0$, where
each pair of coordinates consists of a number and its conjugate.
This gives a common real axis.

If all slopes vanish at $p_0$, Eq.~\eqref{eq:6a-product} holds there
directly. Otherwise choose $k$ with $d_k(p_0)\ne0$. Substitute
$g=c_k+s d_k$ in Lemma~\ref{r:6.4}, using a common indeterminate
$s$ in the two coordinates. Each coefficient in $s,t$ is regular at
$p_0$, so the identities specialize to that point. Taking $s$ real
runs over the whole axis. The argument allows the two conclusions,
root exchange and coaxiality, to hold simultaneously.
\end{proof}

For a real axis of direction $\eta$, $|\eta|=1$, we will write
$(g,c,d)=\eta(X,C,D)$. Then $D$ is real and $\bar X-X$ is constant
along the axis. In these coordinates the substitution $r=1-t^2$
identifies the marks with opposite orientations.

\subsection{A common axis and complementary triples}\label{sec:6b}

We now fix a regular family of six mutually orthogonal unitary lines
and assume that no left--right action on the family induces a single
three-cycle. We shall find an axis containing all twenty triple
invariants \(g\). Once the axis is fixed, each triple determines a
point on a plane cubic. Our aim is to prove that at least one of
these points is singular.

Edge \(ij\) belongs to rows \(i\) and \(j\). We call it horizontal
if \(d_{ij}=0\). Recall the incidence relations
\[
 c_{ij}=c_{ji},\qquad d_{ij}=-d_{ji},\qquad
 g_{ijk}=c_{ij}+d_{ij}t_{ijk}.
\]
Here \(g_{ijk}\) is symmetric and \(t_{ijk}\) alternating in the
three deleted labels.

\begin{lemma}[The common axis]\label{r:6.6}
There is a label \(o\) such that every row except possibly \(o\)
satisfies the product identity of Lemma~\ref{r:6.4}.
All six rows satisfy \(\sum_{j\ne i}d_{ij}=0\).
There is a real affine line in \(\C\) containing every \(c_{ij}\)
and parallel to every nonzero \(d_{ij}\), and at least one
\(d_{ij}\) is nonzero.
\end{lemma}

\begin{proof}
First suppose that two rows satisfy the root exchange condition
of Lemma~\ref{r:6.1}. In their common quadruple choose an entry
of least multiplicity among the four \(h\)'s and put it last,
using an even permutation. Write \(q=h_3\) in this order.
With the first three lines as anchors, each of the two deleted
lines is obtained by root exchange from the fourth.
Thus they have the same record, with first three entries
\(q/h_i\), \(0\le i<3\). They are distinct and orthogonal.
By Lemma~\ref{r:3.5} they differ by a nontrivial band character.
Lemma~\ref{r:5.1} applied to two copies of this record gives either
equality of the three \(q/h_i\) or at least two of them equal to
one, since they are positive. In the latter case \(q\) occurs at
least three times and the minimality of its multiplicity forces
all four entries to be equal. In either case
\(h_0=h_1=h_2\). By Lemma~\ref{r:3.8} there is then an action
cycling the anchors while fixing the fourth line and both
exchanged lines, a contradiction.

Choose \(o\) to be the only row satisfying root exchange if there
is one, and arbitrarily otherwise. By Proposition~\ref{r:6.5} the
other five rows each have an axis and satisfy the product and sum
identities of Lemma~\ref{r:6.4}. Antisymmetry of \(d\) gives the sum
identity also at \(o\).

On the five labels other than \(o\), join \(i\) and \(j\) if
\(d_{ij}\ne0\). Such an edge determines both row axes as
\(c_{ij}+\R d_{ij}\). At an isolated vertex the row sum forces
the edge to \(o\) to be horizontal as well. Two incident horizontal
edges have the same intercept, by evaluating at their common triple.
If the graph has an edge and no component of size two, there is only
one component containing edges, since each such component has at
least three vertices. Its rows share an axis. Every isolated row
has a single intercept lying on this axis, by its edge to the
component. This accounts also for all edges incident with \(o\).

It remains to exclude a component of size two and the empty graph.
In both cases we will order the labels as \((o,i,j,a,b,c)\) so
that adjoining any one of \(o,i,j\) to the ordered anchors
\((a,b,c)\) gives the same record. By Lemmas~\ref{r:2.5}
and~\ref{r:3.5} the three distinct additional lines would then
make up a single orbit of the band character fixing the anchors.

Suppose first that \(i,j\) form a component of size two.
The row sums at \(i,j\) give
\(d_{oi}=d_{ij}=d_{jo}\ne0\). Evaluating the three edges at
\(t_{oij}=t_{ijo}=t_{joi}\) gives
\(c_{oi}=c_{ij}=c_{jo}\). For \(x\in\{a,b,c\}\) both edges
\(ix,jx\) are horizontal, whence
\[
 g_{oix}=c_{ix}=g_{ijx}=c_{jx}=g_{jox}.
\]
Equality of the nonzero slopes and of the intercepts gives
\(t_{oix}=t_{ijx}=t_{jox}\).
To check the orientations, take \((u,v,w)\) cyclic in \((o,i,j)\).
The sign \(\sigma\) of \((u,v,a,b,c,w)\) relative to the original
order is independent of this choice. The quadruple \((a,b,c,w)\)
has intercept \(c_{uv}\), slope \(\sigma d_{uv}\) and ordered roots
\[
 \sigma(t_{uva},t_{uvb},t_{uvc},t_{uvw}).
\]
Indeed, moving a label to the front of the last four places
introduces exactly the sign of the corresponding face.
Thus all three quadruples agree in these data. These determine
the record, since \(h=(1+t)/(1-t)\) on each face and for an
intercept \(c_*\) and slope \(d_*\) we have
\[
 L=\frac{2(c_*-1)}{c_*+d_*},\qquad
 M=\frac{2(c_*-1)}{c_*-d_*}
\]
by Lemma~\ref{r:3.7} and the definitions of \(c_*,d_*\).

If the graph is empty, all fifteen edges are horizontal and have
the same intercept. The common quartic in Lemma~\ref{r:3.7} is
even, with roots \(\{p,-p,q,-q\}\) for \(p\ge q\ge0\).
For this paragraph let \(T(i,j,k)\) denote \(t\) on the
\emph{retained} ordered triple \((i,j,k)\). We claim that the
five labels after \(o\) can be ordered so that every increasing
triple of the six has value \(p\). This is immediate for \(p=0\).
For \(p>0\) draw an arrow \(i\to j\) when \(T(o,i,j)=p\).
The four faces of \((o,i,j,k)\), up to simultaneous reversal,
give the multiset identity
\[
 \{T(o,i,j),T(o,j,k),T(o,k,i),-T(i,j,k)\}
       =\{p,-p,q,-q\}.
\]
Thus every three vertices contain an arrow. Vertices with no
incoming arrow form an independent set, as do those with no
outgoing arrow. Each set has at most two vertices, so some vertex
lies on a directed path \(i\to j\to k\).
The first two entries on the left are now \(p\), forcing \(q=p\).
The other two entries equal \(-p\), so \(i\to k\) and
\(T(i,j,k)=p\). Every pair now has exactly one orientation, and
the same argument for every directed path proves transitivity
and the claim. In this order the four roots of \((a,b,c,w)\) are
\[
 \bigl(T(b,c,w),-T(a,c,w),T(a,b,w),-T(a,b,c)\bigr)
          =(p,-p,p,-p)
\]
for each \(w\in\{o,i,j\}\). The common intercept and zero slope
again give identical records. This excludes the last case.
\end{proof}

Choose a unit direction \(\eta\) of the common axis and write
\[
 g=\eta X,\quad c_{ij}=\eta C_{ij},\quad d_{ij}=\eta D_{ij},
 \qquad X=x+\mathrm i\delta,\quad D_{ij}\in\R .
\]
Here \(x\) varies over \(\R\), and the real number \(\delta\)
is fixed, so \(\Im C_{ij}=\delta\). Put \(r=1-t^2\).
The equation \(\mathcal F(g,t)=0\) becomes
\begin{equation}\label{eq:6b-cubic}
 F(X,r)=r^2-2r(\eta X+\bar\eta\bar X)+(4-r)X\bar X=0 .
\end{equation}
On complexifying \(x,r\), the bar conjugates coefficients in these
coordinates, so \(\bar X=x-\mathrm i\delta\).
For each three-element deletion set \(K\) we have a real
\emph{mark}
\[
 P_K=(X_K,r_K)=(\bar\eta g_K,1-t_K^2).
\]
It is independent of the order of \(K\). The multiset of twenty
marks will be counted with repetitions throughout.

We need a comparison of polynomial functions at the two ends of
Eq.~\eqref{eq:6b-cubic}. In the lemma, real polynomial functions have
real coefficients in \(x,r\). The ends \(O,A\) are the branches
over \(x=\infty\) with \(r\sim X^2\) and \(r\to4\), respectively.
We use the point and function
\[
 B=(X,r)=(0,0),\qquad f=(4-r)X-2\bar\eta r .
\]
In particular \(B\) need not be a real point. A polynomial passes
through a multiset of smooth points if at each point its vanishing
order is at least the multiplicity in the multiset.

\begin{lemma}[Comparison at the two ends]\label{r:6.7}
Use the common axis of Lemma~\ref{r:6.6} and the marks \(P_K\)
defined above. On the resulting curve in Eq.~\eqref{eq:6b-cubic},
let \(S\) be a multiset of
\(2n\) smooth real affine points, \(n\ge1\). Suppose a real
polynomial function \(W\) has precisely \(3S\) as its affine
zero multiset over \(\C\), has poles of order \(3n\) at both
ends, and satisfies
\[
 W\sim X^{3n}\ \text{at }O,\qquad
 (8\eta)^n W(B)=\prod_{P\in S} f(P).
\]
If a real polynomial function \(G\) passes through \(S\) and has
pole orders at most \(n+1,n\) at \(O,A\), respectively, then
\(G^3/W\) is constant.
\end{lemma}

\begin{proof}
We first give the facts about the curve used to count zeros.
With \(s=1/x\), the monic quadratic for \(s^2r\) obtained by
multiplying \(F\) by \(s^4\) has two simple roots \(1,0\) at
\(s=0\). They give smooth real branches with local parameter \(s\).
The product of the roots in \(r\) is \(4X\bar X\), so the
second branch has \(r\to4\). If \(F\) were reducible over \(\C\),
both roots in \(r\) would be polynomials in \(x\), since \(F\)
is monic. The bounded root would then be identically \(4\).
But at any mark we have
\[
 F(X_K,4)=16(1-\Re g_K)>0
\]
because \(|g_K|^2=Q_K r_K<1\). Thus the curve is irreducible.
Expanding gives
\[
 f\bar f-r^3=(4-r)F,\qquad
 f\bar X=F+r(2\eta X-r).
\]
Consequently \(f\sim-X^3\) at \(O\), \(f(A)=8\eta\), and
its only affine zero is \(B\). Indeed \(f=0\) on the curve
implies \(r=0\) and then \(4X=0\).

For a nonzero polynomial function \(H\) let \(k,d\) be its signed
pole orders at \(O,A\), counting a zero as a negative pole.
Writing \(r_1,r_2\) for the two roots at fixed \(x\), we have
\[
 D_H(x)=H(x,r_1)H(x,r_2)\in\C[x],\qquad \deg D_H=k+d .
\]
Here and below \(H(x,r)\) uses the coordinates \(x,r\).
The product is the determinant of multiplication by \(H\) on
\(\C[x,r]/(F)\), free over \(\C[x]\) with basis \(1,r\).
It is nonzero by irreducibility, and the two expansions at infinity
give the degree. Diagonalizing the multiplication matrix by row
and column operations over the principal ideal domain \(\C[x]\)
shows that its cokernel has complex dimension \(\deg D_H\).
This cokernel is \(\C[x,r]/(F,H)\), the direct sum of its local
quotients. Thus \(k+d\) counts all affine zeros with their local
intersection multiplicities. At a smooth point the multiplicity
is the vanishing order. At a singular zero it is at least two,
since \(F\) has no linear part there and \(H\) can remove at most
one of the two independent linear terms.

Put \(U=G^3/W\). At each zero of \(W\) the order of \(G^3\)
is at least that of \(W\). Thus \(G^3\) vanishes in all the local
quotients for \(W\), so \(U\) belongs to the affine coordinate
ring and is real. Any element of this ring over \(\C\) can be
written \(a(x)+rb(x)\) with polynomial \(a,b\).
If it is bounded at \(A\) and has pole order at most two at \(O\),
subtracting its two branch values gives
\((r_1-r_2)b(x)=O(x^2)\). Since \(r_1-r_2\sim x^2\), \(b\)
is constant, and boundedness at \(A\) then makes \(a\) constant.
If it is bounded at both ends it is constant.

Suppose \(U\) is nonconstant. It is bounded at \(A\), so \(G\)
must have pole order exactly \(n+1\) at \(O\). Rescaling \(G\)
by a real constant, take \(G\sim-X^{n+1}\) there.
Then \(U\sim-X^3\), so \(f-U\) has pole order at most two
at \(O\) and is bounded at \(A\). By the preceding observation
\begin{equation}\label{eq:6b-affine}
 f-U=a+br\qquad(a,b\in\C).
\end{equation}
We will determine this affine function at two distinct values of \(r\).

Let \(d\le n\) be the actual pole order of \(G\) at \(A\).
Its affine zeros number \(n+1+d\), of which \(2n\) are already
accounted for by \(S\). Hence \(d=n\) or \(d=n-1\).
If \(d=n\), there is one residual point \(T\), possibly a further
copy of a point in \(S\). It is real by conjugation and smooth
by the multiplicity bound at a singular zero. At \(T\) the order
of \(G\) exceeds its prescribed multiplicity by one, so \(U\)
has a zero of order three. If \(d=n-1\), the affine zeros are
exactly \(S\). Put \(T=A\) in this case, since \(U\) has a zero
of order \(3n-3d=3\) there. At every smooth real affine point
we have \(r>0\). In fact \(r^3=|f|^2\), and a real point with
\(r=0\) has \(x=\delta=0\), making both partial derivatives of
\(F\) vanish. Thus \(r_T>0\) in both cases, with \(r_A=4\),
and \(W(B)\ne0\).

To evaluate \(U(B)\), take the product over a general fiber of \(f\),
\[
 N(z)=\prod_{f=z}G.
\]
There are three factors. Indeed \(D_{f-z}\) has leading term
\((z-8\eta)x^3\), and for large \(|z|\) the three inverse branches
near \(O\) are distinct, with \(X\) asymptotic to the three cube
roots of \(-z\). For general \(z\), the equation
\(4X-z=(X+2\bar\eta)r\) determines \(r\) from each root in
\(x\). Thus \(N(z)\) is a symmetric rational expression in these
roots and belongs to \(\C(z)\).

To count zeros and poles of this product, work branch by branch
on the normalization of the projective closure of the curve.
A branch over a finite value can leave the affine chart only
through \(A\), since unbounded \(x\) leads to \(O\) or \(A\)
and \(f\) has a pole at \(O\).
At a smooth point over a finite \(z_0\), take a local analytic parameter
\(u\) with \(f-z_0=u^e\). If \(G=u^m v(u)\) with \(v\) a unit,
multiplying over the \(e\) roots of \(u^e=z-z_0\) gives order
\(m\) in \(z-z_0\), also for \(m<0\). Contributions of different
points in a fiber add. At every affine singular point \(G\)
has a finite nonzero value by the zero count, so the branches
approaching it contribute no zero or pole. The only possible
pole over a finite \(z\) comes from \(A\), contributing \(-d\)
at \(8\eta\). It follows that \((8\eta-z)^nN(z)\) is polynomial,
with a contribution \(n-d\) at \(8\eta\) in addition to those
of the affine zeros. This is precisely the extra copy of \(f(T)\)
when \(T=A\). At infinity \(\prod_{f=z}X\sim-z\), whence
\[
 (8\eta-z)^nN(z)\sim (-z)^n\bigl[-(-z)^{n+1}\bigr]=z^{2n+1}.
\]
The zeros with their multiplicities and this leading term give
\[
 (8\eta-z)^nN(z)=(z-f(T))\prod_{P\in S}(z-f(P)).
\]
As \(z\to0\), all three points tend to \(B\), the only zero of
\(f\), so \(N(0)=G(B)^3\) even if \(B\) is singular. Since
\(|S|=2n\), evaluation at zero gives
\[
 (8\eta)^n G(B)^3=-f(T)\prod_{P\in S}f(P)
                 =-f(T)(8\eta)^n W(B).
\]
In particular \(U(B)=-f(T)\).

Now \(f-U\) takes the same value \(f(T)\) at \(B\) and \(T\).
As \(r_B=0<r_T\), Eq.~\eqref{eq:6b-affine} yields
\(f-U=f(T)\). Conjugating coefficients and using the reality of
\(U\) gives
\[
 r^3-r_T^3=f\bar f-|f(T)|^2
          =U\bigl(U+f(T)+\overline{f(T)}\bigr).
\]
Thus \(r-r_T\) vanishes to order at least three at \(T\), since
\(r_T>0\). Yet \(r-r_T\) has just a double pole at \(O\) and is
bounded at \(A\). If its zero order at \(A\) is \(j\ge0\), our
degree count gives \(2-j\) affine zeros, leaving only two zeros
in all. This contradiction proves the lemma.
\end{proof}

We return to the six labels. The row identities first yield a
relation for every cut, including cuts involving the exceptional
row. They will supply the functions \(G\) for the comparison,
whereas the phase identities of Lemma~\ref{r:3.7} will supply
the required value of \(W(B)\).

\begin{lemma}[Cut products and the product over all edges]\label{r:6.8}
For any partition of the labels into two sets \(I,I^c\), the product
\[
 \prod_{i\in I,\ j\in I^c}(X-C_{ij}+D_{ij}t)
\]
is even in \(t\) modulo \(F(X,1-t^2)\).
For each edge \(e=\{i,j\}\), choose either orientation, put
\(C_e=C_{ij}\), \(D_e=D_{ij}\), and define
\[
 W_e=\frac{(X-C_e)^2+(r-1)D_e^2}{1+D_e^2},
 \qquad W=\prod_e W_e .
\]
The choice of orientation does not affect \(W_e\).
If the twenty marks \(S=(P_K)_{|K|=3}\) are all smooth, then the
affine zero multiset of \(W_e\) consists of the four marks with
\(K\supset e\). The product \(W\) satisfies all hypotheses on
\(W\) in Lemma~\ref{r:6.7} for this \(S\) and \(n=10\).
\end{lemma}

\begin{proof}
Interchanging \(I\) and \(I^c\) replaces \(t\) by \(-t\), so take
\(o\notin I\). For each \(i\in I\), Lemmas~\ref{r:6.4}
and~\ref{r:6.6} give
\[
 \prod_{j\ne i}(X-C_{ij}+D_{ij}t)
 \equiv\prod_{j\ne i}(X-C_{ij}-D_{ij}t)
 \pmod{F(X,1-t^2)} .
\]
After multiplication each internal edge contributes the same
factor \((X-C_{ij})^2-D_{ij}^2t^2\) on both sides.
Each of its two linear factors is coprime to \(F(X,1-t^2)\)
in \(\C[x,t]\), since substitution of \(X=C_{ij}\pm D_{ij}t\)
gives a quartic with leading coefficient \(1+D_{ij}^2\)
by Lemma~\ref{r:3.7}. Thus cancellation is valid, proving the
cut identity without any smoothness hypothesis.

Suppose now that the marks are smooth.
For \(D_{ij}\ne0\), the equation \(W_e=0\) gives the parametrization
\(X=C_{ij}+D_{ij}t,\ r=1-t^2\) with polynomial inverse
\(t=(X-C_{ij})/D_{ij}\). The intersection with \(F=0\) is
therefore given, with multiplicity, by
\[
 F(C_{ij}+D_{ij}t,1-t^2)
     =(1+D_{ij}^2)\prod_{k\notin e}(t-t_{ijk}).
\]
For \(D_{ij}=0\), we have \(W_e=(X-C_e)^2\).
The linear factor cuts out the two roots of the monic quadratic
\(F(C_e,r)\), counted with multiplicity. Each occurrence of a
root in \(r\) gives two occurrences after \(r=1-t^2\), including
a double root at \(t=0\) when \(r=1\). Squaring the linear factor
therefore gives exactly the same four occurrences as the edge
quartic. Each \(K\) contains three edges, so the affine zeros
of \(W\) are precisely \(3S\). The two expansions are
\begin{equation}\label{eq:6b-edge-ends}
 W_e\sim X^2\ \text{at }O,\qquad
 W_e\sim\frac{X^2}{1+D_e^2}\ \text{at }A .
\end{equation}
In particular \(W\) has pole order \(30\) at each end and is
monic at \(O\).

For the value at \(B\), use the same determinant-one representatives
of the six lines on every edge. Put \(Z'_K=g_K/m_K\).
Then \(|Z'_K|^2=r_K\), and the two phase identities of
Lemma~\ref{r:3.7} give
\[
 \begin{aligned}
 \prod_{K\supset e} Z'_K
    &=\frac{4(c_{ij}^2-d_{ij}^2)}{1+|d_{ij}|^2}
    =4\eta^2 W_e(B),\\
 (Z'_K)^3&=(4-r_K)g_K-2r_K=\eta f(P_K).
 \end{aligned}
\]
The same \(Z'_K\) occurs at all three edges of \(K\). Multiplying
over the fifteen edges yields
\[
 (4\eta^2)^{15}W(B)=\prod_{|K|=3}(Z'_K)^3
                      =\eta^{20}\prod_{P\in S}f(P).
\]
Since \(4^{15}=8^{10}\), this is the required phase identity.
\end{proof}

\begin{proposition}[Complementary triples force a singular mark]\label{r:6.9}
For a regular family of six mutually orthogonal unitary lines with
no single three-cycle, some three-element deletion set \(K\)
satisfies
\[
 F_X(X_K,r_K)=F_r(X_K,r_K)=0 ,
\]
where differentiation in \(X\) keeps \(\bar X-X\) fixed.
\end{proposition}

\begin{proof}
Suppose all twenty marks are smooth. Fix a partition of the six
labels into two triples \(I,I^c\). Call these two triples pure and
the other eighteen mixed. There are nine crossing edges. We first
construct a real polynomial function \(M\) on \(F=0\) satisfying
\begin{equation}\label{eq:6b-cut-square}
 M^2=\prod_{e\ \mathrm{crossing}}W_e,\qquad M\sim X^9\ \text{at }O .
\end{equation}
Indeed, let \(H(t)\) be the cut product in Lemma~\ref{r:6.8}.
Its even part agrees with both \(H(t)\) and \(H(-t)\) modulo
\(F(X,1-t^2)\). Write the even part as a polynomial in \(x,r\)
using \(t^2=1-r\). Its square thus agrees with
\[
 H(t)H(-t)=\prod_{e\ \mathrm{crossing}}(1+D_e^2)W_e
\]
on \(F=0\). This passage to the even subring is valid because
adjoining \(t\) with \(t^2=1-r\) is a free extension with basis
\(1,t\). All coefficients in \(x,r\) are real, since
\(X-C_e\) is real in these coordinates. Divide by the positive
square root of \(\prod_{e\ \mathrm{crossing}}(1+D_e^2)\) and choose
the sign to obtain Eq.~\eqref{eq:6b-cut-square}. By
Eq.~\eqref{eq:6b-edge-ends}, \(M\) has pole order nine at each end.

Each mixed triple contains exactly two crossing edges, and
each pure triple contains none. By Lemma~\ref{r:6.8} and
Eq.~\eqref{eq:6b-cut-square} the affine zero multiset of \(M\)
therefore consists of the eighteen mixed marks. Take a real
affine linear equation \(\ell=0\) for the line through
\(P_I,P_{I^c}\), using the tangent if they coincide.
At a smooth point the tangent has intersection multiplicity at
least two. Thus \(G=M\ell\) passes through all of \(S\), including
any coincidences between pure and mixed marks. Since \(X\) has
simple poles at both ends while \(r\) has a double pole at \(O\)
and is bounded at \(A\), the pole orders of \(G\) are at most
\(11,10\). By Lemmas~\ref{r:6.7} and~\ref{r:6.8}, \(G^3/W\)
is constant. It is nonzero by irreducibility. A nonzero
coefficient of \(r\) in \(\ell\) would give \(G\) pole order
\(11\) at \(O\) and \(G^3/W\) pole order three there. Hence
\(\ell\) is vertical. Normalize it as \(X-X_I\), where
\(X_I=X_{I^c}\). Comparing the leading terms at \(O\) gives
\begin{equation}\label{eq:6b-complement}
 (M\ell)^3=W .
\end{equation}

There are \(\binom63/2=10\) unordered partitions \(\pi\) into
two triples. A fixed edge crosses exactly \(\binom42=6\) of
them, since we may choose two of the four remaining labels to
join its first endpoint. Thus
\[
 \left(\prod_\pi M_\pi\right)^2=W^6,\qquad
 \prod_\pi M_\pi=W^3,
\]
where monicity at \(O\) fixes the sign. Multiplying
Eq.~\eqref{eq:6b-complement} over all partitions and cancelling
\(W^9\) now gives
\[
 \left(\prod_\pi\ell_\pi\right)^3=W .
\]
At \(A\) each \(\ell_\pi\) still has leading term \(X\). Comparing
the coefficients of \(X^{30}\) there using
Eq.~\eqref{eq:6b-edge-ends} gives
\[
 1=\prod_e(1+D_e^2)^{-1}.
\]
All \(D_e\) are real, so every slope must vanish. This contradicts
Lemma~\ref{r:6.6}.
\end{proof}
\subsection{From a singular mark to a double three-cycle}

We continue to assume that the regular family of six lines admits no
single three-cycle. Fix a singular point hit by a mark, as guaranteed by
Proposition~\ref{r:6.9}. We will use the same reflection twice, first to
choose three anchors and then to identify the possible fourth lines over
those anchors. The remaining issue will be to choose a single element of
the anchor stabilizer for all three lines.

\begin{lemma}[Circle coordinates at a singular mark]\label{r:6.10}
Write the chosen point as $(X_0,1-p^2)$ with $0\le p<1$.
In the notation of Lemmas~\ref{r:5.4} and~\ref{r:5.5}, take
\[
 \begin{aligned}
 v&=p, & u&=\tfrac12\sqrt{1-p^2}, & b&=1-u^2,\\
 a&=\pm\sqrt{1-u^2/4}, & A&=a-\mathrm i u/2, & C&=\mathrm i u .
 \end{aligned}
\]
One can choose the sign of $a$ and orient the common axis so that
\[
 \eta X_0=g_*=-2(C\bar A)^2,\qquad \eta=\bar A^3.
\]
Put $s=X-X_0$ and $J=\mathrm i\sqrt3$. Retaining the sign of $t$
in $r=1-t^2$, we can parametrize the real curve by a circle variable
$V$ and an auxiliary real coordinate $y$ satisfying
\begin{equation}\label{eq:6-circle}
 2bs=(p^2-t^2)y,\qquad
 2V=(3+Jt)y-4ab,\qquad |V|^2=b^3 .
\end{equation}
Off the chosen point this change of coordinates is invertible and
preserves intersection multiplicities. Every $V$ on the circle is the
product of the three upper off-diagonal entries of a triple in the
unrestricted block family,
one line on each axis. In axis order the triple has invariants
$g=g_*+\eta s$ and $-t$, with $s,t$ as in Eq.~\eqref{eq:6-circle}.
\end{lemma}

\begin{proof}
Set $g_0=\eta X_0$ and $r_0=1-p^2=4u^2$. Regularity gives
$0<r_0\le1$. Since $F$ and $F_r$ vanish at the mark, the monic
quadratic
\[
 F(X_0,r)=r^2-(4\Re g_0+|g_0|^2)r+4|g_0|^2
\]
equals $(r-r_0)^2$. Thus $|g_0|=2u^2$ and $\Re g_0=2u^2-u^4$.
The two possibilities are exactly $2u^2\bar A^2$ as the sign of $a$
varies. In particular $\Im g_*=2au^3\ne0$.
The condition $F_X=0$ along our real axis reads
\[
 \Re\bigl(\bar\eta((4-r_0)g_*-2r_0)\bigr)=0,\qquad
 (4-r_0)g_*-2r_0=8\mathrm i u^3\bar A^3 .
\]
Reversing the orientation if necessary gives $\eta=\bar A^3$.

In the translated coordinate $s$, expansion gives
\begin{equation}\label{eq:6-translated}
 F(X_0+s,1-t^2)
 =(p^2-t^2)^2-4as(p^2-t^2)+(3+t^2)s^2.
\end{equation}
Indeed, the term linear in $s$ vanishes at $r_0$ and its coefficient
has $r$-derivative $-4\Re\eta-2\Re(\eta\bar g_*)=-4a$.
On the real curve $s=0$ is equivalent to $t^2=p^2$. Elsewhere put
$y=2bs/(p^2-t^2)$. After division by $(p^2-t^2)^2$ the equation becomes
\begin{equation}\label{eq:6-conic}
 (3+t^2)y^2-8aby+4b^2=0 .
\end{equation}
Since $4a^2=3+b$, this is precisely the norm condition in
Eq.~\eqref{eq:6-circle}. Conversely, on the circle,
\[
 3y=V+\bar V+4ab,\qquad Jty=V-\bar V .
\]
Here $4|a|b>2b^{3/2}$, so $y$ has the sign of $a$ and never vanishes.
These formulas recover $t$ and then $s$. With $\bar V=b^3/V$ they
give regular inverse maps near each point off $s=0$, also over the
complex numbers. Thus local orders are preserved. With the orientation
of the axis and $y$ fixed, the involution $(s,t)\mapsto(s,-t)$ on
the signed curve corresponds to $V\mapsto\bar V$ on the circle.

For the model interpretation, choose one sign on each axis. Each upper
entry has modulus $\sqrt b$, and varying the common angle $\varphi$
multiplies the product by $e^{-3\mathrm i\varphi}$ relative to angle
zero. This realizes the whole circle. For this triple,
Lemma~\ref{r:5.5} gives $3z=ap^2+V+\bar V$ and mixed coefficient
$3(z-C/2)$. Hence $y=z+a$ since $3+p^2=4b$, and the ordered triple
has invariant $-(V-\bar V)/(Jy)=-t$. To check $g$, use
$Q=z^2+u^2/4$, $\theta=(z-C/2)^3\bar A^3$ and $1-Q=a^2-z^2>0$.
Then
\[
 \frac{g-g_*}{2\eta}
 =\frac{QA^3-(z-C/2)^3-u^2A(a^2-z^2)}{a^2-z^2}
 =\frac{z^2-a^2+b}{z+a}.
\]
The numerator in the middle factors as $(a-z)(z^2-a^2+b)$.
By Eq.~\eqref{eq:6-conic} and $3+p^2=4b$, $s=2(y-2a+b/y)$, which gives the same
expression for $s/2$.
\end{proof}

Call a triple of deleted indices \emph{active} if its mark hits the
chosen singular point. An edge is active if it lies in an active
triple. In the $(t,s)$ coordinates write its line as $s=D(t-q)$,
where $D$ is its real slope and $q=\pm p$ is the reading at a hit.
Here and below $q$ denotes this signed value, distinct from the
positive parameter $h_3$ of an ordered quadruple. When $p=0$ there
is just one value of $q$.

\begin{lemma}[Reflection on a chord]\label{r:6.11}
On an active edge remove two copies of the root $q$. The remaining
two roots are the readings at the ends of the chord
\begin{equation}\label{eq:6-chord}
 (t+q)y=-2bD,\qquad
 aq+w+\bar w=-\tfrac32 D,\qquad w=V/(q+J),
\end{equation}
where the first two equations are equivalent. Interchanging the ends
is the reflection
\[
 \mathcal R_q(V)=(q+J)\overline{V/(q+J)} .
\]
A tangent contributes its point twice. For $D=0$ the reflection
exchanges two distinct points $V_+,V_-$ with reading $-q$ and
$y$-values $y_+,y_-$ satisfying
\[
 \{y_+,y_-\}=\{a+\sqrt3u/2,a-\sqrt3u/2\},\qquad |y_+|>|y_-|.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{r:3.7} all four roots are counted with their labels.
Substitution in Eq.~\eqref{eq:6-translated} gives
\[
 (t-q)^2\bigl((t+q)^2+4aD(t+q)+(3+t^2)D^2\bigr).
\]
If $D\ne0$, the quadratic factor has value $4bD^2$ at $-q$.
Consequently $y=-2bD/(t+q)$ is valid at both residual roots,
even when a root equals $q$. Substitution into Eq.~\eqref{eq:6-conic}
recovers the quadratic up to a nonvanishing factor, including at a
double root. Now
\[
 aq+w+\bar w
 =aq+\frac{q(V+\bar V)-J(V-\bar V)}{4b}
 =\frac{3(q+t)y}{4b}.
\]
The real part of $w$ is fixed on a circle centered at zero, so the two
values of $w$ are conjugate, with equality at tangency.

If $D=0$, the quadratic is $(t+q)^2$. At $t=-q$,
Eq.~\eqref{eq:6-conic} reduces to $y^2-2ay+b=0$. Its two roots have
product $b>0$ and $a^2-b=3u^2/4>0$, so their moduli differ.
They give the two ends of the same chord. This also accounts for all
four copies of $0$ before removal when $D=p=0$.
\end{proof}

\begin{lemma}[Choice of anchors]\label{r:6.12}
There is a triple of deleted indices with three active edges that is
itself inactive, unless every triple is active. In the latter case
one can choose a triple containing at least two edges of nonzero slope.
In either case we take the three complementary indices as anchors.
\end{lemma}

\begin{proof}
Form the graph of active edges on the six indices. Suppose every
triangle in this graph is active. If the graph is complete, all triples
are active. Lemma~\ref{r:6.6} gives an edge of nonzero slope and zero
sum of the outgoing slopes at each vertex. A second such edge therefore
meets the first, as required.

Suppose the graph is incomplete. It has a vertex $i$ with at least one
and at most four neighbors, since there is an active triple. Every
active edge incident with $i$ has nonzero slope. Indeed, a horizontal
active edge has $s=0$ throughout, so all four triples containing it
are active and $i$ would have five neighbors. Consider the graph
induced on the neighbors of $i$. The degree there of a neighbor $j$
counts the active triples through $ij$, because by assumption every
triangle is active. It is at least two by Lemma~\ref{r:6.11}.

For each neighbor $j$ the directed edge $ij$ has just one possible
reading $q_j$ at a hit, since its slope is nonzero. Adjacent neighbors
$j,k$ have $q_j=-q_k$, by reading the same triple in the two orders
$(i,j,k)$ and $(i,k,j)$. Thus a triangle among the neighbors forces
$p=0$. In that case the residual quadratic for every such $ij$ is
nonzero at zero, so all degrees in the neighbor graph are exactly two.
A triangle would then exhaust the neighbors, as there are at most four.

This case of three neighbors contradicts the cut identity. For each
edge out of $i$ write $s=c_{ij}'+D_{ij}t$, with
$c_{ij}'=C_{ij}-X_0$. At $s=0$, the single-vertex cut in
Lemma~\ref{r:6.8} makes
\[
 \prod_{j\ne i}(-c_{ij}'-D_{ij}t)
 \quad\text{even modulo } F(X_0,1-t^2)=t^4 .
\]
The three active factors each vanish to order one at zero. The other
two have nonzero constant term, since a line through $(t,s)=(0,0)$
would have a labelled hit by Lemma~\ref{r:3.7}. The product thus
has order three, a contradiction.

A triangle-free graph of minimum degree two on at most four vertices
is a four-cycle. Each of its vertices lacks the edge to the opposite
vertex, and so the same argument applied there gives degree four in
the full graph. Each must therefore be joined to the sixth vertex.
The missing edges are exactly three disjoint pairs.

We exclude this last graph by comparing two products of distances on
the circle. Denote the pairs by $I_0,I_1,I_2$ and direct the twelve
edges between pairs from $I_j$ to $I_{j+1}$, with indices modulo
three. Each such edge has two hits, obtained by adjoining either
vertex of the third pair, and two misses. In particular it is
nonhorizontal. All twelve edges have the same reading $q$ at a hit.
Indeed the three cyclic orders of a triple with one vertex from each
pair have equal readings. Changing one vertex keeps one directed edge
fixed, and any two such triples are connected by these changes.

For either orientation of each missing edge write its line as
$s=c+Dt$ in the translated coordinates. Both $c+qD$ and $c-qD$ are
nonzero, since otherwise the edge would have a hit. The lifts of its
four readings give the roots of the polynomial
\[
 L_{c,D}(V)=V^2\left(\frac{p^2y^2-(ty)^2}{2b}-cy-Dty\right)
           =V^2(s-c-Dt)y .
\]
Indeed, $3y=V+b^3/V+4ab$ and $Jty=V-b^3/V$, so this polynomial
has leading term $2V^4/9$ and constant term $2b^6/9$. All four
labelled readings are away from $s=0$. Lemma~\ref{r:6.10} preserves
their multiplicities, and the multiplier $V^2y$ is nonzero there.
This accounts for the full degree even if some readings coincide.

Let $L_{\rm tot}$ be the product over these six directed missing
edges. Its multiset of $24$ roots is precisely the multiset of ends of
the twelve chords on the directed active edges. To see this, an
inactive triple contains a missing pair and a vertex in another
pair. Its two active edges point both towards or both away from that
vertex, so the two readings have opposite orientations. These are
also the two readings obtained from the two directions of the missing
pair. The correspondence holds with multiplicities even at $t=0$.

By Lemma~\ref{r:6.11} this multiset is invariant under the isometry
$\mathcal R_q$ interchanging $V_+$ and $V_-$. The products of the
distances from the roots to those two points are therefore equal.
Factoring $L_{\rm tot}$ gives $|L_{\rm tot}(V_+)|=|L_{\rm tot}(V_-)|$.
Yet evaluating each factor and then multiplying gives
\[
 L_{c,D}(V_\pm)=V_\pm^2(qD-c)y_\pm,\qquad
 \frac{|L_{\rm tot}(V_+)|}{|L_{\rm tot}(V_-)|}
 =\left|\frac{y_+}{y_-}\right|^6>1 .
\]
This contradiction excludes the incomplete graph under our assumption
that every triangle is active.
\end{proof}

Order the chosen anchors as $G_0,G_1,G_2$. Appending each of the three
remaining lines in turn gives three ordered quadruples, which we call
columns. In each column the first three face readings $t_0,t_1,t_2$
are the \emph{side roots}. The last root is common to all columns,
\[
 \tau=t_3=-t(G_0,G_1,G_2).
\]
Each column corresponds to deleting the other two nonanchors, hence to
one of the three active edges from Lemma~\ref{r:6.12}. We orient that
edge according to the displayed order of the quadruple. In particular
the common last face is the mark of the selected deletion triple.

\begin{lemma}[One circle point and the three partner choices]\label{r:6.13}
In each column two side roots can be taken equal to $q=\pm p$,
where the sign may depend on the column.
Write $x$ for the remaining side root, allowing $x=q$.
There is a single circle point $V$ representing $\tau$ on the
residual chord of every column. Thus $x$ is the reading at
$\mathcal R_q(V)$ and depends only on $V,q$.

Choose three model anchors in axis order with upper entries
$\beta_0,\beta_1,\beta_2$ of product $V$. On axis $i$ define the
partner $W_i^q$ by keeping the diagonal of the model anchor and
replacing its upper entry by
\[
 \lambda_q\beta_i,\qquad \lambda_q=\frac{q-J}{q+J},
\]
with the conjugate lower entry. If $x$ occupies position $i$, the
model column with fourth line $W_i^q$ has the prescribed ordered
record. After a common alignment of the anchors, each actual fourth
line is therefore a band character image of its model partner.
\end{lemma}

\begin{proof}
First suppose the selected deletion triple is inactive. Then
$\tau^2\ne p^2$, so every column is nonhorizontal and its two copies
of $q$ can only be side roots. The common mark and the signed root
$\tau$ determine $y=2bs/(p^2-\tau^2)$ and hence the common point $V$.
For each column the chord of Lemma~\ref{r:6.11} gives the other root
$x$. It too satisfies $x^2\ne p^2$ if $x\ne q$, since the residual
quadratic of a nonhorizontal edge cannot vanish at $-q$.

Now suppose all triples are active. In a nonhorizontal column the only
possible reading at $s=0$ is $q$, so all four roots equal $\tau=q$.
Moreover $\tau\ne0$, since otherwise the residual quadratic would
have to vanish at $-q$. There are at least two such columns.
Their four labelled roots agree, and $g_*$ is nonreal. Thus
Lemma~\ref{r:3.5} gives identical records, hence the same slope $D$
by Lemma~\ref{r:3.7}. The chord relation in Eq.~\eqref{eq:6-chord} gives
\[
 y=-\frac{2bD}{\tau+q},
\]
which selects the same lift of $\tau$ in each. For the possible horizontal
column, the roots are $p,p,-p,-p$. Take $q=-\tau$ and remove two
side roots equal to $q$. Then $x=\tau=-q$, and either lift of
$\tau$ is an end of its chord. We may keep the lift already chosen.

We next check the model record with the chosen lift. The model anchors
exist by Lemma~\ref{r:6.10} and have the required last face.
For a given $q$ choose $\sigma$ with $\sigma p=q$. On axis $i$
write
\[
 \beta_i=\tfrac12(p+\sigma J)e^{-\mathrm i\varphi_i},\qquad
 \lambda_q\beta_i=\tfrac12(p-\sigma J)e^{-\mathrm i\varphi_i}.
\]
This expresses the fixed anchor and its partner as the two
members of one pair. The other two anchor entries can likewise be
written with either sign by allowing separate angles.
Independent angles on the three axes are equivalent to a common angle
by diagonal conjugation. Indeed, the three upper entries in cyclic
positions $(1,2),(2,0),(0,1)$ acquire factors
$d_1/d_2,d_2/d_0,d_0/d_1$ under conjugation by
$\diag(d_0,d_1,d_2)$. Any three unit factors of product one arise
this way by successively solving the ratios. Taking a cube root of the
product of the three angle phases supplies a common phase.
Consequently the calculations of Lemma~\ref{r:5.5} apply with these
separate angles.

For clarity, take $i=0$ and denote the model anchors by
$\widehat G_j$. The two faces containing the complete pair give
\[
 \begin{aligned}
 t_1&=-t(\widehat G_0,\widehat G_2,W_0^q)
      =t(\widehat G_0,W_0^q,\widehat G_2)=q,\\
 t_2&= t(\widehat G_0,\widehat G_1,W_0^q)
      =-t(\widehat G_0,W_0^q,\widehat G_1)=q .
 \end{aligned}
\]
Both have $g=g_*$. Replace $\widehat G_0$ by $W_0^q$ in the triple.
Its product becomes $V\lambda_q$ and its last-root reading becomes
$-t(W_0^q,\widehat G_1,\widehat G_2)=-t_0$. Reversing that reading
conjugates the product, giving
\[
 \overline{V\lambda_q}=(q+J)\overline{V/(q+J)}
                      =\mathcal R_q(V).
\]
Thus $t_0=x$, including a tangency or a horizontal chord. Cyclic
permutation gives the other two positions. All four labelled roots
now agree with the given column, as does the nonreal value $g_*$
on a complete-pair face. Lemma~\ref{r:3.5} identifies the ordered
records.

Align the ordered model anchors with the actual ones once, using
Proposition~\ref{r:2.4}. For each column the remaining freedom lies
in the pointwise stabilizer of the three anchor lines. By
Lemma~\ref{r:2.5} this is the band character group in anchor
coordinates. At this stage the character may depend on the column.
\end{proof}

\begin{lemma}[A common band character]\label{r:6.14}
The axes in Lemma~\ref{r:6.13} can be chosen so that one band
character sends all three model partners to the three actual fourth
lines, respectively.
\end{lemma}

\begin{proof}
Write $D$ now for the band character in the aligned anchor coordinates.
If $x=q$, all three choices of axis give the same ordered record.
The three model partners for this $q$ are mutually orthogonal, since
their off-diagonal supports are disjoint and their diagonal inner
products vanish by Lemma~\ref{r:5.4}. They exhaust the three lines
in the character orbit of that record by Lemma~\ref{r:3.5}. Thus for
any prescribed $D^m$ we can choose an axis that realizes the actual
line. If $x\ne q$, the exceptional position fixes the axis.

Choose two columns with the same $q$, possible since there are at
most two signs. They have the same $x$ by Lemma~\ref{r:6.13}.
If $x=q$, take the character of the remaining column and choose axes
for both of these columns accordingly. Otherwise both axes are fixed.
In this case the selected triple was inactive, since in the all-active
case at least two columns have all side roots equal. In particular,
every column with a fixed axis has $x\notin\{p,-p\}$.

We can choose the same-sign pair with different fixed axes. In fact,
if the two axes coincide, both model partners are the same line.
Their actual images are orthogonal, so they differ by a nontrivial
relative character. With $h(t)=(1+t)/(1-t)$, the three products in
Lemma~\ref{r:5.1} are then
\[
 h(x)^2,\qquad h(q)^2,\qquad h(q)^2 .
\]
Since $x\ne q$ and $h$ is positive and injective, the products
cannot all be equal. At least two must equal one, forcing $q=p=0$.
Now all three columns have the same signed value and the same
exceptional root. If all three axes coincided, the three orthogonal
lines would exhaust one character orbit, giving a single three-cycle
fixing the anchors. This contradicts our standing assumption.
We may therefore reselect two different axes.

Finally consider any two columns with different fixed axes and
possibly different signs. Their model partners are orthogonal by
the same disjoint-support calculation. Ordering the positions by the
two exceptional roots and the remaining position, the products in
Lemma~\ref{r:5.1} are
\[
 h(x)h(q'),\qquad h(q)h(x'),\qquad h(q)h(q').
\]
The first two each differ from the third. Neither equals one, since
$h(t)^{-1}=h(-t)$ and $x,x'$ avoid both $p$ and $-p$.
Lemma~\ref{r:5.1} excludes a nontrivial relative character.
The chosen pair therefore has a common character. A third column
with a fixed axis has a different axis from at least one of the pair,
so its character agrees as well. A column with three equal side roots
can use the chosen character by the first paragraph.
\end{proof}

\begin{proposition}[Recovery of the block family]\label{r:6.15}
A regular family of six orthogonal unitary lines admitting no single
three-cycle is equivalent to the six lines of Lemma~\ref{r:5.4}
with an unrestricted block angle.
\end{proposition}

\begin{proof}
Undo the common character of Lemma~\ref{r:6.14} and return to the
model coordinates. We can now compare partners on the same axis.
For the same signed value they are identical. For opposite signs
their Hilbert--Schmidt inner product in the chosen phases is
\[
 3-b|\lambda_p-\lambda_{-p}|^2
 =3-\frac{3p^2}{b}=\frac{9u^2}{b}>0 .
\]
Indeed the two off-diagonal entries are conjugates of modulus
$\sqrt b$, and $\lambda_p-\lambda_{-p}=-4pJ/(p^2+3)$.
Thus orthogonality forces the three partners to occupy distinct axes.

Each axis now carries one complete pair with its own angle
$\varphi_i$. Choose $e^{-\mathrm i\varphi}$ to be any cube root of
$\prod_i e^{-\mathrm i\varphi_i}$. The factors
$e^{-\mathrm i\varphi}/e^{-\mathrm i\varphi_i}$ have product one,
so the diagonal conjugation described in Lemma~\ref{r:6.13} makes
all three angles equal while preserving each pair. This gives
the unrestricted block family of Lemma~\ref{r:5.4}, with no restriction on
$t_B=\cos 3\varphi$ beyond $|t_B|\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:3.11}]
If a single three-cycle exists it gives the required action.
Otherwise Proposition~\ref{r:6.15} gives the asserted block form,
and cyclic permutation of the three coordinates cycles each of the
two sign classes. Conjugating this action back gives a double
three-cycle on the original lines. The proof applies whether or not
a seventh line exists.
\end{proof}
\section{Symmetric unitary bases and a channel application}\label{sec:7}

The two choices of phase in the icosahedral construction give a
particularly small part of the parameter space of six-state UMEBs.
We now show that they exhaust the families that can be made symmetric.
The argument through Theorem~\ref{r:7.6} uses the description of
quadruples but does not require the order-three symmetry theorem.

\subsection{Simultaneous symmetry and alternating traces}

Let $\Sym_3=\{S\in M_3(\C):S^t=S\}$. A symmetric unitary basis
will mean an orthogonal basis of this six-dimensional complex space
consisting of unitaries. The squared Hilbert--Schmidt norm of each
element is three.

\begin{lemma}[Equivalence on the symmetric subspace]\label{r:7.1}
Every symmetric unitary basis gives a six-state UMEB. Two such bases
are locally equivalent if and only if one is obtained from the other
by common unitary congruence, individual phases and a permutation.
\end{lemma}
\begin{proof}
The orthogonal complement of $\Sym_3$ consists of the skew-symmetric
matrices. For such a matrix $T$ we have
$\det T=\det T^t=\det(-T)=-\det T$, so it cannot be unitary.

Suppose that $P U_i R$ is symmetric for all elements of a symmetric
unitary basis. By linearity, $PSR$ is symmetric for every $S\in\Sym_3$.
Congruence by $P^\dagger$ shows that $SY$ is symmetric for every
such $S$, where $Y=R\bar P$. Taking $S=I$ first gives $Y=Y^t$.
It follows that $SY=YS$ for every symmetric $S$. Commuting with
the diagonal matrices makes $Y$ diagonal, and commuting with
$E_{ij}+E_{ji}$ makes its diagonal constant. Thus $R$ is a phase
times $P^t$. The converse follows by taking $R=P^t$ in
Eq.~\eqref{eq:1-equivalence}.
\end{proof}

\begin{lemma}[Three possible common values]\label{r:7.2}
If six orthogonal unitaries can be made symmetric by a common left
and right action, their twenty alternating traces $\chi$ vanish.
Conversely, if all these traces vanish for a six-state UMEB, the
twenty triples have a common invariant $g$ belonging to
\[
              \left\{\frac13,\ \frac{7+\mathrm i\sqrt{15}}{16},
                                 \ \frac{7-\mathrm i\sqrt{15}}{16}\right\}.
\]
\end{lemma}
\begin{proof}
For symmetric $A,B,C$, transposing the product in
$\tr(AB^\dagger CA^\dagger BC^\dagger)$ and cycling the factors
gives its complex conjugate. Thus the trace is real. The conclusion
is invariant under the transformations in Eq.~\eqref{eq:1-equivalence}.

Assume now that all $\chi$ vanish. The family is regular by
Lemma~\ref{r:2.3}. For every ordered quadruple all four parameters
$h_i$ are one. By Theorem~\ref{r:3.6} both $L$ and $M$ solve
$x^2+3x+6=0$, and Lemma~\ref{r:3.5} gives the same value
\[
                         g=\frac{L+M}{L+M-LM}
\]
on all four faces. Any two triples are connected by replacing one
member at a time. Consecutive triples are faces of a common quadruple,
so the value is independent of the triple. Unequal roots give $1/3$.
For equal roots, $g=2/(2-L)$ gives the other two values.
\end{proof}

The real value is allowed by the equations for a single quadruple.
The obstruction to using it on six lines already appears in a
four-by-four Gram matrix.

\begin{lemma}[Exclusion of the real value]\label{r:7.3}
Under the vanishing condition of Lemma~\ref{r:7.2}, a six-state
UMEB cannot have $g=1/3$.
\end{lemma}
\begin{proof}
Since $t=0$, the identity $|g|^2=Q(1-t^2)$ and the definition
of $g$ give $Q=1/9$ and $\theta=-1/27$ for every triple.
Put two matrices in the form $Z,Z^2$ and call the other four
$H_1,\ldots,H_4$. The product defining $m$ for $(Z,Z^2,H_i)$
is just $H_i$. Adjust the individual phases so that $\tr H_i=1$.
Then $\det H_i=-1$. For a unitary of order three the second
elementary symmetric function of its eigenvalues is its determinant
times the conjugate of its trace. Thus the characteristic polynomial
of $H_i$ is $(x-1)^2(x+1)$, and there are unit vectors $x_i\in\C^3$
such that
\[
 H_i=I-2x_ix_i^\dagger,\qquad
 0=\tr(H_iH_j)=-1+4|x_i^\dagger x_j|^2 \quad(i\ne j).
\]
For three distinct indices $i,j,k$, the matrix $H_iH_jH_iH_k$
has determinant one and real trace
\[
       \tr(H_iH_jH_iH_k)=-1+4|x_j^\dagger H_i x_k|^2.
\]
The value $\theta=-1/27$ forces the trace to be $-1$. Hence
\[
            x_j^\dagger x_k=2(x_j^\dagger x_i)(x_i^\dagger x_k).
\]
Set $i=1$ and choose the vector phases so that
$x_1^\dagger x_j=1/2$ for $j>1$. Every off-diagonal entry of the
Gram matrix is now $1/2$. The matrix
$(I_4+ee^\dagger)/2$, with $e=(1,1,1,1)^t$,
has rank four, which is impossible in $\C^3$.
\end{proof}

\subsection{Completeness of the icosahedral construction}

\begin{lemma}[One orbit for each nonreal value]\label{r:7.4}
Among six-state UMEBs with all $\chi=0$, each nonreal value of $g$
in Lemma~\ref{r:7.2} determines at most one equivalence class.
\end{lemma}
\begin{proof}
The value determines the common root $L=M=2-2/g$. Every ordered
quadruple therefore has the same record $(1,1,1,1,L,L)$. Fix three
anchors and add each of the other three lines in turn. Once one
fourth line has been fixed, Theorem~\ref{r:3.6} and the stabilizer
of the anchors leave only its three character images. The three
orthogonal lines exhaust that orbit. In particular, an equivalence
of an ordered quadruple from each of two such families matches the
two remaining lines as an unordered pair.
\end{proof}

\begin{proposition}[The two icosahedral phases]\label{r:7.5}
Let $v_1,\ldots,v_6$ be real unit vectors on the six axes of
an icosahedron. For $\sigma=\pm1$, put
\[
 z=\frac{-7+\sigma\mathrm i\sqrt{15}}8,\qquad
 U_j=I+(z-1)v_jv_j^t .
\]
These symmetric unitary bases have respective common values
\[
                         g=\frac{7-\sigma\mathrm i\sqrt{15}}{16}.
\]
\end{proposition}
\begin{proof}
For completeness, the six vectors can be taken proportional to
$(1,\pm\phi,0)^t$, $(0,1,\pm\phi)^t$, $(\pm\phi,0,1)^t$,
where $\phi=(1+\sqrt5)/2$. Write $\delta=z-1$ and $P_j=v_jv_j^t$.
Unitarity follows by decomposing into the range and kernel of $P_j$.
As in~\cite[Example~1]{BS}, $\tr(P_jP_k)=1/5$ for $j\ne k$, so
\[
 \tr(U_j^\dagger U_k)=3+\delta+\bar\delta+|\delta|^2/5=0.
\]
Lemma~\ref{r:7.1} gives unextendibility.

We compute the invariant to distinguish the two phases. For any
three of the vectors let $\eta=\pm1$ denote the sign of the cyclic
product of their inner products. Their Gram matrix has second
principal minors $4/5$ and determinant $2/5+2\eta/(5\sqrt5)$.
For $T=x_1+x_2+x_3$ the determinant of
$TI+\delta\sum_{j=1}^3 x_j P_j$ equals
\[
 T^3+\delta T^3+\frac45\delta^2 T\sum_{j<k}x_jx_k
               +\delta^3\left(\frac25+\frac{2\eta}{5\sqrt5}\right)x_1x_2x_3 .
\]
Indeed, moving the matrix of the three vectors across the product
inside the determinant gives the principal-minor expansion of their
Gram matrix. The coefficient $\mathcal C$ of $x_1x_2x_3$ is therefore
\[
 \mathcal C=6z+\frac{12}{5}\delta^2+
                      \left(\frac25+\frac{2\eta}{5\sqrt5}\right)\delta^3 .
\]
Using $\delta^2=-15z/4$ and $\delta^2/5=-3(1+z)^2$ yields
\[
 -\frac{\mathcal C}{3z}=\frac{1+z+\eta\delta/\sqrt5}{2},
 \qquad
 \theta=\left(-\frac{\mathcal C}{3z}\right)^3
       =-(1+z)^3=\frac{11+3\sigma\mathrm i\sqrt{15}}{128}.
\]
Here $\det U_j=z$ for each $j$. Cubing removes the sign $\eta$.
Now $Q=|\theta|^{2/3}=1/4$, which gives the stated value of $g$.
\end{proof}

\begin{theorem}[Classification of symmetric unitary bases]\label{r:7.6}
For a six-state UMEB of two qutrits, the following are equivalent.
\begin{enumerate}
 \item There are common unitaries $P,R$ such that every $PU_iR$
 is symmetric.
 \item The alternating trace $\chi$ vanishes on each of the twenty
 triples.
 \item The family is locally equivalent to one of the two families
 in Proposition~\ref{r:7.5}.
\end{enumerate}
In particular, the orthogonal unitary bases of $\Sym_3$ form exactly
two orbits under unitary congruence, phases and permutations.
Entrywise conjugation interchanges the orbits.
\end{theorem}
\begin{proof}
Lemma~\ref{r:7.2} proves the first implication.
Lemmas~\ref{r:7.3} and~\ref{r:7.4} leave at most two classes under
the second condition. Proposition~\ref{r:7.5} realizes both and
separates them by an invariant of the unordered family. Each
representative is symmetric, which closes the implications.
Apply Lemma~\ref{r:7.1} to obtain the assertion about congruence.
\end{proof}

\begin{corollary}[Location in Model A]\label{r:7.7}
The two classes occupy the first row of Model~A at
\[
                 r=q=1,\qquad L=M=(-3\pm\mathrm i\sqrt{15})/2.
\]
\end{corollary}
\begin{proof}
The records and the full character orbit in Lemma~\ref{r:7.4}
give exactly the stated Model~A data. For a different representative
of these classes, take $Z,Z^2$ and the four matrices
\[
 H_v=\tfrac12 I+b(vv^t-I),\qquad
 b=\frac{-3\pm\mathrm i\sqrt{15}}8,\quad
 v\in\{\pm1\}^3,\quad v_0v_1v_2=1.
\]
The negative sign is the construction of Girard et al.\
\cite[Theorem~23, Eqs.~(147)--(148)]{Girard}, up to ordering.
The conjugate gives the other sign after interchanging the clocks.
Indeed, $S_v=vv^t-I$ satisfies $S_v^2=S_v+2I$ and
$\Re b=-|b|^2=-3/8$. Distinct sign vectors give
$\tr(S_v S_w)=-2$, and the constant diagonals give orthogonality to
both clocks. Finally, $\det H_v=(1/2+2b)(1/2-b)^2$ gives
$g(Z,Z^2,H_v)=(7\pm\mathrm i\sqrt{15})/16$, with the sign of
$\Im b$.
\end{proof}

\subsection{Shortest mixed-unitary decompositions}

\begin{corollary}[The symmetric Werner--Holevo channel]\label{r:7.8}
For the channel $\Phi(T)=(\tr(T)I+T^t)/4$ on $M_3(\C)$, the
shortest mixed-unitary decompositions
\[
 \Phi(T)=\sum_{j=1}^N p_j U_j T U_j^\dagger,\qquad
 U_j\in U(3),\quad p_j>0,\quad \sum_{j=1}^N p_j=1,
\]
have six terms with $p_j=1/6$. They form two orbits under common
unitary congruence of the $U_j$, individual phases and permutations.
\end{corollary}
\begin{proof}
We recall the rank argument of Girard et al.\
\cite[Theorems~19 and~23]{Girard}. With normalized vectorization,
the Choi state of $\Phi$ is $(I+F)/12=\Pi_{\rm sym}/6$, where
$F$ swaps the two qutrits. Thus a decomposition gives
\[
 \sum_j p_j \kket{U_j}\bbra{U_j}=\Pi_{\rm sym}/6 .
\]
The rank is six. With six summands, the matrix with columns
$\sqrt{6p_j}\,\kket{U_j}$ in an orthonormal basis of the symmetric
subspace is square and has product with its adjoint equal to the
identity. Its columns are therefore orthonormal, forcing all
$p_j=1/6$. Conversely any symmetric unitary basis gives this Choi
state. Such bases exist by Proposition~\ref{r:7.5}, and
Theorem~\ref{r:7.6} classifies them under the stated equivalence.
\end{proof}
\section{Conclusions and further questions}\label{sec:8}

\subsection{Extension and equivalence}

For two qutrits the distinction between extending a family by one
state and completing it to a basis first matters at four states.
Every triple admits a completion. Every quadruple has at least two
choices of a fifth line, yet a quadruple taken from a five-state
UMEB already has an extension that cannot grow further. The
extension test for a regular five-state family asks for an
alignment of two ordered columns over some triple of anchors. Its
necessity comes from a symmetry of the enlarged family, even though
the five original states need not exhibit that symmetry themselves.

For a six-state UMEB, the existence of a symmetry cycling precisely
three rays separates the two reconstruction procedures. With the
three fixed lines as anchors, the other three form a single orbit. Without
such a symmetry the matrices can be arranged in three pairs, and
the pairs are recovered from the invariants of complementary triples.
In contrast, testing whether a six-state UMEB has a symmetric matrix
representation requires only the twenty alternating traces. Their
simultaneous vanishing leaves the two icosahedral classes.

\subsection{Two directions for further work}

The quadruple classification records a prescribed fourth line over
three anchors. It would be useful to describe, uniformly in this
record, the full set of possible fifth lines together with the
orthogonality relation on that set. For a regular quadruple, the two
lines obtained by root exchange give distinguished points in this
set. A description of all its components would distinguish families
having isolated extensions from those admitting continuous choices.
It would also identify which pairs of choices can coexist in a
six-state family.

\begin{samepage}
In higher odd dimensions a symmetric unitary basis, whenever it
exists, again gives an unextendible family because every
skew-symmetric matrix of odd order is singular. One can therefore
ask about congruence classes in a fixed dimension where constructions
are available, for instance dimension five~\cite{Ma} or
seven~\cite{LR}. Do the known
bases lie on continuous families of inequivalent bases? A first
step would be to separate infinitesimal variations coming from
congruence and phases from those that can change the orbit, and
then to determine which of the latter integrate to actual families.
\par\end{samepage}

\vspace{-.55\baselineskip}
\pdfbookmark[1]{Acknowledgments}{acknowledgments}
\section*{Acknowledgments}
\vspace{-.25\baselineskip}
We thank Ya Cao for constructive comments during
the early stages of this work at the Institute for Quantum Computing,
Baidu Research.

In the subsequent research, Yu-Ao Chen was supported by the Fundamental Research Funds
for the Central Universities (Grant No.~\mbox{KG16-4773-01}).

\clearpage
\pdfbookmark[1]{Research history and use of artificial intelligence}{research-history}
\section*{Research history and use of artificial intelligence}
\vspace{-.25\baselineskip}
This paper builds on our joint work in 2022 at the Institute for Quantum
Computing, Baidu Research. In that work, we obtained a circulant normal
form for orthogonal triples of \(3\times3\) unitary matrices and developed
a single-complex-parameter description of the associated circulant unitaries
in the generic case, up to an overall phase. We also derived trace-based
criteria for orthogonality and for extensions of a prescribed form,
investigated the extension of orthogonal quadruples to quintuples, and
proposed a construction of six-element UMEBs. A complete classification
remained open.

In the later stages of this work, OpenAI Codex was used extensively to
develop the full classification, explore further constructions, derive
and check proofs, perform computational experiments, search the
literature, and prepare the manuscript. Multiple AI agents were also
employed to independently examine selected arguments and constructions.
A complete human review of the mathematical arguments is pending.
\phantomsection
\addcontentsline{toc}{section}{References}
\label{references}


\begin{thebibliography}{10}
\raggedright
\setlength{\itemsep}{5pt}
\bibitem{BS}
S. Bravyi and J. A. Smolin,
\emph{Unextendible maximally entangled bases},
Phys. Rev. A \textbf{84}, 042306 (2011).
\href{https://arxiv.org/abs/0911.4090}{arXiv:0911.4090}.

\bibitem{Girard}
M. Girard, D. Leung, J. Levick, C.-K. Li, V. Paulsen, Y. T. Poon
and J. Watrous,
\emph{On the mixed-unitary rank of quantum channels},
Commun. Math. Phys. \textbf{394}, 919--951 (2022).
\href{https://arxiv.org/abs/2003.14405}{arXiv:2003.14405}.
The theorem and equation numbers cited here refer to the preprint.

\bibitem{Guo}
Y. Guo,
\emph{Constructing UMEB from maximally entangled basis},
\href{https://arxiv.org/abs/1609.04049}{arXiv:1609.04049} (2016).

\bibitem{LR}
J. Levick and M. Rahaman,
\emph{An extension of Bravyi--Smolin's construction for UMEBs},
\href{https://arxiv.org/abs/2105.00975}{arXiv:2105.00975} (2021).

\bibitem{Ma}
Q. Ma,
\emph{Orthogonal bases of symmetric unitary matrices in odd dimensions
and the mixed-unitary rank of the symmetric Werner--Holevo channel},
\href{https://hexagonmath.org/pdf/2611.00505v1}{Hexagon 2611.00505v1} (2026).

\bibitem{Nathanson}
M. Nathanson,
\emph{Distinguishing bipartite orthogonal states using LOCC:
Best and worst cases},
\href{https://doi.org/10.1063/1.1914731}{J. Math. Phys. \textbf{46}, 062103 (2005)}.
\href{https://arxiv.org/abs/quant-ph/0411110}{arXiv:quant-ph/0411110}.
Section and equation numbers refer to the preprint.

\bibitem{SCL}
Z. Song, L. Chen and S. Liu,
\emph{Mutually-orthogonal unitary and orthogonal matrices},
\href{https://arxiv.org/abs/2309.11128}{arXiv:2309.11128} (2023).

\bibitem{WLF}
Y.-L. Wang, M.-S. Li and S.-M. Fei,
\emph{Unextendible maximally entangled bases in
$\C^d\otimes\C^d$},
\href{https://arxiv.org/abs/1409.5019}{arXiv:1409.5019} (2014).

\bibitem{WLFZ}
Y.-L. Wang, M.-S. Li, S.-M. Fei and Z.-J. Zheng,
\emph{Connecting the UMEB in $\C^d\otimes\C^d$ with partial
Hadamard matrices},
\href{https://arxiv.org/abs/1604.08665}{arXiv:1604.08665} (2016).

\bibitem{Werner}
R. F. Werner,
\emph{All teleportation and dense coding schemes},
\href{https://arxiv.org/abs/quant-ph/0003070}{arXiv:quant-ph/0003070}
(2000).
\end{thebibliography}
\end{document}